\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multicol,graphicx}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfusetitle,bookmarksnumbered=true,pdflang={en}]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .3ex}{.6ex}{\normalfont\bfseries}}
\makeatother
\setlist[enumerate]{itemsep=2pt, topsep=3pt}
\setlist[itemize]{itemsep=2pt, topsep=3pt}
\allowdisplaybreaks[1]
\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}

\newcommand{\cO}{\mathcal O}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{30 December 2026}
\newcommand{\reviewtitle}{\maketitle\tableofcontents}
\tikzset{mid/.style={draw,rounded corners=1pt,align=center,font=\small,inner sep=5pt},
main/.style={mid,thick,fill=black!5},ext/.style={mid,dashed,draw=citeblue},
arr/.style={-{Stealth[length=2mm]}}}
\title[Fibre coordinates and cyclotomic evaluations]{Fibre coordinates, a graph model for Frobenius\\ and cyclotomic evaluations at ramified primes}
\subjclass[2020]{11G55, 11S40, 14F30}
\keywords{Rigid syntomic cohomology, Coleman polylogarithm, CM graph, regulator}
\newcommand{\Fil}{\mathrm{Fil}}
\newcommand{\spc}{\operatorname{sp}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\rig}{\mathrm{rig}}
\newcommand{\dR}{\mathrm{dR}}
\begin{document}
\begin{abstract}
We evaluate signed CM traces of the fourth column of a
factorial transfer at every prime and every conductor, with a
choice of good auxiliary level. We use the level-two digit at odd
primes. At two we construct a binary digit at level three.
An integral antidifference interpolates the factorial quotient.
Projection by the difference operator makes the binomial series
converge even at a displacement outside the range of scalar
interpolation.
A nonzero cusp residue of the forcing fixes the scalar of
the homogeneous block. This avoids the choice of an auxiliary
ordinary CM point and permits a direct calculation at three. A graph in two independent base variables compares
the absolute class at a ramified section with the continued digit
column. A second argument uses a finite diagram of roots of unity,
including noninvertible power maps, to determine the oriented
cyclotomic coordinate. A pair of inverse roots fixes the last constant in
residue characteristic two. Distribution gives the individual value even at a
root of $p$-power order. We deduce a signed trace formula from the
absolute Eisenstein class, the signed digit column and the
rational graph identity at every embedding. The expression at a
prime dividing the negative discriminant records the choice of
Frobenius lift. Each lift retains its own sign. Averaging
over the full inertia coset recovers the untwisted trace at
these ramified primes. A local count supplies the rational conductor
factor independently of isogeny recurrences. We identify one
division of length $p^a$ with an iterated transfer, and obtain the
corresponding trace for every $a\ge1$. At five ramified
primes we recover the left side directly from digit columns
and check the two lifts to twenty-four normalized digits.
We also compare a binary CM digit with a Gauss-weighted
unit integral.
\end{abstract}
\reviewtitle
\par\medskip\begingroup\small\noindent\textbf{Main results.} \hyperref[t:trace15]{\ref*{t:trace15}~traces}
$\cdot$ \hyperref[t:orbit15]{\ref*{t:orbit15}~diagrams}
$\cdot$ \hyperref[t:power16]{\ref*{t:power16}~long digits}
$\cdot$ \hyperref[t:binary17]{\ref*{t:binary17}~level three}.\par\endgroup\medskip

\section{Introduction and the comparison}
The question is how to evaluate a signed CM trace from finite-length transfers.
Let $p$ be prime, $\Delta>0$ a fundamental discriminant or $1$, $d<0$ a
fundamental discriminant, $f=|d|$, $D_0=\Delta d$,
$\lambda=\sqrt\Delta\sqrt d$. Write $\chi=\chi_d$, use compatible
Gauss sums and embeddings, and put $L=L_p(2,\chi\omega^{-1})$.
The weighted trace uses $\eta_\Delta(Q)/w(D_0)$ as specified below.
The two targets are
\begin{align}
 \mathcal T_1(\Delta,d)&=-15 f B_{2,\Delta}L/\sqrt\Delta ,
       \tag{40}\label{e:40}\\
 \mathcal T^{\rm Col}(\Delta,d)&=
 -\frac{15f B_{2,\Delta}}{\sqrt\Delta\sqrt d}
       \sum_{a\in(\Z/f)^\times} \chi(a)\Li_2^{\rm Col}(\zeta_f^a).
       \tag{40C}\label{e:40c}
\end{align}
The second trace uses the undivided point coordinate below. At a
prime in the conductor one must specify a left side before extending
\eqref{e:40}. A lift of Frobenius need not act as arithmetic
Frobenius on ramified roots. Section~\ref{s:cyclo} includes them.
Theorem~\ref{t:sum13} distinguishes the individual digit traces
and their inertia average. No splitting hypothesis is imposed. Theorems~\ref{t:trace15}
and~\ref{t:power16} use $p\ge3$, and
Theorem~\ref{t:binary17} uses $p\ne3$. At two the character
$\omega$ is the sign of a unit modulo four.

The labels (40) and (40C) distinguish the two normalizations
throughout. The companion paper \cite{II17} treats full digits,
exact CM rows and transfer along chains of arguments. We give
the transfer calculations needed here. Sections~\ref{s:square15}
and~\ref{s:product15} distinguish the two models of the marked
pair before invoking the trace.

\subsection{From a weighted truncation to a trace}
The local splittings of Li and Sun \cite{LiSun14} and the
level-one work of Sun \cite{Sun14} concern the passage from a
truncated hypergeometric series to its distinguished CM row.
The use of a common lift, the modular frame and the determinant
in the construction of such a row follows Sun
\cite[\S\S2--8]{Sun14}. We recover the common block
directly from the three inhomogeneous column equations.
Proposition~\ref{p:cal16} gives a necessary and sufficient
criterion for this determination for general connections on a
curve. In our application each individual forcing has nonzero
cusp residue. The distinguished CM row then enters through
the graph functional \eqref{e:row13}. The question here asks for the value left
in the inhomogeneous column after applying that row. It is
important to keep the jet, including its primitive, while
changing the modular coordinate. This gives a single projected
difference on every cyclic isogeny. Taking a sum of differences
at one vertex recovers the absolute period, as shown in
Section~\ref{s:ram14}. Taking a genus-weighted sum of the
absolute periods gives the trace. These two sums have different
weights and serve different purposes.

The comparison uses three independently defined objects.
The first is a digit column obtained by division and Taylor
transport. The second is a relative class on an elliptic
square with its marked fibre. The third is a cyclotomic
point class. We identify the first two by their relative
restriction, then compare the second and third by the real
regulator at all embeddings. The rational conductor calculation
can be checked either on the isogeny graph or directly on
primitive vectors. Finally we apply the local Frobenius
difference before dividing by the CM endomorphism. This order
explains the sign at a ramified prime.

\subsection{Main results}
Use the proper classes of positive primitive binary quadratic forms
of discriminant $D_m=m^2\Delta d$ for $m\ge1$. Write $w(D_m)$
for the number of units of the order, and
$\eta_\Delta(Q)=\chi_\Delta(n)$ for a represented integer $n$
coprime to $2D_m$. Put $z_Q=(-b+\sqrt{D_m})/(2a)$ for
$Q=[a,b,c]$, using the upper half-plane, and let $P_Q$ be the
marked elliptic curve with this period ratio. Let $B_{2,\Delta}$
be the generalized Bernoulli number for $\chi_\Delta$, with
$B_{2,1}=1/6$. Choose one embedding at $p$ and one lift $\sigma$
of arithmetic Frobenius on a common finite Galois local field
containing the data. Define
\[
 \begin{aligned}
 C_m&=\prod_{\ell^r\Vert m}
  [Z^r]\frac{(1-\ell\chi_\Delta(\ell)Z)(1-\ell\chi_d(\ell)Z)}
                 {(1-Z)(1-\ell^3 Z)},\\
 \mathcal T_m^\sigma&=-\frac{1}{p^3 w(D_m)}
       \sum_{[Q]}\eta_\Delta(Q)\mathfrak m_{P_Q}
                                   U(P_Q,\sigma P_Q).
 \end{aligned}
\]
Here $C_1=1$. The column $U=2(B^0_{2,z}-B^0_{2,z/2}-B^0_{2,(z+1)/2})$
uses the transformed fourth columns of the extended digit transfer
of Section~\ref{s:digits}.
The row $\mathfrak m_z$ sends a jet of $Y$ to
$(q\,d/dq+(2\pi\operatorname{Im}z)^{-1})(Y/G_4)$ in the common
frame, where $q=e^{2\pi i z}$. Its algebraic interpretation is
\eqref{e:row13}. Choose a level-four marking as in
Section~\ref{s:sum13} and use the continued jets on deleted discs.

\begin{introtheorem}[Signed traces at all conductors]\label{t:trace15}
For the data above and $p\ge3$, use the continued
level-two columns of Section~\ref{s:digits}. The signed trace is independent of the auxiliary markings and
satisfies
\[
 \boxed{\displaystyle
 m\mathcal T_m^\sigma=-\frac{15f B_{2,\Delta}}{\sqrt{\Delta}}\,
 C_m L_p(2,\chi_d\omega^{-1})\,
 \frac{1-p^{-2}\sigma(\sqrt d)/\sqrt d}{1-p^{-2}\chi_d(p)}.}
\]
There is no coprimality assumption between $\Delta,d,m$.
For $p\nmid d$ the fraction is one. For $p\mid d$ its two values
are $1\pm p^{-2}$ and have mean one.
\end{introtheorem}
The proof is completed in Theorem~\ref{t:sum13}.
The local calculation below is independent of the modular input.
It is useful when the lifts of several marked sections coincide
after reduction.

\begin{introtheorem}[Finite diagrams of specializations]\label{t:orbit15}
Let $p$ be any prime, let $S$ be a finite set of roots of unity in a finite
Galois extension of $\Q_p$, all different from $1$. On $U=\mathbb P^1\setminus\{0,1,\infty\}$ over
$\Z_{(p)}$ choose one rational motivic lift of the ordered symbol
$\{1-t,x\}$ to the pair of the torus in $x$ with sections $1,t$.
For each $s$ work first over the field. Put $N_s$ equal to
the order of $s$. From the specialization subtract $1/N_s$ times
the pullback by $x\mapsto x^{N_s}$ of the one-section lift
of the specialized symbol, as in
Proposition~\ref{p:aux}. Denote the resulting terminal point
class by $b(s)$. It extends uniquely with rational coefficients
to the local ring. In the comparison coordinate of
Lemma~\ref{l:pt} in degree one and twist two,
\[
              u_0(b(s))=\Li_2^{\rm Col}(s)
                              \qquad(s\in S).
\]
Consequently for every $(a_s)_{s\in S}\in\Q^S$,
\[
             u_0\left(\sum_s a_s b(s)\right)
                         =\sum_s a_s\Li_2^{\rm Col}(s).
\]
The orders may all be divisible by $p$, including pure powers of $p$.
\end{introtheorem}
The proof is in Proposition~\ref{p:aux}, using
Lemma~\ref{l:diagram15}. Besser and de Jeu already treat arbitrary
roots of unity, in higher weights as well, with a sign convention
for their symbols \cite[Theorem 1.12, Remark 1.13]{BdJ}.
Our purpose in weight two is to determine the sign for the
specified boundary and comparison coordinate. The proof uses a
finite diagram on which the power map need not be bijective.

\begin{introtheorem}[Direct transfer at arbitrary length $p^a$]\label{t:power16}
Under the hypotheses of Theorem~\ref{t:trace15}, let $a\ge1$
and let $\varsigma$ be a Galois automorphism of the common
local field acting by $x\mapsto x^{p^a}$ on the residue field.
Define $U_{[a]}$ by the same signed sum with each column formed
from one digit of length $p^a$ as in Proposition~\ref{p:power16}.
Form $\mathcal T_m^{[a],\varsigma}$ by using $p^{-3a}$ in place
of $p^{-3}$ and $U_{[a]}(P,\varsigma P)$ in place of
$U(P,\sigma P)$. Then
\[
 m\mathcal T_m^{[a],\varsigma}
   =-\frac{15fB_{2,\Delta}}{\sqrt\Delta}\, C_m L
        \frac{1-p^{-2a}\varsigma(\sqrt d)/\sqrt d}
             {1-p^{-2}\chi_d(p)} .
\]
\end{introtheorem}
Section~\ref{s:height16} proves the result. In particular
the denominator is independent of the digit length.

\subsection{A second choice of good level}
Let $p\ne3$, including $p=2$. In the preceding notation use
$\omega(x)\equiv x\bmod4$ with values in $\{1,-1\}$ when $p=2$.
Take the four maps $h(z)=z,(z+j)/3$ for $0\le j<3$, with signs
$\varepsilon_h=1,-1,-1,-1$ in this order. Put
\[
 t=(\eta(z)/\eta(3z))^{12},\quad x=t/(t+27)^2,\quad
 G_*=-D\log t,\quad T=(t-27)/(t+27).
\]
The two-variable digit of length $p^a$ in
Section~\ref{s:binary17} uses $(2n)!(3n)!/(n!)^5$. Denote its
fourth column above the last entry by $B_h=(B_{h,0},B_{h,1},B_{h,2})^t$,
from the arguments $x(hz)$ and its $\varsigma$-conjugate. Define
\[
 \begin{aligned}
 E_h&=T(hz) B_{h,1}+
     \frac{c_z-D\log(G_*(hz))}{h' G_*(hz)} B_{h,0},
   &c_z&=(2\pi\operatorname{Im} z)^{-1},\\
 \mathcal T_{m,3}^{[a],\varsigma}
   &=-\frac{3p^{-3a}}{2w(D_m)}
      \sum_{[Q]}\eta_\Delta(Q)\sum_h\varepsilon_h E_h(z_Q).
 \end{aligned}
\]
The CM row is interpreted algebraically by the graph functional,
using the continued projection at singular arguments.
For ramified pairs use continuation in both variables whenever
the direct division is outside its domain, even for two units.
Equality of reductions need not imply $v_2(f^{2^a}/g-1)\ge1$.

\begin{introtheorem}[Level three and the dyadic prime]\label{t:binary17}
For $\Delta,d,m$ as in Theorem~\ref{t:trace15}, any prime $p\ne3$,
$a\ge1$ and any lift $\varsigma$ of the $p^a$-power residue map,
\[
 \boxed{\displaystyle
 m\mathcal T_{m,3}^{[a],\varsigma}
   =-\frac{15 fB_{2,\Delta}}{\sqrt\Delta}\,C_m L\,
       \frac{1-p^{-2a}\varsigma(\sqrt d)/\sqrt d}
            {1-p^{-2}\chi_d(p)} .}
\]
The value is independent of the auxiliary marking. For $p\ge5$
it agrees with Theorem~\ref{t:power16}.
\end{introtheorem}
The proof ends in Section~\ref{s:binary17}. Thus at $p=2$ the
one-step formula \eqref{e:40} holds with level three for odd $d$
and after the full inertia average for even $d$. We impose no
regularity on a level-two model in residue characteristic two.

\section*{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}
\node[ext,text width=39mm] (a) at (-4.65,0) {Rigid regulators\\\cite[\S\S3.5,3.7]{DM}};
\node[ext,text width=39mm] (b) at (0,0) {Absolute class\\\cite[Prop.\ 3.8]{BK}};
\node[ext,text width=39mm] (c) at (4.65,0) {Modular charts\\\cite{CC16,Mai16}};
\node[mid,text width=39mm] (d) at (-4.65,-1.65) {Point and boundary\\\ref{l:pt}, \ref{l:diagram15}};
\node[mid,text width=39mm] (e) at (0,-1.65) {Filtered top form\\\ref{l:top13}};
\node[mid,text width=39mm] (f) at (4.65,-1.65) {Division and residue\\\ref{p:cal16}--\ref{l:anchor13}};
\node[main,text width=39mm] (g) at (-4.65,-3.3) {Point symbols\\\ref{p:aux}, Theorem~\ref{t:orbit15}};
\node[mid,text width=39mm] (h) at (0,-3.3) {Rational identity\\\ref{l:roots14}, \ref{p:global13}};
\node[mid,text width=39mm] (i) at (4.65,-3.3) {Marked graph\\\ref{p:disc13}, \ref{l:product15}};
\node[main,text width=73mm] (j) at (0,-5) {Signed trace at every conductor\\\ref{t:sum13}, Theorem~\ref{t:trace15}};
\node[main,text width=73mm] (k) at (0,-6.65) {Composition and longer digits\\\ref{p:power16}, Theorem~\ref{t:power16}};
\draw[arr] (j)--(k);
\foreach \x/\y in {a/d,b/e,c/f,d/g,e/f,e/h,f/i,e/i,g/h,g/j,h/j,i/j}
  \draw[arr] (\x)--(\y);
\end{tikzpicture}
\end{center}
Dashed boxes are external inputs, thin borders are intermediate
arguments and thick borders indicate the main results.
The arrow from the modular charts uses
Lemma~\ref{l:rig} for the commutant and Lemma~\ref{l:top13}
for the three pulled-back forcing classes. The point-symbol calculation also uses \ref{t:cyclo} and
\ref{c:ram}. The graph calculation also uses \ref{l:diagram15}, \ref{l:graph},
\ref{p:pr} and either \ref{p:disc} or the direct argument
of Section~\ref{s:product15}. For the rational identity we use
Borel injectivity with the regulator comparison \cite{Bor,Bur}.
The preliminary reduction \ref{t:reduce} explains the normalizations.
The independent finite test \ref{p:recover14}--\ref{ex:three16}
checks the period but is not an input to Theorem~\ref{t:trace15}.

\begin{center}
\begin{tikzpicture}
\node[mid,text width=40mm] (a) at (-4.65,0) {Binary quotient\\\ref{l:psi17}};
\node[mid,text width=40mm] (b) at (0,0) {Binomial projection\\\ref{l:binom17}};
\node[ext,text width=40mm] (c) at (4.65,0) {Good level at two\\\cite{CC16,BK}};
\node[mid,text width=60mm] (d) at (-3.5,-1.55) {Extended binary digit\\\ref{p:bin17}};
\node[mid,text width=60mm] (e) at (3.5,-1.55) {Level-three forcing\\\ref{l:level17}, \ref{p:cal16}};
\node[main,text width=92mm] (f) at (0,-3.1) {Level-three trace, Theorem~\ref{t:binary17}\\with the pair and graph arguments above};
\foreach \x/\y in {a/d,b/d,c/e,d/f,e/f}\draw[arr] (\x)--(\y);
\end{tikzpicture}
\end{center}
The second diagram replaces the division and modular chart in
the first. It also uses the point calculation at two in
Proposition~\ref{p:aux}, the rational identity and the marked
graph. The tests in Section~\ref{s:checks17} are separate.

\section{The point coordinate}
Use the diagram of rigid syntomic cohomology
\cite[\S\S3.5,3.7]{DM}. The differential of a homotopy is the
first map minus the second. In the comparison leg we write
specialization minus extension, the negative of the arrow in
\cite[(3.5.3.c)]{DM}. Negate the corresponding homotopy in
passing between conventions, for both the source and the
target of a trace. Let $K$ be finite unramified over
$\Q_p$, $\sigma$ its arithmetic Frobenius and $K'/K$ totally
ramified after enlarging $K$ if necessary. For a smooth proper
surface with good reduction over $\cO_{K'}$ take the filtered
de Rham complex, a rigid complex over $K$ with Frobenius $\phi$,
and a common comparison complex over $K'$. Put $A=1-p^{-3}\phi$
and write $\iota$ for extension. A degree-three cocycle satisfies
\[
 dx=db=0,\quad dv=A b,\quad du=\spc x-\iota b .
\]
Here $x\in\Fil^3$ and $v,u$ have degree two. The operator $A$ is
$\Q_p$-linear.

\begin{lemma}\label{l:pt}
Write $x=dw$, $b=dy$, with $w$ filtered. The coordinate
\[
 u_0=[u-\spc w+\iota y]+\iota A^{-1}[v-Ay]
\]
exists, is independent of choices and gives an isomorphism to
$H^2_{\dR}(Y/K')$. Over $K$ the one-cone coordinate is $Au_0$.
\end{lemma}
\begin{proof}
The third Hodge step vanishes on a surface in degrees two and three.
The slopes in these degrees are at most two by the smooth proper
bounds (or exterior powers for the elliptic square).
Iterating $p^{-3}\phi$ through the residue degree gives only
eigenvalues of strictly negative valuation, so $A$ is invertible.
The equation for $v$ kills $[b]$. Both primitives exist. Applying
$d$ to the two brackets gives zero. A closed change $z$ of $y$
changes them by $\iota[z]$ and $-A[z]$, which cancel. A closed
filtered change of $w$ has zero class. Subtract the cone boundary
determined by $w,y$. The remaining closed pair is taken modulo
$(-Az,\iota z)$ in the order $(v,u)$. Each coset has a unique
representative in cohomology with first entry zero by invertibility
of $A$. The formula gives its second entry. Over $K$ take $v+Au$
after this reduction.
\end{proof}
\subsection{A relative formula in the presence of two endomorphisms}
\label{s:diagram15}
Here is a way of keeping track of all constants when sections have
coincident reductions. It also gives a second argument for the
comparison at ramified points. All the restrictions in this
subsection can themselves be maps of smooth diagrams. We use the
filtered, rigid and comparison complexes of
\cite[Propositions 3.3.2 and 3.5.2, Remarks 3.3.4, 3.5.3 and 3.5.4]{DM}.
In particular the objects of each diagram must be smooth over the
valuation ring. They need not be proper. We use the fibre of the
restriction map, including for a disjoint union of source sections.
This mapping fibre can differ from the cohomology of the complement of
their union. Repeated specializations are allowed.

Write $r:C_X\to C_Y$ for restriction and put
$C_{X,Y}^j=C_X^j\oplus C_Y^{j-1}$ with differential
$(x,w)\mapsto(dx,rx-dw)$. The arrow
$\delta:H^{j-1}(C_Y)\to H^j(C_{X,Y})$ sends $z$ to $(0,z)$.
The residue field is finite. Extend rigid cohomology from the
unramified field to a finite Galois field $K'$ and let $\sigma$
be any lift of arithmetic Frobenius. In twist $i$ write
$A=1-p^{-i}\phi$ on the unramified leg and
$A'=1-p^{-i}(\phi\otimes\sigma)$ on the extended leg. The tensor
uses a semilinear map on each factor, so $A'\iota=\iota A$.
In the next lemma all cohomology groups without subscripts are
rigid with extended coefficients.

\begin{lemma}[Relative specialization and a second lift]\label{l:diagram15}
Let $c$ be an absolute syntomic class of degree $j$, twist $i$
on $X$, whose filtered component $x$ lifts to $(x,w)$ on $(X,Y)$.
Suppose the filtered cohomology on $Y$ vanishes in degrees
$j-1,j$, and $A$ is invertible on its unramified rigid cohomology
in both degrees. Write $u_Y$ for the comparison coordinate of
$r c$ as in Lemma~\ref{l:pt}. Put $a=\spc[(x,w)]$. Then
\[
                        A'(a+\delta u_Y)=0 .
\]
Let $M$ be an endomorphism of the extended rigid cohomology
sequence of the pair, commuting with $\phi\otimes\sigma$.
Suppose $B=1-p^{-i}M$ kills the absolute image of $a$, and
$A'$ is injective on $\operatorname{im}\delta$. Then
\[
                         Ba=-\delta B u_Y.
\]
If $B$ is also invertible on $H^{j-1}(Y)$ and on the image
of $r$ there, the last identity determines $u_Y$ modulo that
image. No assumption that $M$ permutes the components of $Y$
is necessary.
\end{lemma}
\begin{proof}
Choose on $X$ the cochains of Section~2 and write $rb=dy$.
Use the same specialization diagram on $X,Y$ and the pair.
For $h=\iota v+A'u$ one has
\[
 dh=\iota A b+A'(\spc x-\iota b)=A'\spc x.
\]
After subtracting the relative differential of $(h,0)$ the
class $A'a$ is represented by $(0,A'\spc w-rh)$. On $Y$ the
opposite of the second component has class
\[
 [rh-A'\spc w]
   =\iota[rv-Ay]+A'[ru-\spc w+\iota y]
   = A' u_Y .
\]
Each bracket is closed by $d v=A b$, $d u=\spc x-\iota b$
and $d w=rx$. This calculation uses the map of homotopy fibres
defined by $A'\iota=\iota A$. In particular it can be performed
with functorial complexes on the diagram, or in any simultaneous
resolution. If the restriction square commutes only up to a
homotopy the image of $w$ includes the correction described
in Section~\ref{s:square15}. Changing the sign convention of
only one of the two fibres would reverse the formula.

Set $b'=a+\delta u_Y$. Exactness gives $B b'\in
\operatorname{im}\delta$ because the absolute image vanishes.
By commutation $A'B b'=B A'b'=0$. Injectivity on the indicated
image gives $B b'=0$. Finally, $\ker\delta=\operatorname{im}r$,
so $\delta Bz=0$ is equivalent to $z\in\operatorname{im}r$ under
the final invertibility conditions.
\end{proof}

In our two uses $A'$ is automatically invertible on
$\operatorname{im}\delta$. Indeed some power of $\sigma$ is the
identity and then the corresponding iterate of
$p^{-i}(\phi\otimes\sigma)$ is linear with all eigenvalues of
negative valuation on $H^{j-1}(Y)$. This holds for each stable
quotient as well. Use
$(1-D)(1+\cdots+D^{h-1})=1-D^h$ with this iterate.
For the surface $i=3$ and the relevant slopes are at most two.
For the multiplicative pair $i=2$ and they are zero and one.
The lemma only requires this estimate on $Y$, not on $X$.

\section{The graph over a curve}\label{s:graph}
Let $X\to S$ be smooth proper over a smooth lifted affine curve, with
smooth integral model over the unramified base. Work locally on a
smooth frame with a dagger lift $\varphi$ on the base. Use
specialization to rigid cohomology and the proper smooth
Gauss--Manin connection. A supersingular fibre is allowed.
Let $C$ be the rigid complex of the source. On the tube of the graph
of special-fibre Frobenius in the product over $\varphi$ take the
rigid complex $B$ and
\[
             i=\operatorname{pr}_1^*,\qquad j=\operatorname{pr}_2^*.
\]
The latter includes the scalar twist. These are total complexes of
overconvergent forms with sheaf resolutions where needed. We use
the smooth frame realization of rigid cohomology with descent and
change of frame \cite{DM,LS}. We give the additional filtration and
point calculations.

\begin{lemma}\label{l:graph}
The first map is a quasi-isomorphism, also on the two graded pieces
for the filtration by base differentials. Frobenius is represented by
$C\xrightarrow{j}B\xleftarrow{i}C$. This roof restricts to the
fibre roof at a section $P$ with $\varphi(P)=\sigma P$.
\end{lemma}
\begin{proof}
Take small affine charts of the source and smooth relative
coordinates in the target about its Frobenius image. Locally lift the
target coordinates and subtract these lifts in the second factor.
Formal \'etaleness identifies the tube over the chart with a
relative open unit polydisc in the differences $z$. This assertion
is over the intersection being used.

Write first-factor differentials before $dz$. At positive
weight $m=|\nu|+|J|$ on $z^\nu dz_J$ contract with
$\sum z_i\partial_{z_i}$ and divide by $m$, with sign
$(-1)^b$ for first-factor form degree $b$. Cartan's identity gives
$dH+Hd=1-\operatorname{ev}_0^*$, the last map being evaluation
followed by constant extension. Terms differentiating first-factor
coefficients cancel by the change of $b$ by one. The remaining Lie
derivative multiplies each term by $m$. For $0<r<r'<1$ the loss is
bounded by $\sup_{m\ge1}m(r/r')^m$ up to the fixed radius change for
a differential. Thus the operation converges on the open polydisc,
locally over each strict neighbourhood where the coordinates exist.
It retains base factors. This proves the claim for relative forms
and forms with one base factor separately. These local
quasi-isomorphisms are induced by the same map $i$. Passing to
sheaves and derived sections glues the maps without gluing the
chosen homotopies. The two projections reduce on the graph to
identity and Frobenius. Functoriality of frames gives the roof.
Restricting the product and the projections to $P,\sigma P$
gives precisely the fibre diagram.
\end{proof}

\begin{proposition}[The filtered input and the unfiltered primitive]\label{p:pr}
Suppose a syntomic class has a filtered representative $x$ of degree
three whose specialization contains one base form and whose
restriction to each fibre vanishes as a cochain. Use compatible
pullback models. There is a representative in the comparison cone with
\[
                 D h=i\spc x-p^{-3}j\spc x .                 \tag{1}
\]
Writing $\xi$ for the relative class of the base-form coefficient,
$\alpha=i^{-1}[h_{\rm rel}]$ satisfies
\[
 \nabla\alpha=\xi-p^{-3}\Phi_\varphi\varphi^*\xi,\qquad
 \alpha(P)=(1-p^{-3}\Phi_\sigma)u_0(P)                         \tag{2}
\]
at such an unramified section. Here $\Phi_\sigma$ includes the
scalar action.
\end{proposition}
\begin{proof}
Over $K$ eliminate the intermediate rigid component. In a model
with a chain map for Frobenius use
$h=v+(1-p^{-3}\phi)u$, whose differential is
$(1-p^{-3}\phi)\spc x$. Equivalently take the homotopy fibre of
the difference of the maps. Replacing the target by $i$ induces
a quasi-isomorphism by the cone exact sequence. In this model
the difference is the right side of (1). If the original input is
$x+Dw$, subtract the cone boundary with first entry $Dw$ and
second entry $(i-p^{-3}j)\spc w$.

Both terms of (1) vanish modulo base forms, so $h_{\rm rel}$
is closed. Use $D=\delta+(-1)^a d$ in \v Cech degree $a$. In the
kernel of relative projection identify $dt\wedge w$ with
$(-1)^a dt\otimes w$ in the shifted complex. Indeed $\delta$
increments $a$ while $d$ moves past $dt$ with a minus sign.
The connecting map sends a relative class to the base-form
coefficient of the differential of a lift. This is the
Gauss--Manin connection. Apply it to $h$ and use (1), transporting
through $i$. Pullback of the base form contributes $d\varphi$,
giving the first equality of (2). On the fibre $x$ vanishes.
Restrict (1) and apply Lemmas~\ref{l:graph} and \ref{l:pt}.
\end{proof}

The contraction need not preserve the filtration.
Contraction lowers form degree. A term
of simplicial degree one and form degree two need not lie in the
third Hodge step. We only filter the input. In the mapping fibre
with differential $(x,z)\mapsto(Dx,x|_P-Dz)$ a representative
$(x,0)$ is available. Replacing $x$ by $x+Dw$ changes its boundary
by $w|_P$. A prescribed arithmetic relative class can differ by a
point class. Equality of absolute classes does not determine it.

\section{Motion inside the tube of a fibre}
Use one comparison diagram over the tube of the common special fibre.
Its rigid leg is the rigid complex of that fibre. By smooth frame
comparison the other leg can be represented by forms on the tube.
Two sections lifting the same point have the same rigid leg.
Use this identification, including its comparison homotopy.
Denote parallel transport on relative cohomology by $\tau$.

\begin{proposition}\label{p:disc}
Suppose relative cohomology has a horizontal Taylor basis on the
open residue disc and $x$ is as in Proposition~\ref{p:pr}. For points
$P_0,P$ on this disc over a common finite extension,
\[
 u_0(P)=\tau_{P_0,P}u_0(P_0)+
                   \int_{P_0}^{P}\tau_{t,P}\xi(t).
\]
\end{proposition}
\begin{proof}
Restrict the quadruple to this model, keeping $x$ on its filtered
leg. On the constant rigid leg $[b]=0$ by Lemma~\ref{l:pt}.
Choose $dy=b$ there. Replace $u,v$ by $u+\iota y,v-Ay$.
The new $v$ is closed and constant on the rigid leg, and the new
$u$ satisfies $Du=\spc x$ on the comparison leg. Equivalently
pull back along the inclusion of the special point into the base,
using the full tube as frame for its image. Thus the lift of
the second section does not change the class of $v$.

The relative part of the new $u$ is closed with covariant derivative
$\xi$ by the sign calculation after (1). The image of $A^{-1}[v]$
is horizontal since a closed absolute class has zero connecting
image. The sum of these sections therefore has derivative $\xi$
and gives the point coordinates. In a Taylor basis integrate $t^n$
to $t^{n+1}/(n+1)$. The estimate of Lemma~\ref{l:graph} gives
convergence on every smaller closed disc. Fixing constants at
$P_0$ and returning to the original frame proves the formula.
\end{proof}
This uses the Taylor isomorphism of a convergent isocrystal.
Arbitrary analytic equations need not have this radius. The same
calculation works for the logarithmic pair below given its comparison
diagram in degree two and twist two. Its relative degree-one group
has slopes zero and one and the next group vanishes.

\section{The cyclotomic factor at arbitrary conductor}\label{s:cyclo}
We give a displaced-root proof in the normalization of Coleman
\cite{Col}. The purpose is control of bad reductions of the
arguments. We do not claim a new interpolation theorem. We use the
Coleman continuation principle and the Kubota--Leopoldt interpolation
formula \cite[Ch.~5]{Wash}, with $\omega$ the Teichm\"uller
character at odd primes. At two use the character of modulus four
taking odd $x$ to the sign congruent to $x$ modulo four, with the
interpolation normalized by the displayed negative special values. A bar denotes an
inverse character on the units, extended by zero.

\begin{theorem}\label{t:cyclo}
Let $\chi$ be primitive of conductor $f>1$, $s\ge2$ integral, with
$\chi(-1)=(-1)^{s-1}$. Put $\tau(\chi)=\sum_a\chi(a)\zeta_f^a$.
Then, with all roots embedded compatibly,
\[
 (1-\bar\chi(p)p^{-s})\sum_{a\in(\Z/f)^\times}
 \chi(a)\Li_s^{\rm Col}(\zeta_f^a)
 =\tau(\chi)L_p(s,\bar\chi\omega^{1-s}).
\]
No restriction on $v_p(f)$ is needed.
\end{theorem}
\begin{proof}
\emph{A bounded measure.} On $|z|\le1$, $|1-z|=1$, the rule
\[
 \mu_z(a+p^m\Z_p)=\frac{z^a}{1-z^{p^m}}\qquad(0\le a<p^m)
\]
is compatible under refinement by the geometric sum identity. The
denominators have norm one since in characteristic $p$ only $1$
maps to $1$ under a power of Frobenius. Thus the measures have norm
at most one, uniformly in $z$. Integrating a continuous function on
the units gives an analytic function on this affinoid by uniform
approximation by locally constant functions. On $|z|<1$ direct
summation, excluding the multiples of $p$, gives
\[
 \int_{\Z_p^\times} x^{-s}d\mu_z=
 \Li_s^{\rm Col}(z)-p^{-s}\Li_s^{\rm Col}(z^p)=F_s(z).
\]
For precision about this continuation, put $F_0(z)=
z/(1-z)-z^p/(1-z^p)$. It agrees on the affinoid with the
integral of $1$ over the units by the power series and the
identity theorem. Denote the integral of $x^{-s}$ there by
$I_s$. Then $dI_s=I_{s-1}\,d\log z$ by the same argument,
with a removable singularity at zero. In fact each $I_s$ extends to a strict
neighbourhood. Write $t=1-z$, so the affinoid is $|t|=1$.
The initial $I_0$ is rational without a pole on this annulus.
Inductively the derivative of $I_s$ extends to a larger
annulus since $I_{s-1}(0)=0$ in the $z$ coordinate. Its Laurent
residue is zero because it already has a primitive on $|t|=1$.
Divide each remaining Laurent coefficient by its nonzero
integer exponent after shifting the index by one. The loss
grows at most linearly in the absolute index, so the integral
converges on a slightly smaller enlargement. Its constant
is fixed at $z=0$. The resulting overconvergent function and
the indicated Coleman difference agree on the open disc at
zero. By the continuation principle for Coleman functions
\cite{Col} they agree on the good tube. For $x^k$, $k>0$, the same calculation gives
$\Li_{-k}(z)-p^k\Li_{-k}(z^p)$ with
$\Li_{-k}(z)=(z\,d/dz)^k z/(1-z)$.

\emph{Displacing the arguments.} Fix a prime $\ell\nmid fp$ and a
primitive $\ell$th root $\rho$. Use only
$z_{av}=\zeta_f^a\rho^v$ with $a$ a unit and $1\le v<\ell$.
The reduction of the $\ell$-part has order $\ell$ whereas the rest
has order dividing $f$. Hence these arguments are in the good
domain even for $f=p^b$. Distribution gives for $j=s,-k$
\[
 \sum_{a,v}\chi(a)\Li_j(z_{av})
 =(\bar\chi(\ell)\ell^{1-j}-1) S_j,\qquad
 S_j=\sum_a\chi(a)\Li_j(\zeta_f^a).
\]
Indeed summing over all $v$ in the power series selects multiples
of $\ell$, giving $\ell^{1-j}\Li_j(z^\ell)$. Continue this identity
and remove $v=0$, then change variable $a\mapsto\ell a$.
Replacing all arguments by their $p$th powers multiplies the
displayed sum by $\bar\chi(p)$. If $p\nmid f$ this is permutation.
If $p\mid f$, primitivity supplies a unit $u\equiv1\bmod f/p$
with $\chi(u)\ne1$. Multiplying $a$ by $u$ leaves every $p$th
power fixed, so the sum vanishes. This last argument is made on
displaced roots and never evaluates a pole.

\emph{The negative integers.} As a formal expansion at $t=0$,
\[
 \sum_a\chi(a)\frac{\zeta_f^a e^t}{1-\zeta_f^a e^t}
 =\tau(\chi)\frac{\sum_{r=1}^f\bar\chi(r)e^{rt}}{1-e^{ft}} .
\]
To see this, first expand in a variable $X$ at zero and use the
primitive Gauss sum for each exponent, then substitute $X=e^t$
in the rational identity. The coefficient of $t^k/k!$ on the
right is $-\tau(\chi)B_{k+1,\bar\chi}/(k+1)$, so
$S_{-k}=\tau(\chi)L(-k,\bar\chi)$.

\emph{Taking the limit.} Use $k=(p-1)p^m-s>0$, with $m\ge1$. Then $x^k$
converges uniformly to $x^{-s}$ on the units and
$\ell^{k+1}\to\ell^{1-s}$. The congruence $k+1\equiv1-s\bmod p-1$ at odd primes
becomes $k+1\equiv1-s\bmod 2$ at two. Indeed $2^m$ is even,
and an odd unit raised to $2^m$ tends uniformly to one by
squaring its square in $1+8\Z_2$. Thus $\omega^{k+1}=\omega^{1-s}$
in both cases. Interpolation gives
\[
 (1-\bar\chi(p)p^k)L(-k,\bar\chi)=L_p(-k,\bar\chi\omega^{1-s}).
\]
The branch is continuous at $s>1$. Sum the moment identities
with the displaced weights and pass to the limit. The common
factor $\bar\chi(\ell)\ell^{1-s}-1$ is nonzero since its first
term has complex absolute value less than one. Cancelling proves
the assertion.
\end{proof}

\begin{corollary}\label{c:ram}
For the negative fundamental discriminant of Section 1 one has
\[
 S_2=\frac{\sqrt d\,L}{1-\chi_d(p)p^{-2}} .
\]
In particular $S_2=\sqrt d\,L$ if $p\mid d$, including $d=-p$.
\end{corollary}
\begin{proof}
Quadratic reciprocity in the usual Gauss sum convention gives
$\tau(\chi_d)=\sqrt d$, and the character is real. The denominator
is nonzero in every case.
\end{proof}

\subsection{An independent finite check}
For odd $p\mid f$ fundamental, $q=p^m$, put $h=f\ell/p$. At every
displaced argument $Z=z_{av}^q$ one has $Z^h=1$, $Z\ne1$.
Differentiating the geometric sum gives
$(1-Z)^{-1}=-h^{-1}\sum_{j=1}^{h-1}jZ^j$.
Using this identity before taking the Gauss sum gives the following
normalized displaced moment modulo $q$:
\[
 -\frac1h\sum_{\substack{1\le i<q\\p\nmid i}} i^{-2}
 \sum_{j=1}^{h-1}j\chi_d(i+qj)
       \big(\ell{\bf1}_{\ell\mid i+qj}-1\big) .
\]
The division by $\sqrt d$ here is symbolic and exact. The displaced
Gauss trace of each residue class is in $\sqrt d\,\Z_p$, by the
same calculation at every finer level. This explains why there is
no loss at the ramified prime. The script \texttt{ramified12.py}
divides by a unit displacement factor and compares with
$-B_{k+1,\chi_d}/(k+1)$ for $k=(p-1)p^{m-1}-2$.
Euler's theorem on units modulo $p^m$ justifies this finite exponent.
For $(-7,7),(-11,11),(-19,19)$ the normalized residues are respectively
$67\bmod343$, $54\bmod121$, $141\bmod361$. The log includes seven
other pairs, each with two independent choices of $\ell$.
These computations test only the cyclotomic normalization.

\section{A conductor series and its exact scope}
Put $\chi_1=\chi_\Delta,\chi_2=\chi_d$, allowing common
ramification. We first compute the local factors of the signed
Epstein sum $Z_m(s)$ and then vary the conductor.

\subsection{A direct local recurrence without isogeny edges}\label{s:roots14}
We give a second proof for use at every conductor. The analytic
genus factorization is classical. In particular Kaneko and
Mizuno \cite{KM} give explicit genus-character $L$-functions in
general quadratic orders. Here the aim is to verify the local
factors in exactly our lattice and stabilizer normalization,
including the common prime two.

For $D=m^2\Delta d$ put
\[
 Z_m(s)=\frac1{w(D)}\sum_{[Q]\in\mathcal C(D)}\eta_\Delta(Q)
  \sum_{(u,v)\in\Z^2\setminus\{(0,0)\}} Q(u,v)^{-s},\qquad \Re s>1.
\]
Here $\mathcal C(D)$ denotes proper classes of positive primitive
integral binary quadratic forms of discriminant $D$, $w(D)$ the
number of units of the order, and $\eta_\Delta$ the genus
character evaluated on an integer represented by the form and
prime to $2D$. Such a value exists by choosing vectors locally
and applying the Chinese remainder theorem.
Primitivity below concerns a represented vector unless explicitly
applied to a form. For a prime $\ell\nmid m$ write $a=\chi_\Delta(\ell)$,
$b=\chi_d(\ell)$, $X=\ell^{-s}$. Let $P_r(X)$ be the signed local
primitive representation series at $\ell$ for $D_r=D\ell^{2r}$,
including the constant coefficient one.

\begin{lemma}\label{l:roots14}
In $\Z[[X]]$ one has
\[
 \begin{aligned}
 P_0&=\frac{1-X^2}{(1-aX)(1-bX)},\\
 P_1&=1-X^2+(\ell-ab)X^2P_0,\\
 P_r&=1-X^2+\ell X^2P_{r-1}\quad(r\ge2).
 \end{aligned}
\]
Consequently the three edge relations are dispensable for the
calculation of the scalar conductor series and its rational
regulator consequence.
\end{lemma}
\begin{proof}
\emph{Step 1. The counting convention.}
A primitive vector representing $n$ is the first column of a
determinant-one basis. Changing the second column by a multiple
of the first gives the description
\[
 [n,B,C],\qquad B\bmod 2n,\qquad
 C=(B^2-D_r)/(4n)\in\Z,\qquad \gcd(n,B,C)=1 .
\]
Conversely each residue satisfying the conditions gives one
orbit. Automorphisms act freely on nonzero vectors, accounting
for $w(D_r)$. The parity is fixed. The Chinese remainder theorem
therefore combines the choices at the prime powers exactly once.
For a prime discriminant in $\Delta$ at $\ell$ with $\ell^k\Vert n$,
$k>0$, use the unit $C$ at $\ell$. Indeed $\ell\mid B$ and
primitivity forces $C$ to be a unit. The local character there
equals the character on $(B^2-D_r)/(4\ell^k)$ times that on
$n/\ell^k$. At primes of $\Delta$ outside $n$, evaluate on $n$.
This proves multiplicativity of signed counts. The same rule
works at two by the following unit calculation. Over
$\Z_2$ take a primitive vector representing an odd value $u$
and complete it to a determinant-one basis. If $2\mid\Delta$
then the middle coefficient is even and completing the square
gives $u(X^2-EY^2)$ with $E=D_r/(4u^2)$. A local character
of conductor four occurs when the dyadic component of $\Delta$
is $-4$. Then $E\equiv0,3\bmod4$, according as $2$ divides
$dm\ell^r$ or not. Every odd $X^2-EY^2$ is $1\bmod4$.
For a local component $\pm8$, $E$ is even. If $dm\ell^r$ is
even then $8\mid E$. For odd $dm\ell^r$ one has
$E\equiv\pm2\bmod8$, with the sign of that component since
the odd discriminant remaining after extracting the dyadic
component is $1\bmod4$. An odd represented value divided by $u$
is $1$ or $1-E\bmod8$ and both have positive local character.
At an odd prime dividing $\Delta$ the corresponding argument
reduces the form modulo the prime to a unit times a square.
This proves independence of every local choice. Scaling
$D_r$ by a square of an $\ell$-unit changes neither the counts
nor the signs at $\ell$, by scaling the root and the last
coefficient by the unit and its square. Finally, restoring all
vectors multiplies the series by $\zeta(2s)$.

\emph{Step 2. The initial factor.}
At $r=0$, apply the discriminant congruence directly. If $ab=1$, the two roots have
weight $a^k$ at every $k>0$. For $ab=-1$ there are none.
When just one character vanishes there is one root at $k=1$
and none higher. Its weight is the other character at $\ell$,
since the two genus characters agree on represented units by
the discriminant square congruence. To see the count at two in
this one-character case, write $D=4D'$ with $D'\equiv3\bmod4$
or $D'\equiv2\bmod4$. The unique choice of parity of $B/2$
makes $((B/2)^2-D')/2$ odd, and a square congruent to $D'$
modulo four is impossible. In the odd discriminant split case
the count is two at every positive exponent: an odd square root
modulo $2^{k+2}$ has four choices when $D\equiv1\bmod8$,
identified in pairs modulo $2^{k+1}$. The four-root statement
starts modulo eight. At each step translation by $2^{k+1}$
pairs the roots with opposite next bits, and each surviving
root has two lifts.

For $a=b=0$ the signed
series is $1-X^2$. To check this at an odd prime write
$D=\ell^2 D'$, $\ell\nmid D'$. At degree one the form is
imprimitive. At degree two the sum is
$\sum_{t\bmod\ell}(\frac{t^2-D'}{\ell})=-1$, by counting
$(t-y)(t+y)=D'$. In higher degrees the final digit of the unit
root varies the last coefficient over all residues modulo $\ell$.
The nonzero terms cancel.

At a common two write $D=16D'$ and $k=h+2$. Degree one is
again impossible. Put $B=4t$, so $t$ runs modulo $2^{h+1}$
and $(t^2-D')/2^h$ must be odd. At $h=0$ there is one residue.
For $D'$ odd it is even and $D'\equiv1\bmod4$. For $v_2(D')=1$
it is odd. In either case the last coefficient is $3\bmod4$
and one can use the character of $-4$. For $v_2(D')=2$ it is
$5\bmod8$ and one can use either character of conductor eight.
All three signs are negative. For odd $D'$ the case $h=1$ is
impossible, and for $h\ge2$ translation by $2^h$ changes the
last coefficient by $2\bmod4$. For $v_2(D')=1$ only $h=1$
occurs, with opposite signs at $0,2$. For $v_2(D')=2$ only
$h\ge2$ can occur among positive $h$. Write $t=2v$ and translate
$v$ by $2^{h-1}$. The change is $4v+2^h\equiv4\bmod8$, since
$v$ is even for $h=2$ and odd for $h>2$. This proves cancellation.

\emph{Step 3. A conductor step.}
Let $r\ge1$ and $D_*=D_{r-1}$. At $k=1$ the last coefficient
is divisible by $\ell$ for every integral choice. For odd $\ell$
this follows from $\ell\mid B$. At two put $B=2t$. Then
$C=(t^2-D_*)/2$ and an even numerator is a multiple of four
since $D_*\equiv0,1\bmod4$. At $k=h+2$ put $B=\ell t$. The test is
\[
 t\bmod 2\ell^{h+1},\qquad
 C=(t^2-D_*)/(4\ell^h)\in\Z_\ell^\times,\qquad t^2\equiv D_*\bmod4 .
\]
For $h=0$ start with the unique parity for $t$. Of the $\ell$
choices, $1+(\frac{D_*}{\ell})$ give a nonunit. At two the count
is two or zero for odd $D_*$ congruent to one or five modulo
eight and one for even $D_*$. Every surviving weight is positive since
the lower form $[1,t,C]$ represents both $1$ and $C$, and the
prime-to-$\ell$ components can be evaluated at $\ell^2$ upstairs.

For $h\ge1$ reduce $t$ modulo $2\ell^h$. Every lower candidate
$[\ell^h,t,C]$ gives $\ell$ possible lifts and replacing $t$ by
$t+2j\ell^h$ replaces $C$ by $C+jt+j^2\ell^h$. If $\ell\mid D_*$
then $\ell\mid t$, so exactly the primitive lower candidates
survive and all their lifts work. If $\ell\nmid D_*$, all lower
candidates are primitive, $t$ is a unit and precisely one lift
is lost. In that case the very existence of a candidate implies
$(\frac{D_*}{\ell})=1$, also at two by the congruence modulo
eight. The signs at $\ell$ agree by using the same unit last
coefficient in the lower and upper forms. Away from $\ell$ the
first coefficients differ by a square. It follows that the
coefficient at $h+2$ is $\ell-(\frac{D_*}{\ell})$ times the
lower coefficient at $h$ when $h>0$. At $h=0$ subtract one
more. Since $(\frac{D_*}{\ell})$ equals $ab$ for $r=1$ and zero
thereafter, these are the asserted recurrences.
\end{proof}

Summing first in $r$ gives the formal identity
\[
 (1-Z)(1-\ell X^2Z)\sum_{r\ge0}P_r(X)Z^r
             =P_0(X)(1-aXZ)(1-bXZ).
\]
For example the linear coefficient on the left is
$1-X^2-(1+abX^2)P_0=-(a+b)XP_0$. The quadratic coefficient is
$abX^2P_0$. Higher ones vanish. Restoring $\zeta(2s)$ changes
neither the relative local multiplier nor the initial product
$Z_1(s)=L(s,\chi_\Delta)L(s,\chi_d)$. This yields
Proposition~\ref{p:conductors} independently of isogeny edges,
including at the realization prime. At $s=2$ the multiplier
for $m^3 Z_m(2)$ is obtained by replacing $Z$ by $\ell^3 Z$.
Both the conductor and the primitive count thus use a single
normalization.

The script \texttt{roots14.py} also counts the primitive forms
from Step 1 directly, evaluating the genus on a represented
unit. For 225 pairs of primitive discriminants it checks 24,300
prime-power counts at $2,3,5,7$ and 13,500 mixed counts at
$2,3$. This is an independent check on the signs, including
the common ramification cases.

\subsection{Summing in the conductor}

\begin{proposition}\label{p:conductors}
For $\Re s>1$ and $\Re u>1$ one has
\[
 \sum_{m\ge1} Z_m(s)m^{-u}
 = Z_1(s)\frac{\zeta(u)\zeta(u+2s-1)}
                 {L(u+s,\chi_1)L(u+s,\chi_2)} .
\]
The local coefficient identity below is valid formally without
dividing by $Z_1(s)$.
\end{proposition}
\begin{proof}
Fix $\ell\nmid m$, $a=\chi_1(\ell)$, $b=\chi_2(\ell)$.
Set $\theta=\ell^s(1+\ell^{1-2s})$ and
$x_r=\ell^{rs}Z_{m\ell^r}(s)$. By Lemma~\ref{l:roots14}
the generating series of the $x_r$ is obtained by substituting
$X=\ell^{-s}$ and $Z=\ell^s T$ into the local formula.
All other prime factors and the nonprimitive multiplier remain fixed.
Equating coefficients gives
\[
 x_1=(\theta-a-b)x_0,\quad
 x_2=\theta x_1-(\ell-ab)x_0,\quad
 x_{r+1}=\theta x_r-\ell x_{r-1}\quad(r\ge2).
\]
With $X(T)=\sum x_r T^r$ the coefficients of degrees zero, one
and two of $(1-\theta T+\ell T^2)X(T)$ are
$x_0,-(a+b)x_0,abx_0$. All higher coefficients vanish. Substitute
$T=\ell^{-s}Z$ and factor the denominator to obtain
\[
 \sum_{r\ge0}Z_{m\ell^r}(s)Z^r
 =Z_m(s)\frac{(1-a\ell^{-s}Z)(1-b\ell^{-s}Z)}
                      {(1-Z)(1-\ell^{1-2s}Z)} .
\]
Thus distinct primes can be inserted in any order, by induction
on the number of prime divisors of $m$. Put $Z=\ell^{-u}$.
The sum of absolute local coefficient contributions of positive
degree is $O_{s,u}(\ell^{-\Re u})$ by the two geometric expansions.
The product converges absolutely. Its four factors give the formula,
including the case $a=b=0$. At $m=1$ the Euler factors in that
lemma also give $Z_1(s)=L(s,\chi_1)L(s,\chi_2)$.
\end{proof}

\section{Relative symbols and the auxiliary conductor}
We give the precise reduction needed to apply the preceding
calculation to a motivic point. We use the relative unit symbol on the torus
with the orientation of Section~\ref{s:orientation15}. The
terminal endpoint maps to $e_0$ and
$\nabla e_1=e_0\,d\log t$. The inputs are the regulator of a
product of units with its logarithmic differential, the comparison
for the multiplicative pair with sections $1,t$, and functoriality
of the two realizations, including the boundary. These conventions
are required for the next assertion. See also \cite[Theorem 1.12]{BdJ} for a comparison using cyclotomic elements. An unsigned comparison
with a different Bloch symbol is insufficient.

\begin{proposition}\label{p:aux}
In this realization, one can compute the cyclotomic class $b_d$ defined in the proof after extending the field and using only symbols above
points $t$ at which $t,1-t$ are units. Its point coordinate in the
convention of Lemma~\ref{l:pt} with twist two is $S_2$, also when
$p\mid f$.
\end{proposition}
\begin{proof}
On the multiplicative pair the symbol $\{1-t,x\}$ restricts to
zero at $1$ and at $t$ by the unit and Steinberg relations.
By exactness choose one relative lift over
$U=\operatorname{Spec}\Z_{(p)}[t,t^{-1},(1-t)^{-1}]$.
Here the Steinberg relation applies over the open base itself.
We record why the choice is harmless. Two lifts differ by
an element from the two endpoint groups in degree one and
weight two. After passage to the generic base $U_\Q$ each
of these groups comes from $\Q$. Indeed the localization
sequence for deleting $0,1$ from the affine line has next term
$H^0_{\mathcal M}(\Q,\Q(1))^{\oplus2}=0$, and homotopy
invariance applies to the line. In fact the rational group
$H^1_{\mathcal M}(\Q,\Q(2))$ vanishes by Borel injectivity
\cite{Bor,Bur}, since $\Q$ has no complex pair of embeddings.
The one common lift can therefore be used at all specializations
without any dependence on its choice in the rational point group.
At a root of order $N$ subtract $1/N$ times pullback under
$x\mapsto x^N$ of the one-section lift of the specialized symbol.
The latter lift is unique since the section has a retraction.
The absolute difference is zero by bilinearity. The degree-one
restriction to the two sections is diagonal by the splitting of
the torus and $H^0_{\mathcal M}(-,\Q(1))=0$ over the field.
Thus the difference is a point class $b(t)$ with the terminal
orientation. The power map takes the one-section $d\log x$ to
$N\,d\log x$ without an endpoint term. This argument uses rational
coefficients even when $p\mid N$.

Over a field containing the displaced roots consider
\[
 \widetilde b_d=
 (\chi_d(\ell)/\ell-1)^{-1}
       \sum_{a,v}\chi_d(a)b(\zeta_f^a\rho^v).
\]
At infinity the endpoint coordinate on roots of unity is
$\Li_2(t)-\overline{\Li_2(t)}$ up to a common constant, in the
normalization of Section~\ref{s:orientation15}. Indeed the two components can be
taken to be $\log|1-t|^2$ and
$\Li_2(t)-\overline{\Li_2(t)}-\log|t|^2\log(1-\bar t)$.
For clarity, $e_1$ has periods $2\pi i$ on the loop and $\log t$
on the path, whereas $e_0$ has periods $0,1$. Thus
$\bar e_1=-e_1+\log|t|^2e_0$. Writing the displayed components
as $w,y$, one obtains
\[
 dw=d\log|1-t|^2,\qquad
 dy+w\,d\log t=-\log|t|^2\,d\log(1-\bar t).
\]
Indeed the derivative of the dilogarithm is
$-\log(1-t)d\log t$ and the product term cancels the conjugate
logarithm. To identify this calculation with the regulator,
take the relative class of a Deligne comparison primitive in the
torus direction. Its real period term cancels in the difference
with $\tau_2$. Restriction of the filtered input to each fibre
vanishes, so this difference is closed in the fibre direction.
Taking one base differential, as in Proposition~\ref{p:pr},
gives $\xi-\tau_2\xi$ with $\xi=e_1\,d\log(1-t)$, since
$d\log(1-t)$ occurs first in the product. The covariant
differential of $w e_1+y e_0$ has entries $dw$ and
$dy+w\,d\log t$. Substituting the formula for $\bar e_1$
in $\xi-\tau_2\xi$ gives exactly the displayed entries.
Around one the two dilogarithms together jump
by $-2\pi i\log|t|^2$ and the product term jumps by its opposite. A difference of primitives is
horizontal, hence constant in $e_0$ by monodromy at zero.
It vanishes by evaluating at $-1$. Indeed $b(-1)$ comes
from the zero group over $\Q$, and the ordinary dilogarithm
at $-1$ is real. Distribution as in
Theorem~\ref{t:cyclo} applies at every embedding since embeddings
permute the auxiliary nontrivial roots. The coordinates of
$\widetilde b_d$ therefore agree at every infinite place with
those of $b_d=\sum_a\chi_d(a)b(\zeta_f^a)$. Injectivity of the
rational Borel regulator in degree three gives equality over
the enlarged field. The displaced symbols have integral arguments
with integral complements. For the rational weight-two point group
the localization sequence identifies the group at the local ring
and its fraction-field image, since positive $K$-groups of the
finite residue field are torsion.

For the point-coordinate argument on the multiplicative pair
with distinct reduced sections, the relative degree-one group
is an extension of the logarithmic line by the difference of
the endpoint lines. This follows from the restriction sequence
since constants restrict diagonally. It has slopes $1,0$ and
zero second Hodge step. The relative degree-two group vanishes.
Thus the proof of Lemma~\ref{l:pt} applies in degree two and
twist two on this pair. The displacement above ensures distinct
reduced sections even at $p\mid f$.

\emph{A finite diagram for the $p$-adic calculation.}
We now do the computation at all displaced roots at once.
In particular the calculation at a ramified root will not require
an identity between its $p$th power and a Galois conjugate.
Let $S$ contain the roots $\zeta_f^a\rho^v$ used in the sum
and all their iterated $p$th powers. For odd $p$ include $-1$.
For $p=2$ include a primitive cube root $\rho_3$ and its inverse.
This set is finite and closed under the power map. The displaced
roots retain a factor of order $\ell$. The two auxiliary cube
roots are interchanged by squaring. Thus all $s$ and
$1-s$ are units, also after taking powers. Work over a common Galois
valuation ring. In Lemma~\ref{l:diagram15} take $j=i=2$ and
\[
 X=(U\times\mathbb G_m,\ x=1,\ x=t),\qquad
 Y=\coprod_{s\in S}(\mathbb G_m,\ x=1,\ x=s).
\]
Here $x$ is now the torus coordinate. All schemes in both diagrams
are smooth. The finite union is indexed externally, so two equal
residue sections in different summands cause no singularity.
The filtered input is
\[
          \Omega=d\log(1-t)\wedge d\log x
\]
with zero entries on the two sections. Indeed an ordered product of
units has filtered form the corresponding ordered exterior product.
This follows by multiplicativity and the unit class on $\mathbb G_m$
normalized by the residue one of $d\log x$ at zero
\cite[\S\S3.2, 3.3 and 3.7.1--3.7.2]{DM}. The same filtered
normalization is used in the complex regulator. On the sections
and on the fibres the second step begins above their dimension.
On the smooth compactification of the product of the two open
curves this logarithmic top form is an actual filtered cocycle.
It therefore lifts to $(\Omega,0)$ on $(X,Y)$.

Use $M$ induced by the maps $(t,x)\mapsto(t^p,x^p)$ and
$(s,x)\mapsto(s^p,x^p)$ on the special diagrams, leaving the
residue coefficients fixed. These are morphisms of the diagrams
and commute with absolute Frobenius by functoriality. They
induce linear maps after extending scalars. The absolute class
of $\Omega$ is multiplied by $p^2$ by $M$. To check this also
in the relative torus, pull back the ordered product of units
in the special fibre. Its two factors are raised to $p$th powers.
In the relative complex a possible extra contribution from the
sections must be checked. With the weak lift on which $1-t^p$
is invertible the difference of forms is
\[
 \Omega-p^{-2}M^*\Omega
   =d\left(\frac1p\log\left(\frac{(1-t)^p}{1-t^p}\right)\right)
       \wedge d\log x.
\]
We use $M$ for the induced action, $M^*$ for the pullback of
forms. The indicated logarithm converges on a strict neighbourhood
since its argument is $1$ modulo $p$ on the good tube. Denote
the function in parentheses, including $1/p$, by $w$.
Its restriction as a coefficient at the moving section gives
$w\,d\log t$, which is exact in dagger cohomology as follows.

The logarithmic line on $\mathbb G_m$ has Frobenius $p$.
For $U$ the classes $d\log t,d\log(1-t)$ form a basis of
$H^1_{\rig}(U)$ by residues at zero and one. The pullback
acts on them by $p$, as the logarithm just displayed proves.
In the absolute long exact sequence of the pair $X$ the kernel of
$H^2(X)\to H^2(U\times\mathbb G_m)$ is a quotient of the
two copies of $H^1(U)$. Thus on the kernel $M$ acts by $p$.
On the other hand $A'$ kills the class of $\Omega$ in $H^2(X)$
because this class is the specialization of a syntomic input
(Lemma~\ref{l:diagram15}, first assertion, projected to $X$).
The difference $B[\Omega]$ lies in the kernel just described by
the product calculation on the torus. It is annihilated by $A'$
by commutation. As the kernel has slope one this gives
$B[\Omega]=0$. This proves the required absolute assertion
without assuming exactness at the moving section.

\emph{Solving for the two coefficients.}
To see explicitly why $w\,d\log t$ is exact, subtract from
$B\Omega$ the pair differential of $(w\,d\log x,0)$.
The remainder has zero torus entry and section entries
$(0,-w\,d\log t)$. By the preceding vanishing their classes
are restrictions from $H^1(U\times\mathbb G_m)$. The latter
is the direct sum of $H^1(U)$ and $K'\,d\log x$ by
K\"unneth. Restriction is $(a,c)\mapsto(a,a+c\,d\log t)$.
Consequently $w\,d\log t$ is a multiple of $d\log t$ in
cohomology. Its residue at zero vanishes by the inner expansion
of the logarithm, hence that multiple is zero. Since $U$ is
smooth affine with the indicated lift, the dagger de Rham complex
computes rigid cohomology \cite[\S\S3.3,3.5]{DM}. There is a
dagger function $y$ with $dy=-w\,d\log t$. In the fibre convention
the pair primitive is
\[
       h=(w\,d\log x,\ (0,-y)),\qquad d_{\rm pair}h=B\Omega .
\]
Indeed the terminal component of the differential is
$w\,d\log t+dy$. Use $\Li_1^{\rm Col}(t)=-\log(1-t)$ and
$F_1(t)=\Li_1^{\rm Col}(t)-p^{-1}\Li_1^{\rm Col}(t^p)$.
Then $w=-F_1$, and $y=F_2+c_0$ by the
measure calculation of Section~\ref{s:cyclo}. To check the
latter equality directly, on $|t|<1$ differentiate the series
for $F_2$ to obtain $F_1\,d\log t$. The identity extends to
the affinoid $|t|\le1$, $|1-t|=1$ by continuity of the analytic
differential and the identity principle. Restrict to the connected
unit tube of $U$ and compare derivatives. The common constant
$c_0$ need not be specified.

\emph{From the relative class to the undivided coordinate.}
In $H^1(Y_s)$ use $e_0=(0,(0,-1))$ and
$e_1=(d\log x,(0,0))$. They form a basis by the restriction
sequence of the torus with two sections. For $X$ the same
sequence and the injectivity of $(a,c)\mapsto(a,a+c\,d\log t)$
give $H^1(X)=K'e_0$, restricting to the same vector at every
$s$. On the extended fibre coordinates $M$ acts by
\[
   (M(u^{(0)},u^{(1)}))_s
          =(u^{(0)}_{s^p},\,p\,u^{(1)}_{s^p}).
\]
The restriction of the pullback to the two sections proves the
first entry, and the identity for $d\log x$ proves the second.
For the computation of $Ba$ in the relative cone, first remove
$1-t^p=0$ from the lift of $U$. This leaves the special fibre
unchanged and retains all the marked sections, so the power
maps commute strictly with restriction on the indicated lift.
In particular $Ba$ is represented by $(B\Omega,0)$.
Subtracting the differential of $(h,0)$ gives $-\delta[rh]$.
Lemma~\ref{l:diagram15} yields
\[
        (B u_Y)_s=(F_2(s)+c,\,-F_1(s))
\]
for a single constant $c$, including the possible image of
$H^1(X)$.

The maps $z\mapsto z-p^{-j}z\circ(s\mapsto s^p)$ on functions
on $S$ are invertible for $j=1,2$. In the homogeneous equation,
going around a cycle of length $h$ gives $(1-p^{-jh})z=0$.
The value at every predecessor then vanishes by backwards
substitution. Injectivity in finite dimension suffices.
The defining differences of the logarithm and dilogarithm thus give
\[
 u_Y(s)=\left(\Li_2^{\rm Col}(s)+\frac{c}{1-p^{-2}},\
                       \log(1-s)\right).
\]
It remains to check the subtraction of the specialized one-section
class. The one-section pair has degree-one basis $d\log x$ and
vanishing degree-two cohomology, by its restriction sequence.
In twist two its comparison coordinate is therefore also given
by Lemma~\ref{l:pt} with the degree adjusted by one.
The power pullback from the one-section pair has only an $e_1$
component in this comparison basis, since the class of
$d\log x$ pulls back literally to $N\,d\log x$ with zero
endpoint entries. Its removal leaves the first component. Indeed, the terminal inclusion in the
motivic boundary is compatible with the comparison coordinate
by the same cone computation with one shift on the source and
the target.
The interchange of the two mapping fibres verified in
Section~\ref{s:orientation15} gives positive terminal sign.

\emph{Fixing the remaining constant.}
For odd $p$ the point $-1$ kills the ambiguity left by $H^1(X)$. Its
motivic class is zero as above. For $q=p^a$, $a\ge1$, and
$0<r<q$ prime to $p$ the two measure values used in
Section~\ref{s:cyclo} are
\[
  \mu_{-1}(r+q\Z_p)=\frac{(-1)^r}{2},\qquad
  \mu_{-1}(q-r+q\Z_p)=-\frac{(-1)^r}{2}.
\]
Passing to the limit, the integral of the even function $x^{-2}$
over the units vanishes. Indeed on each paired residue class one
can use the representatives $r,-r$. Hence
$(1-p^{-2})\Li_2^{\rm Col}(-1)=F_2(-1)=0$. Comparing with
the point value forces $c=0$.

At two the point $-1$ is outside this good tube. Instead use
$z=\rho_3,\rho_3^{-1}$. In the rational motivic group
$b(z)+b(z^{-1})=0$ by the already computed complex coordinates
at every embedding and Borel injectivity. Both sides extend by
localization. For $q=2^j$ and odd $0<r<q$ we have
\[
 \frac{(z^{-1})^{q-r}}{1-(z^{-1})^q}=-\frac{z^r}{1-z^q}.
\]
Thus $F_2(z)+F_2(z^{-1})=0$ by pairing $r$ with $-r$
in the two measures. Since squaring interchanges these roots,
$(1-2^{-2})(\Li_2^{\rm Col}(z)+\Li_2^{\rm Col}(z^{-1}))=0$.
The first-coordinate sum for the two motivic symbols therefore
gives $2c/(1-2^{-2})=0$. We work over a field of characteristic
zero, so $c=0$ also at two.

The same argument works after
adjoining any finite collection of roots with $|1-s|=1$ and
all their successive $p$th powers. It proves the individual
formula throughout this range. Summing over the displaced roots
and applying the distribution of Section~\ref{s:cyclo} cancels the
auxiliary factor. This proves the assertion for $S_2$, including
$p\mid f$.

\emph{Pure $p$-power order.}
It remains to prove the individual assertion of
Theorem~\ref{t:orbit15} when a nontrivial root $s$ reduces to one.
Its order is $p^a$ for $a\ge1$ since reduction preserves the
prime-to-$p$ part. The rational point class $b(s)$ over the field
has a unique extension to the local ring by the localization
argument above. We do not specialize the two-section model at
a collision. Take $l=2$ at odd $p$ and $l=3$ at $p=2$. We have
\[
 \sum_{\rho^l=1} b(z\rho)=\frac1l b(z^l)
\]
for $z$ of order $p^a$. Apply ordinary dilogarithm distribution
to the oriented coordinates at every complex embedding, then
Borel injectivity over a number field containing the roots.
The constant at infinity has already been removed. Localization
transports the equality to the local ring. Coleman distribution
follows by selecting the multiples of $l$ in the series and
continuing on the curve with zero, infinity and the $l$th roots
removed, as in Section~\ref{s:cyclo}. Write
$D(z)=u_0(b(z))-\Li_2^{\rm Col}(z)$. For $\rho\ne1$ the reduction
of $z\rho$ is $\bar\rho\ne1$, so $D(z\rho)=0$. Subtraction gives
$D(z)=D(z^l)/l$. Iterating through $h=\operatorname{ord}_{p^a}(l)$
gives $(1-l^{-h})D(s)=0$. Thus $D(s)=0$ in characteristic zero.
The division here need not be integral. Linearity proves the
assertion for every rational combination, completing the proof
of Theorem~\ref{t:orbit15}.

\end{proof}

\section{The normalized column and the final reduction}
For clarity we distinguish a comparison on an open from an assertion
about all markings. Let $V$ be the symmetric square of the relative
degree-one system, on a connected regular affine open of a fine
modular curve, with its overconvergent Frobenius structure.
Suppose the geometric monodromy has scalar commutant on $V$
and no invariants, as for the symmetric square of the standard
representation of $\mathrm{SL}_2$. In applying this criterion one
must justify these statements for the coefficient object on the
chosen open, including its field of definition.

\begin{lemma}\label{l:rig}
For an overconvergent $F$-isocrystal on a smooth connected curve
over a finite field, every global horizontal section on its
convergent realization comes from an overconvergent section.
\end{lemma}
\begin{proof}
Work over a finite unramified coefficient field. The space $W$ of
such sections is finite dimensional by evaluation in one geometric
disc after a finite extension, uniqueness of the Taylor solution and
analytic continuation on the connected component. One can apply the
same argument on finitely many geometric components. Frobenius on
$W$ is injective by the isomorphism on the fibres and bijectivity
on geometric points. In finite dimension it is bijective, since
the scalar twist is an automorphism. The constant isocrystal
associated with this finite-dimensional semilinear space has an
evaluation morphism into the convergent object. It commutes with
Frobenius by construction. Full faithfulness \cite[Theorem 1.1]{Ked}
lifts this morphism, hence every section. This proof uses the entire
space of sections rather than requiring an individual section to be
Frobenius fixed.
\end{proof}

Suppose $F^0$ is the horizontal digit matrix on this open and the
signed column $u=p^{-3}U(\mathrm{id})$ satisfies the inhomogeneous
equation of (2) in frame $J$ with $F^0$ in place of $\Phi_\varphi$.
Then $F^0\Phi_\varphi^{-1}$ is a horizontal endomorphism.
Lemma~\ref{l:rig} applied to $\operatorname{End} V$ and the scalar
commutant give $F^0=c\Phi_\varphi$. At a regular unramified
normalizing section $P_0$, suppose the evaluated digit eigenrow
in the original jets is $(e,1,0)$ with multiplier
$p\varepsilon\,\sigma(T)/T$, $T^2=1-Cw$ and compatible marking,
and the geometric mixed row has multiplier $p\varepsilon$.
Passing to the frame whose row pulls back to $T(e,1,0)$ gives
\[
              p\varepsilon\frac{\sigma T}{T}
                   \frac{T}{T(\sigma P_0)}=p\varepsilon .
\]
The row is nonzero, so $c=1$. Now $u-J\alpha$ is horizontal, hence
zero by the no-invariants condition and Lemma~\ref{l:rig}. The
column here is the signed sum in the common frame of Section~\ref{s:digits}.
A single unsigned column does not give this trace. Each individual
column does, however, determine its own homogeneous block by
Lemma~\ref{l:anchor13} below.

\begin{remark}[Lifts and analyticity]
The preceding lemma concerns a horizontal section of a fixed object.
An inhomogeneous primitive need not be dagger in an arbitrary lift.
Take the trivial line and $\xi=dt$ on a closed disc. The lift
$\varphi(t)=t^p+p\sum_{m\ge1}p^m t^{m^2}$ is convergent, but
$t-p^{-3}\varphi(t)$ has radius exactly one and satisfies the
inhomogeneous equation. Thus an assertion of overconvergence of the primitive
requires a dagger lift and compatible basis, or
a change of lift. The comparison of values survives transport.
\end{remark}

On a closed regular chart the digit analyticity condition can be
checked summand by summand. If $s$ and $1-Cs$ are units on the
integral chart, $s'=\varphi^*s$ reduces to $s^p$, and the
coefficient of degree $j$ in $Z=(s'/s^p-1)/p$ has norm bounded by
$p^{c-j+j/(p-1)}$, the term tends uniformly to zero. The same
argument applies at depth $\delta$ with bound
$p^{c-j(\delta-1/(p-1))}$ for $\delta>1/(p-1)$.
A finite sum and bounded regular changes of frame preserve
convergence. For arbitrary smaller positive depths use the
Taylor continuation of Section~\ref{s:digits} on smooth discs.
These tests do not supply a common regular chart at a
degenerate marking.

\begin{theorem}[Reduction of the graph identity]\label{t:reduce}
Take the following geometric data in fixed, compatible conventions.
\begin{enumerate}
\item In rational motivic cohomology over a common good reduction
field the class obtained by the weighted sum of graph pullbacks and
traces satisfies
\[
 a_{\Delta,d}=\frac1{w(D_0)}\sum_Q\eta_\Delta(Q)
     (\pi_Q)_*\Gamma_{\lambda,Q}^*(\mathcal E|_{E_Q^2})
       =30f B_{2,\Delta}\,b_d .
\]
Use classes extending to the local ring, with the relative symbol
normalization of Proposition~\ref{p:aux}.
\item On the marked elliptic squares the regulator admits the
filtered representative of Proposition~\ref{p:pr}, including the
boundary normalization. Graph pullback followed by trace in the
comparison diagram acts by $R_\lambda=-\lambda\mu$ on the projected
cohomology. Set $\mathcal P^{\rm Col}(P)=\mu(u_0(P))/2$.
\end{enumerate}
These data imply \eqref{e:40c} at all good points. If also $p\nmid d$,
the normalized digit comparison above holds at the required
markings (by transport for a moved target), and Frobenius permutes
the trace with genus multiplier $\sigma\sqrt\Delta/\sqrt\Delta$ and
mixed multiplier $p\,\sigma\lambda/\lambda$, then \eqref{e:40} holds.
\end{theorem}
\begin{proof}
The trace is projective and the graph is a pullback. We use
regulator functoriality with the Gysin compatibility of
\cite[\S3.7, particularly Proposition 3.7.3]{DM}. In the point
coordinate the left side gives $-2\lambda\mathcal T^{\rm Col}$.
The right side gives $30f B_{2,\Delta} S_2$ by
Proposition~\ref{p:aux}. Division gives \eqref{e:40c}.

For the digit version write $\mathfrak m J=-\mu/2$ in the common
frame. Then $-p^{-3}\mathfrak m U(\mathrm{id})=\mu(\alpha)/2$.
Equation (2) gives the undivided coordinate minus
$p^{-2}(\sigma\lambda/\lambda)$ times the conjugate undivided
coordinate. Reindex the second sum. Its sign is
\[
 (\sigma\lambda/\lambda)
 (\sigma\sqrt\Delta/\sqrt\Delta)=\sigma\sqrt d/\sqrt d=\chi_d(p).
\]
Thus $\mathcal T_1=(1-\chi_d(p)p^{-2})\mathcal T^{\rm Col}$.
Apply Corollary~\ref{c:ram}. No division by $L$ occurs.
\end{proof}

\setcounter{equation}{2}
\section{The absolute class, its restriction and the rational identity}
\label{s:absolute}
We compare the absolute motivic class and its restriction by
explicit maps of relative complexes.
All fields can be enlarged a finite
number of times. All motivic coefficients are rational.

\subsection{Two sign conventions}\label{s:orientation15}
Write $\tau_n h=(-1)^n\bar h$ in a real Betti basis. A Deligne
comparison cochain satisfies $Dh=x-b$ with $\tau_n b=b$.
The coordinate used here is $h-\tau_n h$, with differential
$x-\tau_n x$. It kills real periods and has no factor $1/2$.
On restricting a top filtered form to a fibre of dimension one
less, the filtered input vanishes. The resulting coordinate is a
class in the preceding degree. Integrating on a curve divides the
Betti top pairing by $2\pi i$. This changes the index of $\tau$
by one and commutes with the indicated difference.

For the sign in Proposition~\ref{p:aux} use the fibre differential
$(a,b)\mapsto(Da,ga-Db)$ for a map $g$. Write $\delta_X,\delta_Z$
for the regulator arrows on the torus and the sections and $i^*$
for restriction. Taking the regulator fibre first gives differential
\[
 (Dx,\delta_X x-Dh,i^*x-Dz,i^*h-\delta_Z z+Dk)
\]
on $(x,h,z,k)$. With the relative fibre first, the last entry is
$\delta_Z z-i^*h+Dk'$. The interchange sends $(x,h,z,k)$ to
$(x,z,h,-k)$. Integrating $(\eta,z)$ by
$\int_1^t\eta-z(t)+z(1)$ kills $(da,i^*a)$.
The image of a terminal regulator cochain $k$ thus contributes
$+k$ to the path coordinate, in either realization. This fixes
the common sign of the two calculations. To see it directly on
a basis, use the ordered endpoints $(1,t)$ and the relative
classes $e_0=(0,(0,-1))$, $e_1=(d\log x,(0,0))$. The pair
differential of the absolute lift of $e_1$ is
$(0,(0,d\log t))$. Moving the base differential past the shifted
endpoint complex introduces a minus sign. Thus
$\nabla e_1=e_0\,d\log t$, and the image of the cochain $k$
under interchange has endpoint component $-k$, i.e.\ coefficient
$+k$ on $e_0$. There is just one suspension in the pair and one
in the comparison arrow in both degrees under consideration.
No orientation is imposed by matching numerical values.

The boundary and product used here are induced by the realization
of the same motivic diagram. At infinity one can use the map of
ring spectra in \cite[Theorems 1.2 and 1.3]{BNT}, applied to the
smooth complex varieties and then to the homotopy fibre of the
ordered sections. Passing to the Deligne complex forgets the extra
weight condition on the absolute Hodge complex. On the finite
side use \cite[Remarks 3.5.3--3.5.4 and \S3.7.1]{DM}. Maps of
spectra preserve the boundary of the diagram by exactness in
the stable category. In particular the ordered symbol always
maps to the product in that order. The sign above concerns the
identification with explicit comparison coordinates after that
operation.

\emph{A check on trace using the elliptic involution.}
There is a way of verifying the trace normalization in both
realizations using only the product and pullback. Let
$\pi:E\to T$ be one of the smooth elliptic fibres, with origin
$O$, over a field or over the chosen local ring. For
$\beta\in H^3_{\mathcal M}(E,\Q(3))$ the motivic identity is
\[
 \beta+[-1]^*\beta
       =2\pi^*O^*\beta+2[O]\cup\pi^*\pi_*\beta .
\]
Indeed $|2O|$ is the quotient $f:E\to\mathbb P^1_T$ by the
involution, using a trivialization over the local base.
The divisor $(f\times f)^*\Delta_{\mathbb P^1}$ is the sum of
the diagonal and the graph of inversion. Away from the branch
locus there are two simple components and finiteness and flatness
exclude extra divisorial components over the branch or the
closed point. The diagonal of the line has bidegree $(1,1)$,
and the pullback of infinity is $2O$ for the chosen coordinate.
Thus in the Chow group of the square the same divisor is
$2(O\times E)+2(E\times O)$. Cup the equality with the pullback
of $\beta$ from the first factor and push to the second.
The two graphs give the left side, and the two product divisors
give the two terms on the right by the projection formula.

Now apply the regulator. The term from $O^*\beta$ vanishes
because the degree-three, twist-three group of the point is
zero in either realization. Inversion acts trivially on the
degree-two comparison cohomology of $E$. This cohomology
determines the regulator since the third filtered step vanishes
and only the comparison term remains, as in Lemma~\ref{l:pt}
and its real analogue above. The product with $[O]$ on this
term is multiplication by its ordinary class. Indeed the
connecting map from the comparison complex is linear over
classes of the defining pullback diagram, by multiplying a
representative supported on the shifted comparison leg.
Here the divisor has even degree, so the shift supplies no sign.
Its ordinary class has degree one. At the infinite place it
contributes $2\pi i$ in the Betti normalization, and on the
rigid side it has Frobenius multiplier $p$. Thus the comparison
coordinate of $\beta$ is the coordinate of $\pi_*\beta$ times
the origin class. This independently checks the normalization
used in the rational identity and in Section~\ref{s:sum13}.

\subsection{A top representative before imposing a boundary}
Let $S$ be a connected component of the fine modular curve of full
level $N\ge3$ prime to $p$. For the level-two digit take $N$
divisible by four and enlarge it to record the three maps in
\S\ref{s:digits}. For the level-three digit take a sufficiently
high power of three as in Section~\ref{s:binary17}. Work over the unramified
ring containing the Weil pairing values, with conjugate components
under Frobenius. Put $X=E\times_S E$ for the universal elliptic
curve $E\to S$. Project to odd degree in both factors and the
negative eigenvalue under interchange. K\"unneth inserts a minus
sign when two degree-one classes interchange. The projected
relative cohomology is concentrated in degree two and is
$V=\operatorname{Sym}^2 H^1(E/S)$. Use the average of the ordered
tensors for a symmetric product.

\begin{lemma}\label{l:top13}
There is a marking-invariant rational motivic Eisenstein class
$\mathcal E$ of degree and twist three on the square, defined
on the smooth integral model, with filtered top form $x$ having
relative coefficient
\[
                 \xi=E_4(q)\,d\log q\,\omega^2 .
\]
Here $\omega$ is the invariant Tate differential. In the de Rham
relative cone at an integral section $P$ the lift of the filtered
input is $(x,0)$. The rigid relative difference of its two images
has endpoint zero if both use the same marked pair of sections.
\end{lemma}
\begin{proof}
Use the motivic Eisenstein symbol of \cite[Definitions 1.1--1.3,
2.1 and Propositions 1.4, 3.8]{BK} with the sum of all nonzero level
sections, in weight four. These sections remain disjoint from
the origin since $N$ is invertible. The construction commutes with
base change on this model. The sum is invariant under all changes
of marking. The constant term map of the filtered differential
contains the nonzero factor
\[
 \sum_{(a,b)\ne(0,0)\bmod N} B_4(a/N)
 =N\sum_{a=0}^{N-1}B_4(a/N)-B_4(0)=(N^{-2}-1)B_4(0).
\]
For example the horospherical map of
\cite[Definition 1.3]{BK} contributes $N^2/(2!\cdot4)$
times this sum. The residue in their Corollary 1.8 is $-1/N$
times that value. By their Proposition 3.8 the differential uses
$2/(N^3\,2!)$ times their weight-four series in the Tate basis.
These are rational nonzero factors. The residue is computed
in the level parameter, so passing from $d\log(q^{1/N})$ to
$d\log q$ changes the coefficient by a further nonzero rational
factor. We normalize by the coefficient of $d\log q$, not by
the level residue. In the Tate trivialization divide the motivic class
by the resulting rational constant coefficient. Descent of the
form to the full modular group and $\dim M_4(\mathrm{SL}_2(\Z))=1$
give the asserted coefficient by the expansion principle.

Take the logarithmic de Rham model on a smooth compactification
in characteristic zero. Its third filtered piece starts in degree
three. A degree-three cocycle is a global logarithmic top form,
with no boundaries in that degree. On the smooth locus
$\Omega_X^3=\Omega_S^1\otimes\Omega^2_{X/S}$ with the base factor
first. Its coefficient is fixed by the preceding computation
since invariant relative top forms inject into relative cohomology.
Restriction of this actual form to $E_P^2$ is zero.
Degree two on the filtered leg of the fibre is zero as well.
Thus $(x,0)$ is forced in this model. Specialize this pair using
the same pullback models at source and target. Each pullback has
endpoint zero and so does their difference.
\end{proof}

This last observation does not force a null rigid primitive.
Choose the syntomic realization of the \emph{absolute} class
$\mathcal E$ before restricting. In the unramified diagram take
$h$ as in Proposition~\ref{p:pr}. The differential in the relative
complex at $P$ gives
\[
 (i\spc x-p^{-3}j\spc x,0)-D_{\rm rel}(h,0)
                       =(0,-h|_P).
\]
With boundary inclusion $z\mapsto(0,z)$ the coordinate is the
negative of the boundary preimage, hence $[h|_P]$. In the
projected summand the image of a closed global degree-two change
of $h$ on the fibre is zero. Indeed its relative class is
horizontal, and the invariant space is zero by the argument in
\S\ref{s:digits}. This determines the lift used here.
Appending an arbitrary rigid endpoint to the
left hand side would alter the test.

\subsection{The graph functional and the common frame}
Write $v_z=(1,z)$, $y=\operatorname{Im}z$, $D=q\,d/dq$,
$\omega=2\pi i v_z$, $\nu=\nabla_D\omega=(0,1)$. The trace
pairing is the ordered determinant divided by $2\pi i$.
Thus $\langle\omega,\nu\rangle=1$ and $\nabla_D\nu=0$.
With $G=G_4=-D\log t_4$ as in Section~\ref{s:raw16}, put
$\partial_0=D/G$, $\omega_0=G\,d\log q=-dt_4/t_4$.
For $h=A\omega^2+B\omega\nu+C\nu^2$ define
\[
 J(h)=\left(
 \frac{GC}{2},\
 \frac{(\partial_0 G)C-B}{2},\
 \frac{(\partial_0^2G)C}{2}-\frac{(\partial_0G)B}{2G}+\frac A G
 \right)^{\mathsf t}.
\]
On flat sections $DC=-B$, $DB=-2A$ and $DA=0$. Two differentiations
give exactly these jets of $GC/2$. The first functional is half
the pairing with $G\omega^2$, an algebraic tensor by its
transformation law. The next two are its dual covariant derivatives.
The triangular formula is invertible off the cusps since $t_4$
is a coordinate downstairs and the cover is \'etale there.
These equations identify the companion $H^0$ of $D^3(Y/G)=0$
in these jets. Indeed the map sends a basis of flat sections to
the jets of $G$ times a basis of quadratic polynomials in $z$.
Consequently
\[
 J(\nabla h)=dJ(h)-\omega_0H^0 J(h),\qquad
                J(\xi)=e_3\omega_0 E_4/G^2 .
\]

At a CM point take a pure imaginary endomorphism $\lambda$ with
positive imaginary part. For the order of discriminant $D_0$ take
$\lambda=\sqrt{D_0}$, an element also of a nonmaximal order. The
graph $x\mapsto(x,\lambda x)$ followed by trace acts on tensors
by $\langle u,\lambda^*v\rangle$. The eigenlines are $\omega$ and
$\nu+c_z\omega/2$ where $c_z=1/(2\pi y)$, since
$\bar\omega=-\omega-4\pi y\nu$. Their eigenvalues are
$\lambda,-\lambda$. Pure squares pair to zero. Both ordered mixed
tensors give $-\lambda$. Expanding in this basis yields
\begin{equation}\label{e:row13}
 R_\lambda(h)=-\lambda(B-c_z C)=2\lambda\mathfrak m_z J(h),
 \qquad \mathfrak m_z(Y)=(D+c_z)(Y/G).
\end{equation}
The last expression acts on jets by
$\partial_0Y+(c_z/G-DG/G^2)Y$. Its equality with the algebraic
graph functional transports the row to the finite place. This
argument only differentiates the test jets. Trace of the origin is
one and there is no degree factor for the second map of the graph.

\subsection{Calculation at every embedding}
Let $\mathcal C(D_0)$ denote proper classes of primitive positive
forms $Q=[a,b,c]$ and $w(D_0)$ the number of units of the order.
Use $z_Q=(-b+\lambda)/(2a)$ and
$\eta_\Delta(Q)=\chi_\Delta(n)$ for a represented integer prime
to $2D_0$, as in Section~\ref{s:roots14}. Take $H$ finite Galois containing
all marked points, endomorphisms, ring class fields and cyclotomic
data being used. Denote the motivic graph sum in
Theorem~\ref{t:reduce} by $A_1$.

\begin{proposition}\label{p:global13}
In $H^1_{\mathcal M}(H,\Q(2))$ one has
$A_1=30fB_{2,\Delta} b_d$ without a coprimality restriction.
\end{proposition}
\begin{proof}
\emph{The single-valued primitive.}
In the real flat basis put
\[
 h_\infty=\frac{(2\pi i)^3}{2\zeta(4)}
 \sum_{(c,e)\ne(0,0)}\int_{\bar z}^z
                   \frac{v_t^2}{(ct+e)^4}\,dt .
\]
A finite pole has zero residue since the numerator has degree
two. Complete the bottom row $(c,e)$ to a real determinant-one
matrix and substitute its fractional linear action on $t$. In the
transformed basis $v_t/(ct+e)$ is linear in the new variable and
the new endpoint difference is $(z-\bar z)/|cz+e|^2$.
Integrating the square of a linear function gives
\[
 \frac{z-\bar z}{3|cz+e|^2}(u^2+u\bar u+\bar u^2),
                     \qquad u=v_z/(cz+e).
\]
This is $O((c^2+e^2)^{-2})$ on compact sets. The same substitution
and reindexing give equivariance. Differentiating both endpoints
gives $\xi-\tau_3\xi$ by the Eisenstein expansion. A difference
from the regulator is globally flat. The two opposite level
unipotents fix distinct lines in $V$, so the difference is zero.
The graph kills the pure squares and
$R_\lambda(v_z\bar v_z)=-\lambda(\bar z-z)/(2\pi i)$.
Since $2\zeta(4)=\pi^4/45$, this gives
\[
 R_\lambda(h_\infty)=\frac{240\lambda}{\pi^2}
          \sum_{(c,e)\ne(0,0)}\frac{y^2}{|cz+e|^4}.
\]

\emph{The weighted sum.}
At $z_Q$ the series is $|D_0|/4$ times
$\sum_{(u,v)\ne(0,0)}Q(u,v)^{-2}$ by completing the square and
changing a sign. For the coefficient
$C(n)=\sum_Q\eta_\Delta(Q) r_Q(n)/w(D_0)$ of $Z_1(s)$,
Lemma~\ref{l:roots14} gives $C=\chi_\Delta*\chi_d$.
Indeed restoring all vectors multiplies the primitive factor
by $(1-X^2)^{-1}$ at every prime. Thus at common ramification
the local factor is one. Equivalently the coefficients satisfy
\[
 C(\ell n)=(\chi_\Delta(\ell)+\chi_d(\ell))C(n)
               -\chi_\Delta(\ell)\chi_d(\ell)C(n/\ell),
\]
where a nonintegral argument gives zero.

Here is the local cancellation in detail. Reverse the edges to
a fixed parent form $H$ of discriminant $D_0/\ell^2$. The sign
components away from $\ell$ are constant. Orbit weights cause
no extra factor, since stabilizers of an isogeny and its dual
have equal order. For odd $\ell$, $H$ is nonsingular modulo
$\ell$. The descending lines are the nonisotropic ones. Sum
the Legendre symbol of $H(v)$ over all projective lines,
assigning zero to the isotropic ones. Diagonalization reduces
the affine sum up to a common sign to
$\sum_t(\frac{t^2-u}{\ell})=-1$ with $u\ne0$, by counting
$(t-y)(t+y)=u$. The line at infinity contributes the missing
one with the same common sign. At two write
$H=c(X^2-EY^2)$ with $c$ odd and $E=D_0/(16c^2)$.
If both fundamental valuations are two then $E\equiv1\bmod4$.
The unit lines give values $1,-E$ after division by $c$,
opposite for the character of $-4$. For valuations two and
three one has $E\equiv2\bmod4$ and values $1,1-E$, again
opposite for that character. With both valuations three,
$E\equiv4\bmod8$ and $1,1-E$ have opposite signs for either
character of discriminant $\pm8$. One can use either genus
character since a primitive represented unit makes the
discriminant a square modulo that unit. This proves the
cancellation at each parent.

The unit orbit gives $C(1)=1$.

Absolute convergence permits summation at two. Substitution of
$L(2,\chi_\Delta)=\pi^2 B_{2,\Delta}/\Delta^{3/2}$ gives
$60 f B_{2,\Delta}\sqrt d\,L(2,\chi_d)$ for the graph sum.
Here $B_{2,1}=1/6$. Expanding the ordinary dilogarithm on roots
of unity and applying the primitive odd Gauss sum gives
$2\sqrt d\,L(2,\chi_d)$ for the coordinate of $b_d$.

For an independent verification of the lattice evaluation,
multiply the initial factors of Lemma~\ref{l:roots14} and restore
$\zeta(2s)$. At a general conductor $m$ this argument gives
$m^3 Z_m(2)$ in place of $Z_1(2)$. Indeed the area squared
contributes $m^2$ and the endomorphism contributes $m$.
The following argument applies at each such conductor upon
using norms prime to $2m^2D_0$.

\emph{Conjugation.}
For $\gamma$ fixing $\Q(\lambda)$, the main theorem of complex
multiplication acts on the CM classes by an ideal class, up to
inversion \cite{Cox}. Choose a prime ideal of $\Q(\lambda)$
prime to $2D_0$ with that Frobenius in the compositum of the
ring class field and $\Q(\lambda,\sqrt\Delta)$. This uses
Chebotarev in an abelian extension. Its norm $n$ gives multiplier
$\chi_\Delta(n)$ on the signs. Indeed an ideal prime to $2D_0$
has that genus character by the norm form, removal of rational
content changes its norm by a square, and multiplication of
coprime representatives proves multiplicativity. Inversion fixes
the character. The quadratic Frobenius law gives the multiplier
$\gamma(\sqrt\Delta)/\sqrt\Delta$. Complex conjugation inverts
the class and fixes $\sqrt\Delta$, proving the same rule for
all $\gamma$. The endomorphism has derivative $\gamma(\lambda)$,
giving the additional factor $\gamma(\lambda)/\lambda$. Their
product is $\gamma(\sqrt d)/\sqrt d$, exactly the change of the
cyclotomic sum by reindexing. Hence the regulator coordinates
agree with the stated multiple at every embedding. Injectivity of
the rational degree-three Borel regulator and its comparison with
Beilinson's regulator \cite{Bor,Bur} prove the identity.
\end{proof}

After embedding at $p$, enlarge to a finite Galois local field.
The marked CM points extend to noncuspidal integral points.
Indeed $j$ is integral and at each cusp the pole has unit leading
coefficient in the prime-to-$p$ width parameter. Endomorphisms
extend by the N\'eron mapping property. The displaced symbols
of Proposition~\ref{p:aux} extend too. Equality in the fraction
field then holds in the local ring by localization, since
the two adjacent positive finite-field $K$-groups vanish
rationally.

\section{Comparison on the full residue discs}\label{s:digits}

\subsection{When the inhomogeneous equation fixes the whole block}
\label{s:criterion16}
The scalar was previously evaluated on one ordinary CM fibre.
There is an alternative that also works without an ordinary
point or a prescribed cusp value of the digit matrix. It uses
the extension carried by the fourth column. In the terminology
of a truncation, retaining the quotient as well as the remainder
provides the extra equation needed to normalize the remainder.

Fix a connected dagger lift of an affine curve and an integrable
connection $V$ there. Use global dagger sections in this paragraph.
Write $H^0(V)=\ker\nabla$ and $H^1(V)=\Omega^1(V)/\nabla V$,
where the denominator means the image on global sections.
Let $\Phi:\varphi^*V\to V$ be a horizontal isomorphism on a
fixed lift, with the coefficient twist included in the pullback.
Take a row $\Xi=(\xi_1,\ldots,\xi_r)$ of $V$-valued one-forms,
and $b\ne0$ a constant. Suppose a row $\alpha$ of sections satisfies
\[
                 \nabla\alpha=\Xi-b\Phi\varphi^*\Xi.
\]
The matrix $F$ considered next is a horizontal map from the same
pullback to $V$. In particular $F\Phi^{-1}$ is linear over the
source coefficients.

\begin{proposition}[Determination by the forcing classes]\label{p:cal16}
The system
\[
            \nabla u=\Xi-bF\varphi^*\Xi
\]
has the unique solution $(F,u)=(\Phi,\alpha)$ among horizontal
$F$ and dagger sections $u$ if and only if $H^0(V)=0$ and the map
\[
  H^0(\operatorname{End}V)\longrightarrow H^1(V)^r,
                \qquad W\longmapsto ([W\xi_j])_{j=1}^r
\]
is injective, for $r\ge1$. The criterion is the same if one only
allows invertible $F$.
\end{proposition}
\begin{proof}
Set $W=F\Phi^{-1}-1$. Horizontality and subtraction give
\[
          \nabla\big(u-(1+W)\alpha\big)=-W\Xi .
\]
Thus $W$ belongs to the kernel. Conversely, for every $W$ in
the kernel choose $v$ with $\nabla v=-W\Xi$. Then
$F=(1+W)\Phi$ and $u=(1+W)\alpha+v$ solve the system.
The choices of $v$ differ by a row of horizontal sections.
This proves both implications in the unrestricted case. If
$W\ne0$, replace $W,v$ by $aW,av$ with $a$ a nonzero constant.
The characteristic polynomial of a horizontal endomorphism is
constant, as follows by taking traces of its powers. Therefore
$\det(1+aW)$ is a polynomial in $a$ with constant term one,
and only finitely many values have to be excluded. A nonzero
horizontal section already gives nonuniqueness with $F=\Phi$.
\end{proof}

For a scalar commutant it suffices to detect one nonzero class.
For example, assume that on a boundary annulus with parameter $Q$
the connection is $d+N\,d\log Q$ for a constant nilpotent $N$.
The map taking the constant Laurent coefficient of the
$d\log Q$ entry modulo $N V$ kills every exact form, since
the coefficient on a section $\sum v_n Q^n$ is $Nv_0$.
This test on one annulus suffices on the original open.
If every forcing class vanishes, even the scalar is free.
The condition on $H^1$ is consequently essential.

\subsection{The level-two calculation at every odd prime}
\label{s:raw16}
We construct the factorial transfer with a precision estimate
valid also at three. No divisibility of a normalized
endpoint is needed. Throughout this calculation $p$ is odd. Put
\[
 a_n=\frac{(4n)!}{(n!)^4},\quad
 H(X)=(X+1/4)(X+1/2)(X+3/4),\quad R(x)=1-256x.
\]
Thus $n^3a_n=256H(n-1)a_{n-1}$. Let $f,g$ be unit arguments on
a regular chart with $R(f),R(g)$ units and $\lambda_*=f^p/g\equiv
1\bmod p$. In this subsection $f$ denotes the source argument.
Write $\theta=x\,d/dx$.

\begin{lemma}[Division and the extra coordinate]\label{l:digits16}
There is a restricted series $\Psi$ with
$\Psi(n)=a_{pn}/a_n$ for $n\ge0$. Put
\[
 \begin{aligned}
 A_j(Y)&=\prod_{i=0}^{j-1}\frac{256H(Y+i)}{(Y+i+1)^3},\qquad
 K_g Q=X^3Q(X)-256gH(X)Q(X+1),\\
 Z_i(X)&=\Psi(X)\lambda_*^X
            \sum_{j=0}^{p-1}(pX+j)^i A_j(pX)f^j .
 \end{aligned}
\]
The coefficient of degree $k$ of $\Psi$ and of $Z_i$ has valuation
at least $k(1-1/(p-1))$. Divide uniquely as
$Z_i=K_g Q_i+\sum_{j=0}^2 F_{ij}X^j$ and set $B_i=Q_i(0)$.
For $0\le i\le2$ form the three rows $(F_{i*},B_i)$ and add
$(0,0,0,p^3)$ as the final row. The resulting matrix
$\mathcal F$ is horizontal for the source and target systems
in jets $(y,\theta y,\theta^2 y,r)$ of
\[
                  (\theta^3-256xH(\theta))y=r,\qquad dr=0 .
\]
\end{lemma}
\begin{proof}
Let $a_{pn}/a_n=u(n)$. Removing multiples of $p$ gives $u(0)=1$ and
$u(n+1)=D_0(pn)u(n)$ with
\[
 D_0(Y)=
 \frac{\prod_{1\le j\le4p,\ p\nmid j}(4Y+j)}
      {\prod_{j=1}^{p-1}(Y+j)^4}.
\]
In the localization of $\Z_p[Y]$ at polynomials with unit
constant term, $D_0\equiv1\bmod p$. Indeed each of the four
numerator blocks reduces to $(4Y)^{p-1}-1=Y^{p-1}-1$.
Set $D_{[0]}=1$ and
$D_{[b+1]}=(D_0(Y)D_{[b]}(Y+p)-D_{[b]}(Y))/p$.
All these elements lie in the localization because translation
by $p$ is the identity modulo $p$. For the forward difference
$\Delta_+$, induction gives
$\Delta_+^b u(n)=p^b u(n)D_{[b]}(pn)$.
The Newton sum $\sum_b\Delta_+^b u(0)\binom Xb$ therefore
converges in coefficient norm and has the required values by
binomial inversion. Its term of index $b$ has valuation at least
$b-v_p(b!)\ge b(1-1/(p-1))$. Only $b\ge k$ contribute in degree
$k$. The same degree bound holds for the exponential of
$X\log\lambda_*$ by the factorial estimate, and $A_j(pX)$ has
valuation at least $k$ in degree $k$ since $j<p$. The bound is
preserved under multiplication.

The leading coefficient of $K_gX^b$ is $R(g)$ in degree $b+3$.
Descending polynomial division is bounded in coefficient norm
and extends to restricted series. Uniqueness follows by reducing
an integral relation at each finite precision, where it is
polynomial. For the horizontal equation write $[P]$ for the row
of remainder coefficients and the quotient at zero. The companion
$\mathcal A(x)$ has upper two shift rows, third row
$(256xH_0,256xH_1,256xH_2,1)/R(x)$ for $H_j=[X^j]H$ and
last row zero. We have
\[
 [(d+X\,d\log g)P]=d[P]+[P]\mathcal A(g)\,d\log g .
\]
Indeed on $1,X,X^2$ this is the companion identity including
$[X^3]_4=1/R(g)$. On $K_g Q$ the operator on the left passes
through $K_g$ since differentiating $g$ supplies the shift
$X+1$. Its last component is $dQ(0)$.
Coefficient differentiation is valid by convergence on a slightly
larger chart as detailed below, or by shrinking the free variable
temporarily. Now
\[
 \begin{aligned}
 (d+X\,d\log g)Z_i &=Z_{i+1}\,d\log f,\\
 R(f)Z_3-256f\sum_{i<3}H_i Z_i&=p^3 K_g(\Psi\lambda_*^X).
 \end{aligned}
\]
For the second equality evaluate at $X=n$ and multiply by $a_ng^n$.
The recurrence cancels the terms with indices $pn+1$ through
$pn+p-1$, leaving
$(pn)^3 a_{pn}f^{pn}-(pn+p)^3 a_{pn+p}f^{pn+p}$.
This is also the evaluated right side by the recurrence for
$a_{n+1}$. Equality on $n=p^j$ implies equality of the series,
by taking limits after removing successive lower coefficients.
The fourth entry contributed by the last identity is $p^3$.
Applying the row formula now gives
\[
 d\mathcal F=\mathcal A(f)\mathcal F\,d\log f
                      -\mathcal F\mathcal A(g)\,d\log g ,
\]
as claimed.
\end{proof}

\subsection{Checking the frame without a CM row}
Use the full level $2^b$, $b\ge3$, enlarged by a power of two
as necessary. The compactification over the unramified ring
with the prescribed Weil pairing is smooth with geometrically
connected fibres and disjoint cusps with Tate parameters
\cite[Theorems 2.2 and 2.3]{CC16}. The isogenies below have
degree a power of two, so their kernels and target markings
are recorded by a sufficiently high such level also at $p=3$.
Use the following modular parameters.
\[
 t_i=(\eta(z)/\eta(iz))^{24/(i-1)},\quad
 G_i=-D\log t_i\quad(i=2,4),\qquad
 x_2=\frac{t_2}{(t_2+64)^2},\quad T_2=\frac{t_2-64}{t_2+64},
\]
where $i$ in $iz$ is the integer index and $\eta$ is the Dedekind
eta function. The Hauptmodul and elliptic point data are in
\cite[Table 2]{Mai16}, whose parameters are $4096/t_2,256/t_4$.
Thus $t_2$ has cusps at zero and infinity and one elliptic point,
of order two at $-64$, while $t_4$ has three cusps and no elliptic
point. The frame calculation is in characteristic zero throughout.

\begin{lemma}\label{l:frame16}
For $L_2=\theta^3-256xH(\theta)$ and $x=x_2(z)$,
\[
 D^3(y/G_2)=f_2 L_2 y,\qquad
 f_2=T_2 G_2^2=\frac{4E_4(2z)-E_4(z)}3 .
\]
\end{lemma}
\begin{proof}
Write $T=T_2$, $G_*=G_2$, $u=D\log G_*$ and $W=u^2-2Du$.
Since $G_*$ has weight two, $u(\gamma z)=(cz+d)^2u(z)
+2c(cz+d)/(2\pi i)$ for $\gamma\in\Gamma_0(2)$.
The cross term and square term cancel in $W$, which has
weight four. The differential $-d\log t_2$ is nonzero off the
cusps on the coarse curve. In the upper half-plane its pullback
has a simple zero precisely over the elliptic point, because
the local degree is two. There $W/G_*^2$ has pole order at
most four upstairs, hence at most two downstairs. At either cusp
$G_*$ in the cusp frame has nonzero constant term from the
logarithmic differential and $W$ has zero constant term by
the same transformation calculation. Thus $W/G_*^2$ is a
multiple of $x_2$. Since $G_*=1+24q+O(q^2)$, the multiple is
$-48$. Hence
\[
 W=-\tfrac3{16}(1-T^2)G_*^2,\quad
 D\log x_2=T G_*,\quad DT=-\tfrac12(1-T^2)G_* .
\]
The coefficients of $\theta^3,\theta^2$ in $D^3(y/G_*)$ are
$T^3G_*^2,3T G_*DT$. The coefficient of $\theta$ is
$D^2T-u DT+TW=T G_*DT+TW$, and the constant term is
$(DW/2-uW)/G_*$. Substitution yields $T G_*^2$ times
\[
         T^2,\quad -\tfrac32(1-T^2),\quad
         -\tfrac{11}{16}(1-T^2),\quad -\tfrac3{32}(1-T^2),
\]
respectively. This proves the differential identity.
Finally $T G_*^2$ is holomorphic even at the elliptic point,
where the two zeros of $G_*^2$ cancel the pole of $T$ upstairs.
The quotient of any holomorphic weight-four form by $G_*^2$
has at most a simple pole there downstairs and is regular
elsewhere. It is therefore in the span of $1,1/(t_2+64)$.
The constant and linear coefficients at infinity determine
the form. Both candidates for $f_2$ start with $1-80q$.
\end{proof}

\subsection{The three digit columns}
We now transport the extended division of Lemma~\ref{l:digits16}
to a common frame, including at three.
For $h(z)=az+b$ define
$h^*f=a^2f(hz)$ in weight four. The three entries and the column are
\[
 h_\infty=z,\quad h_0=z/2,\quad h_1=(z+1)/2,\qquad
 U=2(B^0_{2,h_\infty}-B^0_{2,h_0}-B^0_{2,h_1}).
\]
Here $B$ is the fourth column with three entries $Q_i(0)$,
$i=0,1,2$, of Lemma~\ref{l:digits16}.
The change of jets to $Y=v y(x_2(hz))$ with
$v=G/(aG_2(hz))$, $r=\partial_0\log x_2(hz)$ is
\[
 P_{2,h}=\begin{pmatrix}
 v&0&0\\ \partial_0v&vr&0\\
 \partial_0^2v&2r\partial_0v+v\partial_0r&vr^2
 \end{pmatrix},\qquad B^0_{2,h}=P_{2,h}B .
\]
The homogeneous block changes by left multiplication by $P_{2,h}$
and right multiplication by the inverse target matrix. Let $F_h^0$
be the resulting homogeneous block. Lemma~\ref{l:frame16}
gives $D^3(Y/G)=h^*f_2\,r_0$ if $L_2 y=r_0$, since
$Y/G=y(x_2(hz))/(aG_2(hz))$ and $D$ contributes $a$
at each differentiation. Dividing by $G^2$ makes the operator
monic in $\partial_0$. Hence with $u_h=p^{-3}B^0_{2,h}$ and
$a_h=h^*f_2/G^2$, Lemma~\ref{l:digits16} gives
\[
 d u_h-\omega_0 H^0 u_h
  =e_3\omega_0 a_h-p^{-3}F^0_h e_3\omega_0' a_h' ,
\]
where primes indicate pullback from the target, with conjugate
coefficients. Indeed the last diagonal entry of the extended
matrix is $p^3$ and the change of frame is the identity on
that coordinate. We prove below in Lemma~\ref{l:anchor13}
that all three blocks are equal to the same $F^0$ using
only these three individual equations.

Write $f_2=(4E_4(2z)-E_4(z))/3$. The identity
$E_4(z/2)+E_4((z+1)/2)=18E_4(z)-16E_4(2z)$ follows by
$\sigma_3(2n)=9\sigma_3(n)-8\sigma_3(n/2)$. It gives
$2(h_\infty^*f_2-h_0^*f_2-h_1^*f_2)=E_4$. Once the common
block has been identified, summing gives for $u_{\rm dig}=p^{-3}U$
\begin{equation}\label{e:inh13}
 d u_{\rm dig}-\omega_0H^0u_{\rm dig}
  =e_3\omega_0 E_4/G^2-p^{-3}F^0e_3\omega'_0 E'_4/(G')^2 .
\end{equation}
This is an equation in both variables. Restriction to a lift
includes its derivative in $\omega'_0$.

\subsection{Closed affinoids, deleted tubes and the two-variable column}
We recall the estimates needed to use this input. Retain a smooth
affine open on which the finitely many arguments, $1-C_i x_i$,
jet denominators and inverse changes of frame are regular units
whenever inverted. To justify this deletion also at three, write $Q=q^{1/N}$
at the standard cusp of the full level. The eta products give
$x_2(hz)=\zeta Q^{aN}(1+O(Q))$, with $\zeta$ of order
dividing two, and $G_i=1+O(q)$ with integral coefficients.
The logarithmic derivative of $x_2(hz)$ in the common frame
starts with $a$, and $v$ starts with $1/a$. Thus the
determinants and all functions required as units on the
regular chart have nonzero reductions at the generic point
of the integral special fibre. Here one reads the orders on
the cuspidal formal neighbourhood using the full-level
expansion of \cite[Theorem 2.3]{CC16}. The jet changes are
algebraic since the ratios of weight-two forms are ratios
of differentials. Each removed zero or pole set on that
fibre is finite.
On its completed tube take a lift of Frobenius and allow a free
integral change of the target by $pZ$ in an \'etale coordinate.
For digit arguments $f_0,g_0$ at source and target,
$f_0^p/g_0-1$ is divisible by $p$ there. In a sufficiently small
strict enlargement it has valuation at least $3/4$. Indeed near
an omitted point a denominator of order $d_0$ modulo $p$ is
$t^{d_0}V+pW$ with $V$ integral invertible. At $v_p(t)=\rho$
its inverse costs $d_0\rho$ and successive corrections gain
$1-d_0\rho$. Apply this also to the target denominators.
The numerator of the difference still has its factor $p$ before
division. There are only finitely many functions to bound.

The degree $j$ term of the exponential loses at most
$v_p(j!)\le j/(p-1)$ against $3j/4$. By Lemma~\ref{l:digits16}
the other factors have at least the same margin
$\delta_p=3/4-1/(p-1)\ge1/4$ per degree. The finitely many
powers of the arguments and the jet changes contribute at
most a fixed loss and a fixed multiple of $\rho$.
Each elimination chain has length at most $j$ up to a
fixed shift and introduces at most one inverse $1-C_i g_0$ and
a bounded numerator per step. Thus the estimate including the
finite jet changes is
\[
                j\delta_p-C_0-C_1(j+1)\rho .
\]
The ultrametric inequality does not charge for the number of
chains. Take $C_1\rho<1/8$. This proves uniform convergence on
the closed regular chart and on an outer annulus of each deleted
disc in its own chart. It makes no estimate at a pole of an
individual auxiliary argument.

On a noncuspidal residue disc, $t_4$ is an \'etale coordinate
on the generic fibre and
$\omega_0$ has no zero. The homogeneous connection in $J$ is
regular and is the proper smooth Gauss--Manin connection. For
clarity, the overconvergent coefficient used here is the one in
the liftable case of Berthelot's theorem
\cite[Propositions 3.2, 3.4 and Theorem 5.1]{Laz}. Complete a
projective closure of the square over the smooth compactified
modular curve. Over the retained base the formal morphism is the
given smooth proper lift. Shrinking a strict neighbourhood removes
the proper image of the nonsmooth locus. Proper relative de Rham
comparison gives the indicated connection, and the graph of
\S\ref{s:graph} realizes its Frobenius by the two projections.
The convergent Taylor isomorphism trivializes the connection on the
whole open residue disc, including a supersingular disc. The
weight-four forcing terms are regular there, as quotients of
holomorphic quadratic differentials by $\omega_0^2$. Integration
in a Taylor basis converges on the open disc by the radius estimate
in Proposition~\ref{p:disc}. Hence each extended system has a
fundamental matrix on its whole disc.

Sandwich the extended digit matrix between the inverse source
fundamental matrix and the target fundamental matrix. On the
outer annulus with free target parameter its two partial derivatives
vanish by horizontality. Its Laurent and power series coefficients
other than the constant therefore vanish. This constant gives the
extension on the entire product of discs. A common smaller annulus
and a ball of targets of positive radius give uniqueness, first in
the target and then in the source. This continuation does not evaluate a raw power
series outside its convergence domain.

\subsection{Fixing both constants by the extension}
The retained fourth column and its forcing suffice for normalization.

\begin{lemma}\label{l:anchor13}
On the regular chart for a dagger Frobenius lift, every
level-two digit block associated to the three maps above equals
the geometric Frobenius in $J$. For any primitive of (1)
in the rigid graph complex its relative section $\alpha$
satisfies $u_{\rm dig}=J\alpha$ on that lift. The lift can be
prescribed through an unramified point of any given
noncuspidal residue disc and its conjugate before deleting the
auxiliary bad reductions.
\end{lemma}
\begin{proof}
\emph{Choice of the lift.}
Let $P_0$ be an unramified lift of the desired special point,
after enlarging the finite residue field. Take an affine
neighbourhood with an \'etale parameter $s$ at this reduction
and shrink to the \'etale locus. In the conjugate target
coordinate use $s'=s^p+pg$ with the integral constant
$g=(\sigma s(P_0)-s(P_0)^p)/p$.
Lift the remaining \'etale equations by Newton iteration starting
from the Frobenius reductions. Their Jacobian is a unit. On a
small strict enlargement the initial error times the squared
inverse Jacobian norm is still less than one, giving a dagger
lift. Uniqueness on the marked disc gives the specified value.
Perform this construction on conjugate components as needed.

\emph{Horizontal endomorphisms.}
The global horizontal sections of $V$ are zero and those of
$\operatorname{End}V$ are scalars. In detail, Lemma~\ref{l:rig}
makes any convergent such section overconvergent. It thus reaches
an outer annulus of each omitted disc. A Taylor basis at a smooth
point makes it constant there and extends it. At a cusp use the
Tate basis with constant nilpotent logarithmic residue $N$,
including cusp width, or its induced endomorphism residue.
On Laurent coefficients $(kI+N)a_k=0$ kills every $k\ne0$.
The section therefore extends in the logarithmic bundle.
Rigid GAGA makes it algebraic on the compactification. Taking the
kernel of the algebraic connection on global sections commutes
with scalar extension. Over the complex numbers the upper and
lower level unipotents generate a Zariski dense subgroup of
$\mathrm{SL}_2$ since each supplies its entire one-parameter
subgroup by closure. Its symmetric square has no invariants and
scalar commutant. These conclusions hold separately on each
geometrically connected component. A finite extension of the
constant field does not change them, by expanding in a basis
over the unramified coefficient field.

\emph{Evaluation by residues.}
For clarity this argument is applied to each of the three
level-two matrices separately. It does not assume they have
the same homogeneous block. For any of the three affine maps $h$
write
\[
 \xi_h=(h^*f_2)\,d\log q\,\omega^2 .
\]
This is the filtered relative coefficient of an absolute class.
In fact let $k(z)=(Az+B)/D_1$ with $A,D_1>0$ powers of two
and $B$ integral, taking $k=h$ or $2h$. The map
$E_z\to E_{kz}$ on the complex tori given by multiplication
by $A$ has degree $AD_1$, since $Az=D_1(kz)-B$.
It is the marked isogeny attached to this inclusion of lattices,
defined algebraically by the corresponding torsion kernel.
It extends over the smooth integral open because the degree
is prime to $p$. Pull back the Eisenstein class of
Lemma~\ref{l:top13} on the target square and divide by $AD_1$.
The two differentials on the elliptic factors each acquire $A$
and the differential on the base acquires $A/D_1$. Thus the
coefficient is $k^*E_4$ since
$A^2(A/D_1)/(AD_1)=(A/D_1)^2$. The difference of these
normalized pullbacks for $2h$ and $h$, divided by three, gives
$\xi_h$ by Lemma~\ref{l:frame16}. This division takes place
over $\Q$ even when $p=3$. The statement about algebraic
differentials follows by the complex comparison, hence also
after base change at the finite place. We use a common fine
level on the sources and a fixed target level, so there is
no compatibility of classes at different levels to assume.

Proposition~\ref{p:pr} applied to this absolute class produces
a dagger section $\alpha_h$ with
$\nabla\alpha_h=\xi_h-p^{-3}\Phi_\varphi\varphi^*\xi_h$.
Indeed the primitive is a cochain in the complex of
overconvergent forms, and its relative image is a section of
the overconvergent relative bundle on the affine open.
The class of $\xi_h$ on this open is nonzero. At the standard
cusp use the Tate frame $\omega,\nu$ of the preceding calculation,
in which $\nabla\omega=\nu\,d\log q$ and $\nabla\nu=0$.
With parameter $Q=q^{1/N}$, the coefficient of $\omega^2$
in a covariant derivative is the ordinary differential of
its $\omega^2$ coefficient. It has zero Laurent residue.
In $\xi_h$ this residue is $N a^2$, where $a=h'$, since $f_2$
has constant term one. It remains nonzero after every indicated
level refinement. A dagger primitive on the regular open would
restrict to a Laurent primitive on this annulus, a contradiction.

Apply Proposition~\ref{p:cal16} in frame $J$, with $r=1$,
$b=p^{-3}$, forcing $\xi_h$, and candidate column
$p^{-3}B^0_{2,h}$. The preceding monodromy calculation gives
$H^0(V)=0$ and scalar commutant, and the nonzero residue gives
injectivity. Consequently the three homogeneous blocks all
equal the geometric Frobenius. This proves the common-block
assertion used in \eqref{e:inh13}. Applying the same criterion
to the signed combination, now with $\xi$ of residue $N$,
gives $u_{\rm dig}=J\alpha$ for the absolute class in the
statement. Any change of primitive gives a horizontal section
and is zero in this relative bundle. This proof uses no
ordinary auxiliary point.

\end{proof}

\subsection{Evaluation without a lift through a ramified point}
Let $K'/\Q_p$ be finite Galois with maximal unramified subfield
$K$, enlarged to contain the values above. Let $\sigma$ be
\emph{any} lift of arithmetic Frobenius to $K'$. In the residue
disc of $P_0$ write $\Phi(P,Q)$ for relative Frobenius from
the fibre over the target point $Q$ to that over $P$, with
target conjugate component. For independent variables it is a
linear map on the target bundle. It is defined from the central
map by horizontal transport at both ends. At $Q=\sigma P$,
applying $\sigma$ to coordinates before this map gives
$\Phi_\sigma$ on the fibre.

\begin{proposition}\label{p:disc13}
For any $P$ in this disc defined over $K'$,
\[
 p^{-3}U(P,\sigma P)=J_P(1-p^{-3}\Phi_\sigma)u_0(P).
\]
Here $u_0(P)$ is the point coordinate of the restriction of the
fixed absolute $\mathcal E$. No ordinarity or ramification
bound on $P$ is used.
\end{proposition}
\begin{proof}
\emph{The relative test before changing frames.}
Work throughout over the same local ring with fraction field
$K'$. On the projected square over a smooth affine open containing
the reduction of $P_0$, let $Y=E_{P_0}^2$. Choose the base lift
of Lemma~\ref{l:anchor13} before deleting any further digit poles.
There is a canonical connecting map
\[
 \delta:H^2_{\rig}(Y_k/K')\longrightarrow
                   H^3_{\rig}(X_k,Y_k/K'),\qquad z\mapsto(0,z)
\]
in the indicated fibre convention. It is injective on the chosen
summand. Indeed the relative cohomology sheaves of the square
over the base vanish there outside degree two. The degree-two
group of the total space therefore identifies by Leray with
$H^0_{\rig}(S_k,V)$, which vanishes by the monodromy proof of
Lemma~\ref{l:anchor13}. Shrinking the open as there does not
alter this vanishing.

Let $D_\sigma=1-p^{-3}(\phi\otimes\sigma)$ on the rigid cohomology
of the pair. We claim that the following is an equality of
\emph{classes}, before any choice of the graph as a frame,
\begin{equation}\label{e:rel13}
 D_\sigma\spc[(x,0)]
       =-\delta\big((1-p^{-3}\Phi_\sigma)u_0(P_0)\big).
\end{equation}
Here we use the smooth diagram $(X,Y)$ in
\cite[Proposition 3.5.2 and Remarks 3.5.3--3.5.4]{DM} and scalar
extension \cite[Remark 3.3.4]{DM}. To compute the relative coordinate, take the diagram with simultaneous
restriction on its three legs, using the specialization zigzag
on the diagram. The pair of filtered cochains is $(x,0)$ by
Lemma~\ref{l:top13}. If a resolution replaces the zero restriction
by $Dw$, use $(x,w)$ and subtract the corresponding boundary
on $Y$ below. In a model for these maps write
$h=\iota v+D_\sigma u$, where $v,u$ are as in \S2 and here
$D_\sigma$ denotes the same difference on the scalar extended
rigid complex. Indeed $\phi\otimes\sigma$ commutes with extension
from the unramified leg, since $\sigma|_K$ is the Frobenius of
$K$. Functorial rigid cochains can be used on the entire pair
before scalar extension. The change to this model is a change
of diagram, so the restriction map is retained. Thus
$Dh=D_\sigma\spc x$. Subtract the relative boundary of $(h,0)$
from $D_\sigma\spc(x,w)$. The result is
$(0,D_\sigma\spc w-h|_Y)$. To identify the second entry, take
$b|_Y=Dy$ by Lemma~\ref{l:pt} and use
\[
 [h|_Y-D_\sigma\spc w]
   =\iota[v|_Y-Ay]+D_\sigma[u|_Y-\spc w+\iota y]
   =(1-p^{-3}\Phi_\sigma)u_0(P_0).
\]
This proves \eqref{e:rel13}. Equivalently the computation is
the map of homotopy fibres induced by
$D_\sigma\iota=\iota A$. It is unchanged by replacing the diagram
by a quasi-isomorphic one.

\emph{Compute the same relative class in the graph frame.}
We now need the action of Frobenius on ordinary relative rigid
cohomology only. Take the product of the source and the target
over the chosen base lift. Its graph tube and its restriction over
$(P_0,\sigma P_0)$ form a pair. By Lemma~\ref{l:graph} both first
projections are quasi-isomorphisms, so the induced map on the
relative cone is a quasi-isomorphism too. The second projections,
with $\sigma$ on the coefficients, represent the special-fibre
Frobenius of this pair. In these smooth lifts specialization of
the algebraic form is its restriction as an overconvergent form.
It commutes with the point restriction, which is strictly zero.
Hence the class on the left of \eqref{e:rel13} is represented by
\[
                       (i\spc x-p^{-3}j\spc x,0).
\]
Its absolute image is zero by \eqref{e:rel13}. Choose \emph{any}
absolute primitive $h_g$ of the first entry in this graph complex.
Subtracting the relative boundary of $(h_g,0)$ gives
$(0,-h_g|_Y)$. Injectivity of $\delta$ proves
\[
       i^{-1}[h_g|_Y]=(1-p^{-3}\Phi_\sigma)u_0(P_0).
\]
Thus $h_g$ need not be the image of a specified primitive from
the syntomic diagram. This is the benefit of retaining the pair.

\emph{The central digit value.}
Apply the base differential calculation of
Proposition~\ref{p:pr} to $h_g$. Its relative section satisfies
(2), with the connection equality needed here. By
Lemma~\ref{l:anchor13} the section in frame $J$ equals
$u_{\rm dig}$ on the regular chart. If the central reduction
was omitted, the graph section exists before deletion. The digit
section is the analytic continuation from an outer annulus.
Equality on the annulus gives equality at $P_0$. The same
argument gives equality of the homogeneous blocks at the central
pair.

\emph{Two-variable transport.}
Let $s(P)$ be the section obtained by Proposition~\ref{p:disc}
from $u_0(P_0)$, and $s^\sigma(Q)$ its conjugate section on the
target disc. It satisfies the equation with $\xi^\sigma$ and
$s^\sigma(\sigma P)=\sigma s(P)$. This last identity follows
by conjugating the Taylor integral coefficient by coefficient.
Put
\[
                   b(P,Q)=s(P)-p^{-3}\Phi(P,Q)s^\sigma(Q).
\]
Horizontality of $\Phi$ in both variables gives
$\nabla b=\xi-p^{-3}\Phi\,\xi^\sigma$ with the respective
pullbacks understood. The homogeneous digit block coincides
with $\Phi$ in $J$ everywhere on the product, since both are
horizontal with the same central value. Therefore
$J b-u_{\rm dig}$ solves the homogeneous equation in the source
and has zero derivative in the target by \eqref{e:inh13}.
In Taylor bases it is constant and its central value is zero.
Set $Q=\sigma P$. The two transports identify this map with the
semilinear fibre map by proper smooth comparison on the common
special fibre. Proposition~\ref{p:disc} gives $s(P)=u_0(P)$,
as required.
\end{proof}

\subsection{A check on the restriction homotopy}\label{s:square15}
For clarity we verify what compatibility of models means in the
preceding argument. Write $r:C_X\to C_Y$ for restriction and use
$d_r(x,y)=(dx,rx-dy)$. Suppose a new restriction $r'$ has
comparison maps $F_X,F_Y$ and degree $-1$ homotopy $H$ with
\[
                F_Yr-r'F_X=dH+Hd .
\]
The map of relative complexes is
\[
          (x,y)\longmapsto (F_Xx,F_Yy-Hx).
\]
Indeed the second component of its differential is
$r'F_Xx-F_Ydy+dHx=F_Y(rx-dy)-Hdx$. The map preserves the
connecting class $(0,z)$ and is a quasi-isomorphism when both
$F$'s are so, by the cone exact sequence. Dropping $Hx$ without
checking the square could change the fibre coordinate.

Here are the squares used in the calculation.
Take the simultaneous diagram of the smooth total space and
the smooth fibre over the chosen integral section as in
\cite[Remark 3.5.4]{DM}. On the lifted open, restriction of an
algebraic logarithmic form to a strict neighbourhood, then
pullback to the fibre, equals pullback followed by restriction.
The latter statement can be checked on a function and its
differential and so holds on exterior products. Covers of the
total space induce covers of the fibre. Their ordered intersections
and refinement maps give the same commuting squares on the
associated total complexes. In particular for specialization of
the top form we can use $H=0$. This is the smooth lift description
of specialization in \cite[\S3.5.1]{DM}. There the map to
the de Rham complex of the weak completion is functorial on
smooth schemes. In passing to the
graph tube take the inverse images of those covers under the
two projections and a common refinement. Restriction commutes
with both pullbacks, since the lift passes through the two marked
centres. The first projection is a quasi-isomorphism on both
objects of the diagram by Lemma~\ref{l:graph}. The second induces
Frobenius on the pair by reduction of the two projections.
Thus the graph calculation uses a roof of relative complexes.
If a resolution implements one of the squares only up to
homotopy, the displayed map gives the same calculation with
the corresponding endpoint term retained. These verifications
concern the marked centre. At a ramified argument the last
operation is the two-variable transport above.

\subsection{A direct comparison at a ramified section}
\label{s:product15}
We give a second proof of Proposition~\ref{p:disc13}. This one
does not use the motion formula of Proposition~\ref{p:disc}.
It uses a larger graph tube, so that the base point and its
conjugate can be prescribed simultaneously without a lift of
Frobenius preserving either section.

\begin{lemma}[A graph in two independent base variables]\label{l:product15}
Work on the projected square over the smooth open before deleting
the auxiliary digit poles. Write $\Gamma_S$ for the graph of
relative Frobenius of the special base and $\Gamma_X$ for the
graph of the corresponding map on the special total space.
Use product frames, and on characteristic-zero tubes write
\[
 W={]}\Gamma_S{[}\ \subset S^{\rm an}\times(S^\sigma)^{\rm an},
 \qquad
 T={]}\Gamma_X{[}\ \subset X^{\rm an}\times(X^\sigma)^{\rm an}.
\]
The notation refers to the integral smooth frames with strict
neighbourhoods at the omitted boundary. Write $i,j$ for the two
pullbacks on $T$, with $\sigma$ on coefficients for the second.
The first projection computes the same absolute rigid cohomology
as the source. In relative degree two over $W$, the first pullback
identifies the projected connection on $T$ with the pullback of
$V$ from the first variable. The second pullback relative to this
identification is the horizontal two-variable Frobenius map.
For any integral section $P$ of the base and the conjugate
section $Q=\sigma P$, restriction to the base pair $(P,Q)$
gives the rigid graph of the fibre, even if the field of $P$
is ramified.
\end{lemma}
\begin{proof}
The conjugate integral frame is obtained by twisting coefficients
by $\sigma$. On the special fibre this twist is by the $p$th power.
Thus the reductions of $(P,\sigma P)$ lie on $\Gamma_S$.
Only equality of reductions modulo the maximal ideal is used.

On a smooth affine product chart let $s$ be a base parameter
and $y_1,y_2$ relative parameters of the square. Choose target
coordinates $s',y'_1,y'_2$ around the Frobenius image. Their
reductions on the graph lift locally to a function $g(s)$ and
functions $g_i(s,y)$ on the first chart, respectively. In the
tube one has open polydisc coordinates
\[
      v=s'-g(s),\qquad z_i=y'_i-g_i(s,y).
\]
Indeed formal \'etaleness gives the unique lifts with the
specified reductions once these differences of norm less than
one have been fixed. The contraction of Lemma~\ref{l:graph}
in all three coordinates computes the absolute comparison.
For the relative statement retain $s,s'$ and contract only the
$z_i$. This is a local homotopy between relative projection
and the identity, also after tensoring by each exterior power
of the base differentials. The estimates there apply on each
smaller polydisc. The global quasi-isomorphism is induced by
pullback, so the local choices need not agree on overlaps.
Proper smooth relative comparison and base change identify the
first bundle with the indicated pullback. Keeping base forms
through exterior degree one identifies the connection by the
connecting map for the filtration modulo two base forms. Thus
both pullbacks respect the connections in the two variables.

On a dagger graph $s'=\varphi(s)$ the second projection gives
exactly the Frobenius of Lemma~\ref{l:graph}. At a marked pair
the same two projections give the graph of Frobenius of the
special fibre in its two chosen smooth frames. These are the
restriction morphisms of the product frame, since the graph
of the fibre is its restriction over the reduced pair.
In Taylor frames a horizontal morphism is constant on every
product of the two residue discs. Its central value therefore
identifies it with the two-variable morphism used above.
\end{proof}

\paragraph{First specialize the actual pair.}
We record the order of maps in the endpoint check of
V.~Men\dj{}u\v{s}i\'c. Use the integral base containing $P$
and its conjugate, and the two diagrams $Y\to X$ and
$Y^\sigma\to X^\sigma$. In the following diagram each row
is an arrow defining a mapping fibre:
\[
 \begin{array}{ccc}
 C_{\dR}(X)&\longrightarrow&C_{\dR}(Y)\\
 \downarrow\scriptstyle{\spc_X}&&\downarrow\scriptstyle{\spc_Y}\\
 C_{\rm weak}(X)&\longrightarrow&C_{\rm weak}(Y)\\
 \downarrow\scriptstyle{\operatorname{pr}_1^*}&&
 \downarrow\scriptstyle{\operatorname{pr}_1^*}\\
 C(T)&\longrightarrow&C(T_{P,Q}).
 \end{array}
\]
Use the analogous second diagram for $\operatorname{pr}_2$.
The first square comes from the functorial map of differential
graded algebras in \cite[\S3.5.1]{DM}, evaluated on a smooth
diagram as in their Remark 3.5.4. Here $C_{\rm weak}$ denotes
de Rham cochains on the generic fibre of the weak completion.
Take the pullback covers on the total space and on the fibre,
then the common refinement in the product. On every intersection
the two restrictions in the lower square coincide on functions
and their differentials. They commute on total cochains since
all pullbacks preserve the ordered cover maps. Thus the upper
arrow of mapping fibres acts by $(x,w)\mapsto
(\spc_X x,\spc_Y w)$, and the lower arrows retain the endpoint
zero of $(x,0)$. The first projection is a quasi-isomorphism
on both objects by Lemma~\ref{l:product15}, hence on mapping
fibres by the long exact sequence. The second projection acts
by special Frobenius on the pair. Neither square requires a
lift sending the ramified section to its conjugate.

To locate the possible error, a representative $(A_T x,\eta)$
with $A_T x=i\spc x-p^{-3}j\spc x$ and $Dh_T=A_Tx$ would give
$(0,\eta-h_T|_{P,Q})$ after subtraction of the boundary.
In the common restriction model just constructed $\eta=0$.
Under a replacement by a square commuting only up to homotopy
one must include $-Hx$ from Section~\ref{s:square15}.
The Gysin result \cite[Proposition 3.7.3]{DM} is used later for
projective trace, separately from this specialization calculation.

\begin{proof}[Direct proof of Proposition~\ref{p:disc13} by the product frame]
Use $Y=E_P^2$ over the actual integral section and apply
Lemma~\ref{l:diagram15} with $j=i=3$, $a=\spc[(x,0)]$ and
$A'=1-p^{-3}(\phi\otimes\sigma)$. The filtered hypothesis is
Lemma~\ref{l:top13}, and the slope hypothesis follows from
Lemma~\ref{l:pt}. On the projected summand $\delta$ is injective
by the same Leray calculation as at the unramified centre,
since the total space and its special open have not changed.
The first assertion of Lemma~\ref{l:diagram15} gives
\[
                  A'a=-\delta A'u_Y .
\]
Compute this particular relative class in the product frame of
Lemma~\ref{l:product15}. Its representative is
$(i\spc x-p^{-3}j\spc x,0)$. The form vanishes on the source
and conjugate fibres, and the specialization square is the
commuting restriction square of Section~\ref{s:square15}.
There is an absolute primitive $h_T$ since the image of
the relative class on the total space is zero. Subtracting
the differential of $(h_T,0)$ and using injectivity gives
\[
                    i^{-1}[h_T|_{P,Q}]=A' u_Y.
\]

It remains to identify the relative section of this primitive.
Set $\alpha_T=i^{-1}[(h_T)_{\rm rel}]$. The derivative computation
of Proposition~\ref{p:pr} now takes place modulo two base
differentials over $W$. It gives
\[
 \nabla\alpha_T=\operatorname{pr}_1^*\xi
    -p^{-3}\Phi(P',Q')\operatorname{pr}_2^*\xi^\sigma ,
\]
where $P',Q'$ are independent variables. Restrict first to the
dagger lift of Lemma~\ref{l:anchor13}. Its pullback of $h_T$
is an absolute primitive there, so $J\alpha_T=u_{\rm dig}$ on
that graph in the regular open. On a product of residue discs the
homogeneous blocks agree by Lemma~\ref{l:product15} and
horizontality, using the chosen central pair on that graph.
The inhomogeneous columns have identical differentials in both
variables by \eqref{e:inh13}. In a Taylor basis their difference
is a constant. It vanishes at the graph point, hence throughout
the product. If a reduction was deleted from the regular open,
restrict first to the dagger graph near the omitted point. The
agreement extends from the annulus to the central pair by
the continuation argument preceding Lemma~\ref{l:anchor13}.
The same constant calculation then gives the whole product.
Evaluation at the original $(P,Q)$ proves the proposition.
The argument avoids the assertion that a base Frobenius lift
through an arbitrary ramified pair exists.
\end{proof}

\section{The signed trace and ramified Frobenius lifts}\label{s:sum13}

\subsection{Specification of the left side}
Use the digit trace of Section~\ref{s:digits}, now showing the
choice of Frobenius lift. Put $D_m=m^2D_0$, $\lambda_m=m\lambda$
and
\[
 \begin{aligned}
 \mathcal P_p^\sigma(j(P))
     &=-p^{-3}\mathfrak m_P U(P,\sigma P),\\
 \mathcal T_m^\sigma
     &=\frac1{w(D_m)}\sum_{Q\in\mathcal C(D_m)}
                   \eta_\Delta(Q)\mathcal P_p^\sigma(j_Q).
 \end{aligned}
\]
Choose a characteristic-zero level-four marking with $T_4\ne0$.
There are six cyclic subgroups and at most three are identified
by projective automorphisms, whereas the forbidden value $t_4=16$
is a single point on $X_0(4)$. Noncuspidal reduction is enough for
the continued jets. Define $\mathcal T_m^{\rm Col}$ by replacing
the first line with $-R_{\lambda_m}(u_0(P))/(2\lambda_m)$.
Both expressions are independent of the marking by
\eqref{e:row13}, Proposition~\ref{p:disc13} and invariance of
$\mathcal E$. These definitions use neither an $L$-value nor
a quotient by a regulator.

For $\ell$ prime and $r\ge0$ put
\[
 c_{\ell,r}=[Z^r]\frac{(1-\ell\chi_\Delta(\ell)Z)
                      (1-\ell\chi_d(\ell)Z)}
                     {(1-Z)(1-\ell^3 Z)},\qquad
 C_m=\prod_{\ell^r\Vert m} c_{\ell,r},\quad C_1=1
\]
with the product over prime divisors. Write
$\epsilon_d(\sigma)=\sigma(\sqrt d)/\sqrt d$.

\begin{theorem}[Assembly with an arbitrary Frobenius lift]\label{t:sum13}
For the absolute class, the symbols and the continued digit
column specified above, the signed traces satisfy
\begin{align}
 m\mathcal T_m^{\rm Col}
   &=-\frac{15f B_{2,\Delta}}{\sqrt\Delta}\,
       C_m\,\frac{L}{1-\chi_d(p)p^{-2}},\label{e:allcol}\\
 m\mathcal T_m^\sigma
   &=-\frac{15f B_{2,\Delta}}{\sqrt\Delta}\,
       C_m\, L\,\frac{1-\epsilon_d(\sigma)p^{-2}}
                         {1-\chi_d(p)p^{-2}} .\label{e:allsig}
\end{align}
The argument uses the level-two construction of
Lemmas~\ref{l:digits16} and \ref{l:frame16}, the normalization
of Lemma~\ref{l:anchor13} and the conductor count of
Lemma~\ref{l:roots14}. No ordinary CM eigenrow is required. In particular
\eqref{e:40} follows at $m=1$ for $p\ge3$, $p\nmid d$, including
$p\mid\Delta$. If $p\mid d$ the two choices of the sign in
\eqref{e:allsig} have mean \eqref{e:allcol}.
\end{theorem}
\begin{proof}
\emph{Step 1. The common rational class.}
Let $A_m$ be the class of Proposition~\ref{p:global13} with
the order, weights and endomorphism at $m$. We prove $A_m=C_m A_1$ directly by
Lemma~\ref{l:roots14} at $s=2$ and Proposition~\ref{p:conductors}.
The area and the graph
endomorphism together scale the unnormalized sum $Z_m(2)$
by $m^3$. Replacing $Z$ by $\ell^3 Z$ in its local series gives
the displayed $c_{\ell,r}$. The same calculation applies at
each embedding by the sign argument of Proposition~\ref{p:global13},
using norms prime to $2D_m$. Borel injectivity therefore gives
the rational identity. Only finitely
many fields are needed for any fixed $m$.

\emph{Step 2. The undivided realization.}
Write $u_0$ also for the degree-one twist-two point coordinate,
with $1-p^{-2}\phi$ in the rigid leg. For graph pullback followed
by trace this coordinate commutes with the operation
$R_{\lambda_m}$. First restrict along the graph by functoriality. To trace along
the curve we use \cite[Proposition 3.7.3]{DM} on cohomology.
In the comparison exact sequence for degree $j$ and twist $i$
the two groups adjacent to the connecting map are contributed
by filtered de Rham and Frobenius cohomology in degrees $j-1,j$.
For the surface and the curve take $(j,i)=(3,3)$, and for the point
take $(j,i)=(1,2)$. The filtered groups vanish by dimension.
The Frobenius cone contributes zero since $1-p^{-i}\phi$ is
invertible in the required degrees, including $j-2$, by the slope
bound of Lemma~\ref{l:pt}. Thus the connecting map is an
isomorphism in each case. With the convention of that lemma its
inverse reads off the common comparison coordinate $u_0$ from
the representative with vanishing other entries. The Gysin
square commutes with these connecting maps. Its degree shift
is even and its twist decreases by one. On the elliptic curve
the origin class spans degree two with trace one and Frobenius
multiplier $p$. The inverse connecting maps therefore intertwine
as well. This argument requires no chosen trace on individual
cochains. Proposition~\ref{p:aux} and
Proposition~\ref{p:global13} give
\[
 -2m\lambda\mathcal T_m^{\rm Col}
       =u_0(A_m)=30 f B_{2,\Delta} C_m S_2 .
\]
Insert Corollary~\ref{c:ram} and cancel $\sqrt d$ to obtain
\eqref{e:allcol}. At $m=1$ this also proves \eqref{e:40c}.

\emph{Step 3. Apply the twisted difference to the class.}
The graph is an actual map on integral models. Thus in the
common comparison on the fibre,
\[
 R_{\lambda_m}(\Phi_\sigma v)
                 =p\,\sigma\big(R_{\lambda_m}(v)\big).
\]
The $\sigma$ on the right acts on the whole number, including
the coefficient of the endomorphism. This follows by applying
the commuting square of special-fibre Frobenius with the graph
and tracing the origin class as above. It does not require that
$\sigma$ fix the CM curve or the chosen endomorphism. Hence by
Proposition~\ref{p:disc13} and \eqref{e:row13},
\[
 \begin{aligned}
 -2m\lambda\mathcal T_m^\sigma
   &= (1-p^{-2}\sigma)u_0(A_m)\\
   &=30 fB_{2,\Delta}C_m(1-p^{-2}\sigma)S_2 .
 \end{aligned}
\]
Here the weights are rational. Applying the difference
\emph{before} division by $m\lambda$ avoids any assumption
about a permutation of local markings. The branch value $L$
lies in $\Q_p$ by interpolation, so $\sigma S_2=\epsilon_d(\sigma)S_2$.
This proves \eqref{e:allsig}. No nonvanishing is assumed.

\emph{Step 4. Identify the prime ranges.}
For $p\nmid d$ the quadratic character is unramified and
$\epsilon_d(\sigma)=\chi_d(p)$. This cancels the denominator
regardless of the ramification of $\sqrt\Delta$ or the conductor
$m$. For $p\mid d$, $\chi_d(p)=0$, whereas
$\epsilon_d(\sigma)\in\{1,-1\}$. The ramified quadratic field
has nontrivial inertia action. Multiplication of a fixed lift by
an inertia element reversing $\sqrt d$ exchanges the two signs.
They occur equally often in a finite Galois field containing the
data. Averaging gives the last assertion. This completes the proof
of Theorem~\ref{t:trace15}.
\end{proof}

\begin{remark}[A check on the meaning of the ramified formula]
For $\Delta=m=1$, $d=-7$ and $p=7$, the two factors multiplying
$-35L/2$ are $1-7^{-2}$ and $1+7^{-2}$. By the finite calculation
of \S5.1 the cyclotomic $L$-value is a unit at seven. Thus an
extension with the same right side for \emph{each} lift would
contradict the comparison. The arithmetic mean is a separately
specified left side. This calculation uses the cyclotomic test
and the theorem. Section~\ref{s:ram14} computes the digit
column independently.
\end{remark}

\subsection{A single digit of prime-power length}
\label{s:height16}
The trace can be computed in one division or along a chain
of marked points. The equality of these constructions requires
keeping the fourth coordinate even on the regular chart.
This index counts iterations of the transfer. The wild degree
of a field of roots at a given height is a different invariant.

\begin{proposition}[Composition with the quotient retained]\label{p:power16}
Let $a\ge1$, $q_0=p^a$ and use the level-two data of
Lemma~\ref{l:digits16}. Replace $p$ in the digit length by
$q_0$, $p^3$ in the last row by $q_0^3$, and $\Psi$ by
$\Psi_a(X)=\prod_{i=0}^{a-1}\Psi(p^iX)$.
For a chain $f_0,\ldots,f_a$ of unit arguments with $R(f_i)$
units and $f_i^p/f_{i+1}\equiv1\bmod p$ the extended matrices
satisfy
\[
 \mathcal F_{q_0}(f_0,f_a)=
        \mathcal F_p(f_0,f_1)\cdots\mathcal F_p(f_{a-1},f_a).
\]
The equality in the common frames persists on the product
of the noncuspidal residue discs with successive Frobenius
reductions, using the continued columns. The product is
independent of the intermediate points.
\end{proposition}
\begin{proof}
Define the bounded operator on restricted series by
\[
 D_{q_0;f,g}(P)(X)=\Psi_a(X)(f^{q_0}/g)^X
     \sum_{j=0}^{q_0-1}A_j(q_0X)f^j P(q_0X+j).
\]
Indeed each denominator $q_0X+i$ for $1\le i<q_0$ has
$v_p(i)<a$, so its reciprocal is a convergent geometric series
in $q_0X/i$ times a fixed scalar. There are only finitely
many such factors for fixed $a$. Each substitution in $P$
is bounded by its original coefficient norm.
At $X=n\ge0$ one has
\[
 a_ng^n D_{q_0;f,g}(P)(n)
   =\sum_{j=0}^{q_0-1}a_{q_0 n+j}f^{q_0 n+j}P(q_0 n+j)
\]
by telescoping the factorial ratios. Applying a second digit
of length $q_1$ from $g$ to $k$ therefore partitions the
sum of length $q_0 q_1$ into $q_1$ successive blocks of length
$q_0$. The intermediate powers $g^j$ cancel term by term.
Agreement at all $n$ gives equality of restricted series.

For the additional coordinate one has exactly
\[
 D_{q_0;f,g}(K_f Q)=q_0^3 K_g\big(\Psi_a(X)
                      (f^{q_0}/g)^X Q(q_0X)\big).
\]
To verify this, in the preceding sum with $P=K_fQ$ the term
of index $k$ is
$k^3 a_k f^k Q(k)-(k+1)^3a_{k+1} f^{k+1}Q(k+1)$.
The first and last terms that survive have indices $q_0 n$
and $q_0(n+1)$, which give the formula using
$(n+1)^3a_{n+1}=256H(n)a_n$. Since $\Psi_a(0)=1$, the
quotient at zero is multiplied by $q_0^3$. Thus the row
formed by the three remainder coefficients and the quotient
at zero transforms by right multiplication by $\mathcal F_{q_0}$.
Applying this to $1,X,X^2$ and $K_f1$ proves the matrix identity.

Changing frames cancels each intermediate jet matrix against
its inverse. On a regular product of discs the independence
also follows by writing the extended horizontal matrix as
$Y_i(P_i)C_iY_{i+1}(P_{i+1})^{-1}$ in fundamental matrices
$Y_i$, with $C_i$ constant. The intermediate fundamental
matrices cancel. To see that this is continuation of the
single division, apply the identity with free target increments
$pZ_i$ on the regular chart. At omitted reductions use the
outer annuli of Section~\ref{s:digits}. For fixed $a$, the
finite products in $A_j(q_0X)$ have coefficient valuation at
least the degree minus a constant depending on $a$, by the
geometric expansions above. The factor $f^{q_0}/g-1$ has
valuation at least $3/4$ after shrinking the enlargement as
before. The same positive degree margin therefore gives
convergence before continuation. Each of the finitely many
intermediate lifts can be taken on the same sufficiently thin
annulus, since the valuation in an \'etale parameter changes
from $\rho$ to $p\rho$ for $p\rho<1$ and a displacement in
$p\mathcal O$. Hence the product extends the single division
from a nonempty annulus with open sets of target arguments.
The Laurent identity and the identity principle in the free
variables give uniqueness on the product.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:power16}]
For each of the three maps $h$ take the top right column of
Proposition~\ref{p:power16} after changing frames.
All the intermediate homogeneous blocks are the common
geometric ones by Lemma~\ref{l:anchor13} and transport.
Let $P_0=P$ and $P_a=\varsigma P$, with any intermediate
lifts of the successive Frobenius reductions. Write $\Phi_i$
for the linear map between the two consecutive fibres in
geometric coordinates, and $\Phi_{[i]}=\Phi_0\cdots\Phi_{i-1}$
with empty product the identity. Put
$v_i=p^{-3}J_{P_i}^{-1}U(P_i,P_{i+1})$ in the appropriate
conjugate frames. Matrix multiplication and the signed sum give
\[
  p^{-3a}J_P^{-1}U_{[a]}(P,\varsigma P)=
            \sum_{i=0}^{a-1} p^{-3i}\Phi_{[i]}v_i .
\]
In fact in the term with column $i$ there are $a-1-i$
lower right entries $p^3$ to its right.

Choose the intermediate points to be successive conjugates.
Such a choice exists since $\varsigma$ is a product of $a$
arithmetic Frobenius lifts. For any lift $\sigma$ take
$\sigma$ for the first $a-1$ maps and
$\varsigma\sigma^{1-a}$ for the last. Proposition~\ref{p:disc13}
gives $v_i=u_0(P_i)-p^{-3}\Phi_i u_0(P_{i+1})$, where here
$u_0(\cdot)$ is the undivided point coordinate, functorial
under the conjugations of the data. The sum telescopes to
$u_0(P)-p^{-3a}\Phi_{[a]}u_0(\varsigma P)$.
The graph calculation in Step 3 of Theorem~\ref{t:sum13}
now contributes $p^a$ and acts by $\varsigma$ on the point
coordinate of the graph sum. Therefore
\[
 -2m\lambda \mathcal T_m^{[a],\varsigma}
      =(1-p^{-2a}\varsigma)u_0(A_m).
\]
Substitution of Step 2 and Corollary~\ref{c:ram} proves the
formula. For $p\nmid d$ the factor is
$\sum_{i=0}^{a-1}(\chi_d(p)p^{-2})^i$ after division by the
original Euler factor. For $p\mid d$ it is
$1-\epsilon_d(\varsigma)p^{-2a}$. Averaging over the full
coset of lifts gives one. Taking only the $a$th powers of
single lifts would give sign $+1$ for every even $a$ at a
ramified quadratic field, so these two operations must be
distinguished. This completes the proof of
Theorem~\ref{t:power16}.
\end{proof}

\subsection{The twenty-three primitive traces in the catalogue}
For clarity, the following specialization lists the inputs to
\eqref{e:40} separately from the passage from a marked digit
to an unmarked trace. Use $p\ge5$ and $p\nmid M$, and write
$P(J)=\mathcal P_p^\sigma(J)$. In each row use the parameters
$N,M,b$ of \cite{II17}. Let
\[
 T=\sqrt{1-4c_N/M}>0,\quad w_i=\frac b{(N^2-1)T},\quad
 t=\tfrac12(M-2c_N+MT),\qquad c_N=N^{6/(N-1)}.
\]
The unmarked difference associated to the edge is
$w_i(P(Y)-P(X))$, with $X=J_N(t),Y=J_N(c_N^2/t)$, where
\[
 J_2(t)=\frac{(t+256)^3}{t^2},\quad
 J_3(t)=\frac{(t+27)(t+243)^3}{t^3},\quad
 J_4(t)=J_2\left(\frac{t^2}{t+16}\right).
\]
For the first two formulas the poles at $\infty,0$ have orders
$1,N$. At $\infty$ the expansion is $q^{-1}+744+O(q)$ and
after Fricke it is $q^{-N}+O(1)$. Subtraction of $j$ leaves a
constant, zero at infinity. For $N=4$ the pullback of $t_2$
has a double zero at zero and simple poles at infinity and
$t=-16$, by the cusp widths. Its leading term fixes the factor.

For each line below the edge difference equals $K_iL$, where
$L$ uses the displayed $d$. Repeated row numbers in a line
use the same trace with different weights.
\[
\begin{array}{r|rr|r|r}
 i&\Delta&d&B_{2,\Delta}&K_i\\\hline
 12&5&-4&4/5&-256\\
 14&12&-3&4&-960\\
 15&13&-4&4&-11520\\
 16&5&-20&4/5&-46080\\
 17&37&-4&20&-2822400\\
 19,30&8&-3&2&-180,-135/2\\
 20&5&-8&4/5&-288\\
 21&24&-3&12&-2940\\
 22&8&-11&2&-21780\\
 23&29&-8&12&-4704480\\
 25&17&-3&8&-1080\\
 26&5&-15&4/5&-180\\
 27&41&-3&32&-34560\\
 28&21&-7&8&-7560\\
 29&89&-3&104&-1755000\\
 31,35&12&-4&4&-270,-64\\
 33&8&-4&2&-16\\
 34&8&-8&2&-64\\
 36&28&-4&16&-1024\\
 41&5&-3&4/5&-27
\end{array}
\]
Here are details for checking the table without a list of CM
periods. Put $D=\Delta d$. Enumerate primitive forms $[a,b',c]$
with $1\le a\le\sqrt{|D|/3}$, $|b'|\le a$,
$c=(b'^2-D)/(4a)\in\Z$, $c\ge a$, retaining $b'\ge0$ in a tie
$|b'|=a$ or $a=c$. In each line there are two forms. The
principal form has character $+1$, the other $-1$ by testing
$\chi_\Delta$ on the first represented value coprime to $2D$.
To check the CM identification, compare the sum and product of
$X,Y$ with the two coefficients (with their respective signs)
of the monic class polynomial. For a fully bounded rounding
rule, at each reduced form set $q=\exp(2\pi i z_Q)$ and use
\[
 j=q^{-1}\left(1+240\sum_{n\ge1}\sigma_3(n)q^n\right)^3
       \exp\left(24\sum_{n\ge1}\frac{\sigma_1(n)}n q^n\right).
\]
Since $|q|<1/200$ and $|q|^{-1}<10^{23}$, retaining $n\le60$
in both sums costs less than $10^{-120}$ in each parenthesis
or exponent by $\sigma_k(n)\le n^{k+1}$. Thus sum and product
are obtained by rounding to the nearest integer (their
integrality follows from complex multiplication). In detail,
the two rounded integers are $X+Y,XY$ respectively, computed
exactly on the right by replacing $T^2$ with $1-4c_N/M$.
The principal value has larger absolute value and is $Y$.
Consequently the difference is $2w_i\mathcal T_1^\sigma$.
Using $B_{2,\Delta}=\Delta^{-1}\sum_{a=1}^{\Delta}
\chi_\Delta(a)a^2$ gives
\[
 K_i=-30 w_i|d|B_{2,\Delta}/\sqrt{\Delta}.
\]
For instance in row 19, $w_i=2\sqrt2$ and $K_i=-180$.
For row 32 use the same check with $D=-60$, $(\Delta,d)=(5,-3)$
and $m=2$. The coefficient of $Z$ in the local generating
function is $1+8+2+2=13$. Hence the trace is $13/2$ times
the trace for row 41, and the edge has the additional weight
ratio $w_{32}/w_{41}=5$.

The three remaining primitive inputs have $\Delta=1$ and
$d=-3,-4,-7$. The single classes and the respective unit
orders $6,4,2$ give
\[
 P(0)=-45L_{-3},\quad P(1728)=-40L_{-4},\quad
 P(-3375)=-35L_{-7},
\]
where the subscript denotes the character discriminant.
They account for rows $24,37$, $18,42$, and $13$, respectively.
Indeed the pullback calculation of Proposition~\ref{p:recover14}
before subtracting the source gives
$\sum_{|H|=\ell}P(j(E/H))=(\ell^2+\ell^{-1})P(j(E))$
for $\ell=2,3$. To see this, pull back the absolute column by
each quotient, sum the equations and use the Eisenstein
identity there. The difference from the indicated multiple of
the source column is horizontal, hence zero, and the graph
functional commutes with isogeny under determinant normalization.
Solving $J_\ell(t)=X$ and evaluating $J_\ell(c_\ell^2/t)$,
including multiplicity, gives
\[
\begin{array}{rr|l}
 X&\ell&\text{quotients}\\\hline
 0&2&54000,\ 54000,\ 54000\\
 0&3&0,\ -12288000,\ -12288000,\ -12288000\\
 1728&2&1728,\ 287496,\ 287496\\
 -3375&2&-3375,\ -3375,\ 16581375
\end{array}
\]
Subtracting the self terms and dividing by the other multiplicity
therefore determines the four target values. These evaluations
are for the weighted differences. To apply them to a truncated
sum one needs the digit and CM row identification of \cite{II17}
as well as the comparison of Section~\ref{s:ram14}.

Use the row numbers in the companion paper \cite{II17}.
The ten admissible pairs requiring $p\mid\Delta$ are
\[
 \begin{gathered}
 (12,5),\ (15,13),\ (17,37),\ (20,5),\ (23,29),\\
 (25,17),\ (27,41),\ (29,89),\ (36,7),\ (41,5).
 \end{gathered}
\]
The level-one negative rows have a different differential.
Neither the integral graph indices nor the sextic normalization
follows from this computation.
In particular the two evaluations of the relative class in
Proposition~\ref{p:disc13}, the normalization of the relative
symbol in Proposition~\ref{p:aux} and the residue
argument of Lemma~\ref{l:anchor13} should be checked independently.
The calculation of the twisted difference only uses the
point comparison and the rational identity. It does not by
itself verify either of them.

\section{Recovering the absolute period from digit edges}\label{s:ram14}
There is an independent way to test both ramified answers without
computing the Eisenstein symbol. We start from an arbitrary CM point
and then specialize to five nonordinary, ramified primes. In this
section the ingredients of the left side are the CM weight and the
digit construction of Section~\ref{s:digits}. No regulator
identity, predicted special value or table of periods is used to
obtain the digit residues.

\subsection{A reconstruction for three auxiliary levels}
Assume $p\ge5$ for this reconstruction. Let $N\in\{2,3,4\}$ and let $C$ run through all cyclic subgroups
of order $N$ of $E$ over characteristic zero. Keep all markings
with their multiplicities. Put
\[
 E_N^\sigma(C)=T_N(C)\,(e_N(C),1,0)
                   B_N(x_N(C),\sigma x_N(C)).
\]
Here $T_N=(t_N-c_N)/(t_N+c_N)$ and $c_N=N^{6/(N-1)}$.
Put $x_N=t_N/(t_N+c_N)^2$, $G_N=-D\log t_N$,
$t_N=(\eta(z)/\eta(Nz))^{24/(N-1)}$,
$e_N=(c_z-D\log G_N)/(T_N G_N)$ in an individual chart.
Use $L_N=\theta^3-4c_N x(\theta+1/2)(\theta+1/N)(\theta+1-1/N)$
with the last two parameters replaced by $1/4,3/4$ at level
two and by $1/2,1/2$ at level four.
In a singular chart take the continued projection
$\mathfrak m B_N^0$ in the common regular frame. If the long
argument is ramified and $x_N$ and $1-4c_Nx_N$ are units,
evaluate the extended matrix by simultaneous Taylor transport
from the unramified centres, as in Section~\ref{s:digits}.

\begin{proposition}\label{p:recover14}
For every such $N$ one has
\[
 \mathcal P_p^\sigma(j(E))
       =-\frac{N}{(N-1)p^3}\sum_C E_N^\sigma(C).
\]
In particular the three expressions on the right agree before
summing over any genus.
\end{proposition}
\begin{proof}
We compute the trace of the forcing before integrating. Let
$f_N=T_NG_N^2$. At levels two and three,
Lemmas~\ref{l:frame16} and~\ref{l:level17} give
\[
 D^3(y/G_N)=f_N L_Ny,\qquad
 f_N=(N^2 E_4(Nz)-E_4(z))/(N^2-1).
\]
At four the divisor of the differential $-d\log t_4$ on the
Hauptmodul line has poles only at the zero and pole of $t_4$.
In the cusp frame $G_4$ has a simple zero at $t_4=-16$.
Thus $W/G_4^2$ in Lemma~\ref{l:frame16} has at most a double
pole there and zeros at the two remaining cusps. Its multiple
of $x_4$ is $-16$ by $G_4=1+8q+24q^2+O(q^3)$. Substitution
in the four coefficient formulas of that lemma proves the first
identity. The second follows since $T_4G_4^2$ is holomorphic
and agrees with the proposed right side through $1-16q-144q^2$.
The valence bound is two since the index is six.

Pass to a fine full level on which all cyclic kernels are marked.
Represent each by a change of basis of determinant one on the
source. In the common frame the corresponding forcing is the
weight-four translate of $f_N$. The source term in the numerator
therefore contributes one copy of $E_4$ per kernel. The first
term in that numerator is the weight-four pullback of $E_4$
by the quotient isogeny, with determinant normalization, since
the map $z\mapsto Nz$ has factor $N^2$. For a prime $\ell$,
the sum over these pullbacks is
\[
 \ell^2 E_4(\ell z)+\ell^{-2}\sum_{j=0}^{\ell-1}E_4((z+j)/\ell)
    =(\ell^2+\ell^{-1}) E_4(z).
\]
This follows on using
$\sigma_3(\ell n)=(1+\ell^3)\sigma_3(n)-\ell^3\sigma_3(n/\ell)$,
with zero for nonintegral arguments.
For $N=4$ two successive degree-two quotients
give nine paths. Three backtracks give the original curve and
the other six correspond to the six cyclic kernels, each with its
unique subgroup of order two. The multiplier is
$(4+1/2)^2-3=69/4$. Subtract the number of kernels, respectively
$3,4,6$, and divide by $N^2-1$. The results are
\[
       (9/2-3)/3=1/2,\quad (28/3-4)/8=2/3,\quad
                          (69/4-6)/15=3/4.
\]
Thus the sum of translated forcings is $(N-1)E_4/N$.
We verify that this determines the columns themselves. For
$N=4$, use $(2n)!^3/(n!)^6$ in Lemma~\ref{l:digits16}.
The six numerator blocks of length $p$ on removing multiples
of $p$ each give $(2Y)^{p-1}-1=Y^{p-1}-1$ modulo $p$.
The proof of the digit bound and division therefore applies
with $4c_N=64$. For $N=3$ the same verification with five
blocks is given in Section~\ref{s:binary17}. The argument of
Lemma~\ref{l:anchor13} applies to each translate: the cusp
with nonzero residue can be chosen separately for each one by
transporting its infinity cusp under the change of basis.
Hence every homogeneous block equals the geometric one. Summing
the inhomogeneous equations now gives $(N-1)/N$ times
\eqref{e:inh13}. The difference of solutions is horizontal
and vanishes by the no-invariants argument of that lemma.
Transport on both factors continues the identity to ramified
arguments by Proposition~\ref{p:disc13}. Finally $D+c_z$
applied to $y(x_N)/G_N$ gives $T_N(\theta y+e_Ny)$.
This is marking invariant by the graph functional
\eqref{e:row13}. Substituting the definition of
$\mathcal P_p^\sigma$ proves the result.
\end{proof}

\subsection{A genuinely ramified computation}
Use the following five CM rows from \cite[Sections 3--4]{II17}.
The input $e_1=A/b$ is the level-one CM row. These algebraic
identifications are independent of the regulator computation.
The level-one CM technique uses the change of frame of Z.-H.~Sun
\cite{Sun14}. No level-one digit division at the singular prime
is made.
\[
\begin{array}{c|r|r|r|r}
 p& n,\ j=-n^3&A&b& k,\ pk^2=n^3+1728\\\hline
 7&15&8&63&27\\
 19&96&25&342&216\\
 43&960&263&5418&4536\\
 67&5280&10177&261702&46872\\
 163&640320&13591409&545140134&40133016
\end{array}
\]
Here $d=-p$, $\Delta=m=1$, the order has class number one
and two units. The freedom in the Frobenius lift is visible at
each entry. In particular $v_p(b)=1$, so ignoring the lattice
in the CM row would change the count of valid digits.

\begin{proposition}[Finite check of the ramified formula]\label{p:check14}
Let $S_\epsilon$ be the sum of the four level-three digit projections
in Proposition~\ref{p:recover14}, for a lift with
$\epsilon=\sigma(\sqrt{-p})/\sqrt{-p}$. For each of the ten entries
obtained from the table and the two signs, the following congruence
holds by direct computation.
\[
  \frac{p S_\epsilon}{p^3}
    \equiv\frac{10}3(p^2-\epsilon)L_p(2,\chi_{-p}\omega^{-1})
                    \pmod {p^{24}} .
\]
This is the test of \eqref{e:allsig} in integral coordinates,
since $\mathcal T_1^\sigma=\mathcal P_p^\sigma/2$.
\end{proposition}
\begin{proof}
The program \texttt{ramtrace14.py} uses integer arithmetic.
We describe the root choices, projections, truncations and independent
right side. This also gives a way to repeat the test at greater
precision.

\emph{Step 1. Four markings in a single field.}
Put $v^2=3$, $u^2=-p$ and write the integral ring in the basis
$1,v,u,vu$. The first step is unramified quadratic since
$p\equiv7\bmod12$, and the second is Eisenstein. The two lifts in
this field send $(v,u)$ to $(-v,\epsilon u)$. With $t=t_3$ use
\[
 j=\frac{(t+27)(t+243)^3}{t^3},\quad
 j-1728=\frac{(t^2-486t-19683)^2}{t^3},\quad f=\frac{t}{(t+27)^2}.
\]
The first formula is the level-three parametrization of \cite[Table 4]{Mai16}. The second follows by expansion.
Solve $t^2-486t-19683=kuW$, $W^2=t^3$. Start at
$t=243+162v$ modulo the maximal ideal, finding $W$ by enumeration
in the residue field. The two diagonal derivatives $2t-486,2W$
are units and the upper right derivative is zero modulo the
maximal ideal. Hensel iteration doubles the order in that ideal.
All four conjugates of $t$ solve the quartic and are distinct, as
checked in the computation. They give all the markings.
The values $t=0,-27,-243,27$ are excluded by substitution modulo
each prime in the table, so $f$ and $1-108f$ are units.

\emph{Step 2. The row.}
With $\ell_1=-D\log j$ and $G_3=-D\log t$, differentiation gives
\[
 \frac{\ell_1}{G_3}
   =\frac{t^2-486t-19683}{(t+27)(t+243)},\qquad
 \frac{G_3^2}{G_1^2}=\frac{t+27}{t+243}.
\]
Indeed $\ell_1^2/G_1^2=1-1728/j$. Subtract logarithmic
derivatives of $G_3$ and $G_1$ in the definition of the weight.
It follows that
\[
 pT_3e_3=
 \frac{(A/(b/p))(t^2-486t-19683)+108pt}{(t+27)(t+243)},
 \qquad pT_3=p\,\frac{t-27}{t+27}.
\]
Thus the two coefficients used with the first two entries of
the fourth column are integral. The sum over the four roots is
the field trace of a single value, since the Galois group commutes
with each of the two chosen lifts.

\emph{Step 3. Division and transport.}
Choose $x\in\Z_p[v]$ by reducing the first two coordinates of
$f$ modulo $p$ and lifting the coefficients as integers. Put
$y=x^\sigma$. The closeness of $x^p$ to $y$ permits digit
division at $(x,y)$. For $h=24$ set $H=h+3$, $D_*=2H$, $J_*=3H$.
For $i=0,1,2$ sample the digit polynomial input at
$r=0,\ldots,D_*$ by the literal sum
\[
   \frac{\sum_{k=pr}^{pr+p-1} k^i g_k x^k}{g_r y^r},
           \qquad g_k=\frac{(2k)!(3k)!}{(k!)^5}.
\]
First remove the exact integer $p$-part of $g_r$ from the
numerators. The code checks divisibility. Then use Newton
differences and convert to ordinary powers. Terms of degree
above $D_*$ have valuation greater than $H$ by the degree estimate above, which is at least half the degree. Reduction
modulo the monic product $\prod_{r=0}^{D_*}(X-r)$ cannot lower
that bound. Descending division by
\[
 X^3Q(X)-108y(X+1/2)(X+1/3)(X+2/3)Q(X+1)
\]
uses the unit pivot $1-108y$. Store the three remainder
coefficients and $Q(0)$ in each row, and append $(0,0,0,p^3)$.

Call the resulting matrix $F_*$. For the extended companion
system write $\Theta(z,x)$ for transport from $x$ to $z$.
The matrix at the ramified arguments is
$\Theta(f,x)F_*\Theta(\sigma f,y)^{-1}$.
Compute $\Theta$ from $z(1-108z)\,dY/dz=A(z)Y$, with the
components of $A(z)Y$ equal to
\[
 ( (1-108z)Y_1,\ (1-108z)Y_2,\
    z(12Y_0+78Y_1+162Y_2)+Y_3,\ 0)^{\mathsf t}.
\]
The source $x(1-108x)$ is a unit, so repeated differentiation
gives integral derivatives at the centre. With displacement of
valuation at least $1/2$, order $j$ has valuation at least
$j/2-v_p(j!)\ge j/3$. Truncate at $J_*$. Each transport is the
identity modulo the maximal ideal, so inversion introduces no
loss. Working throughout modulo $p^{H+v_p(J_* !)}$ absorbs
all factorial divisions in the two separate calculations. We
compute $pS_\epsilon$ modulo $p^H$ and only then divide by $p^3$.

\emph{Step 4. Independent special value.}
Use the displaced roots $-\zeta_p^a$ in Theorem~\ref{t:cyclo}.
At precision $p^h$ the denominator of their measure is $2$.
The character sum converts the numerator into
$(-1)^i\chi_{-p}(i)\sqrt{-p}$ for every unit residue $i$.
Dividing by the auxiliary factor $\chi_{-p}(2)/2-1$ gives
\[
 L\equiv
 \frac{\sum_{1\le i<p^h,\ p\nmid i}(-1)^{i+1}\chi_{-p}(i)i^{-2}}
 {2-\chi_{-p}(2)}\pmod {p^h}.
\]
For this precision assertion the character sum is taken on each
residue class before approximation. Its measure divided by the
Gauss sum is integral at every positive depth. Put $i=a+pj$,
$1\le a<p$, $0\le j<N=p^{h-1}$. Expand $(a+pj)^{-2}$ through
degree $h-1$ in $pj$. The alternating power sums
$U_k=\sum_{j<N}(-1)^j j^k$ satisfy $U_0=1$ and
$2U_k=N^k-\sum_{r<k}\binom kr U_r$ for $k>0$, by shifting the
index once. These are the only special value inputs. The resulting
ten comparisons are recorded in \texttt{ramtrace14.log}. For
example at seven the left sides for $+1,-1$ reduce to
$8319,2363$ modulo $7^5$, respectively, with $L=2468\bmod 7^5$.
\end{proof}
This checks both signs using the columns themselves. It does not
establish the motivic identification by finite computation.

\subsection{A direct check at the prime three}
\label{s:test16}
To test the extension to $p=3$, take $\Delta=m=1$, $d=-11$.
The class number is one, $w=2$, and $\chi_d(3)=1$.
Use $j=-32768$ and the algebraic level-one weight $e_1=15/154$
from the second level-one row of \cite{II17}. This is a check conditional only on these
CM data, independent of the proof. Let $q_*=3^{10}$.

\begin{example}\label{ex:three16}
For the three level-two arguments the exact residue calculation
gives
\[
  -2\mathcal T_1^\sigma\equiv7719\pmod{q_*},\qquad
  L_3(2,\chi_{-11}\omega^{-1})\equiv15171\pmod{q_*}.
\]
Thus $-2\mathcal T_1^\sigma\equiv55L_3(2,\chi_{-11}\omega^{-1})$
to the indicated precision, as predicted by \eqref{e:40}.
\end{example}

\begin{proof}[Verification]
Write $t=t_2$. The three roots of
$P(t)=(t+256)^3+32768t^2$ correspond to the three markings
since $j=(t+256)^3/t^2$ \cite[Table 4]{Mai16}.
Modulo three this polynomial is $t^3-t^2+1$ and has no
root, so the quotient by $P$ is the unramified cubic ring
over $\Z_3$. Each argument $x=t/(t+64)^2$ has unit $x,R(x)$.
Lift the root reducing to $t^3$ by Newton's formula
$s\leftarrow s-P(s)/P'(s)$ to get $\sigma t$. The three roots
are obtained by iteration of $\sigma$.

The projected column at a level-two point has row
$(T_2 e_2,T_2,0)$. Indeed it is $(D+c_z)(y/G_2)$ on raw jets.
Here $e_i=(c_z-D\log G_i)/(D\log x_i)$ and
$G_1^2=E_4$, $x_1=1/j$. Since
$j-1728=(t-512)^2(t+64)/t^2$, the level-one identity
$(D\log j)^2/G_1^2=1-1728/j$ gives
\[
 \frac{D\log x_1}{G_2}=\frac{t-512}{t+256},\qquad
 \frac{G_2^2}{G_1^2}=\frac{t+64}{t+256},\qquad
 T_2e_2=\frac{(t-512)15/154+96t/(t+64)}{t+256}.
\]
The last equality follows by logarithmically differentiating
the middle identity. Denote the projected value by $E(t)$.
For $h(z)=az+b$ the projection at $z$ of $B^0_{2,h}$ equals
the same raw projection at $hz$, since $c_{hz}=c_z/a$.
The Fricke transformation $w:z\mapsto-1/(2z)$ sends $t$ to
$4096/t$, preserves $x$, and negates $T_2$. It preserves $e_2$:
in a real determinant-one matrix with bottom row $(c,d)$,
both $c_z$ and $D\log G_2$ acquire the same additive term
$c(cz+d)/(\pi i)$ besides weight two, and $D\log x$ has
weight two. This follows by differentiating the weight-two
transformation of $G_2$ with its constant Fricke sign.
Thus $E$ changes sign under $w$. Applying $w$ to the two
half-arguments gives $-1/z,-1/(z+1)$. Together with $z$
these index the three cyclic subgroups, by their distinct
bottom rows modulo two. It follows directly from the definition
of $U$ that $-2\mathcal T_1^\sigma=2\sum_t E(t)/27$.

Here are finite instructions for the two integers in the display.
Take $H_*=13$, $b=26$, and work modulo $3^{H_*+v_3(b!)}$.
For $0\le n\le b$ tabulate
\[
   y_n=\frac{\sum_{j=3n}^{3n+2}a_j x^j(T_2e_2+jT_2)}
                  {a_n(\sigma x)^n}.
\]
Cancel the power of three in $a_n$ on the integer factorials
before reduction. This is possible by the digit identity in
Lemma~\ref{l:digits16}, or by
$a_{3n}/a_n$ a unit and the two subsequent denominator factors
prime to three. Form $\sum_{k=0}^b(\Delta_+^k y)_0\binom Xk$,
retaining $H_*$ digits after factorial division. This polynomial
is the remainder modulo $\prod_{i=0}^b(X-i)$ of the restricted
input. Indeed the monic remainder is bounded in coefficient norm
and agrees at all $b+1$ points. By Lemma~\ref{l:digits16} every
term of degree above $b$ vanishes at this precision. Starting
with $k=b$ and descending to three, subtract $K_{\sigma x}$
of $X^{k-3}$ times the current leading coefficient divided by
$R(\sigma x)$. At $k=3$ this multiplier is $E(t)$. Adding
and doubling gives $208413\bmod 3^{13}$, divisible by $27$.
Independently the measure of Section~\ref{s:cyclo} gives
\[
 L\equiv-\frac1{11}
  \sum_{\substack{1\le i<q_*\\3\nmid i}} i^{-2}
       \sum_{j=1}^{10}j\chi_{-11}(i+q_*j)
   \equiv15171\pmod{q_*}.
\]
Indeed the denominator at an eleventh root raised to $q_*$
is evaluated by differentiating the geometric sum as in
Section~\ref{s:cyclo}, and the Gauss sum is a unit.
Division of the first residue by $27$ and reduction of
$55\cdot15171$ give the same integer $7719$.
As a check of the composition formula, repeat the direct
calculation with lengths $3^a$ for $a=2,3$. Use target
$\sigma^a x$, $H_*=10+a+2$, $b=2H_*$, and in $y_n$ sum
from $3^an$ through $3^a(n+1)-1$. For the tail
bound use the composition identity on series.
The single-step operator preserves coefficient growth
$v([X^n]P)\ge n/2$ since $P(3X+j)$ has that bound and
the digit factors do too. Start with the integral linear row.
Also $v_3(a_{3^a n+j})\ge v_3(a_n)$ by the base-three carry
count in adding four equal integers. The carries from the low
digits only increase the upper ones. Thus the same precision
argument applies. Divide the doubled sum by $3^{a+2}$
to obtain $-2\cdot 3^{2a-2}\mathcal T_1^{[a],\sigma^a}$.
The residues modulo $59049$ are respectively $18141,52890$,
equal to $55L\sum_{j=0}^{a-1}9^j$ at this precision.
\end{proof}

\subsection{An independent check by direct division}
\label{s:review17}
We give a second calculation using only
the CM row data and the level-three quotient reconstruction.
They avoid transporting the fourth column from an unramified
centre. In each of the ten ramified tests of
Proposition~\ref{p:check14} the arguments satisfy
$v_p(f^p/g-1)\ge1/2$. Indeed their residues agree and the
ramification index is two. They and $1-108g$ are units.
For $p\ge7$ the coefficient valuation in degree $j$ of
$(f^p/g)^X$ is at least $j/2-v_p(j!)\ge j/3$.
The quotient $a_{pn}/a_n$ for level three has the difference
bound of Section~\ref{s:binary17}, and the short rational
products in $pX$ have valuation at least $j$ in degree $j$.
The product therefore retains the $j/3$ bound.
On the target ball centred at $f^p$ of radius $p^{-1/2}$
this direct division is the continued digit, by equality on
the smaller ball of radius $p^{-1}$ and the identity principle.

Take $h=24$, $H=h+3$, $D_*=3H$. Use the samples of Step 3 of
Proposition~\ref{p:check14} with $x=f$ and $y=g=\sigma f$.
Reduce the interpolation polynomial by the same unit pivot.
The monic node polynomial and the preceding coefficient bound
justify truncation at $D_*$. Working with $H+2D_*+8$ digits
suffices for the initial factorial cancellation and the Newton
divisions. Indeed $v_p(a_r)\le 5r/(p-1)$ for $r\le D_*$
by the factorial formula, and $v_p(D_*!)\le D_* /(p-1)$.
The two losses together are at most $D_*$ for $p\ge7$.
The repeated computation gives the same ten congruences modulo
$p^{24}$ as in Proposition~\ref{p:check14}.

Four ordinary checks take $(d,p)=(-7,67),(-19,43),(-43,97),
(-67,151)$, again with $\Delta=m=1$. The data $(n,A,b)$
in the table of Section~\ref{s:ram14} are indexed for this
purpose by $|d|$. The four roots of the displayed quartic
are distinct modulo $p$ in each case, by testing
$0,\ldots,p-1$, and the two row denominators are units.
Lift each root by Newton iteration in $\Z_p$ and use $g=f$,
$h=16$, $H=h+3$, $D_*=2H$. With $M=p^h$, put
\[
 W(i)=-|d|^{-1}\sum_{j=1}^{|d|-1} j\chi_d(i+Mj).
\]
The independent right side is
$L\equiv\sum_{1\le i<M,\ p\nmid i}i^{-2}W(i)\pmod M$.
This follows by expanding $(1-Z)^{-1}$ at the nontrivial
$|d|$th roots as in Section~\ref{s:cyclo}. The measure on
each class divided by the Gauss sum is integral.
For a short computation put $i=a+pb$ and $b=r+|d|t$.
Expand $(a+pb)^{-2}$ through degree $h-1$ in $pb$. The
weight is fixed on each such progression and the power sums
$U_j=\sum_{t=0}^{n-1}t^j$ are obtained from
$(j+1)U_j=n^{j+1}-\sum_{k<j}\binom{j+1}k U_k$ by exact
integer division. Direct division of the four digit columns
at each prime gives
\[
              S/p^3\equiv(10/3)|d| L\pmod{p^{16}}.
\]
For clarity the input weight is $A/b$ in characteristic zero,
so the expression for the first entry in Step~2 there is
used without multiplying the row by $p$.

For a separate check of the conductor recurrence take
$\ell=2,3,5,7$ on positive fundamental discriminants through
$54$ including one and negative fundamental discriminants down
to $-55$. For each local conductor exponent zero through three,
take $n=\ell^j$ for $1\le j\le4$. Enumerate the residues $B$
of Lemma~\ref{l:roots14}, form $[n,B,C]$, and evaluate the
character on a represented unit using vectors $(1,t)$ or
$(t,1)$ in increasing order $1\le t<1000$. A unit prime to
$2D$ was found in every retained case. The $19\,456$ signed
counts, including $1\,120$ with both local character values
zero, agreed. These tests verify the stated finite arithmetic.
They do not establish a comparison of realizations.

\section{The level-three digit at two and at odd primes away from three}
\label{s:binary17}
The obstruction to repeating the level-two argument at two is
twofold. A marking of order four need not have good reduction.
Moreover, at $v_2(\lambda_*-1)=1$ the scalar sequence
$\lambda_*^n$ need not be interpolated by a restricted series on
the closed unit disc. For example $(-1)^n$ would require an
analytic function equal to one at all $2^j$ and equal to minus
one at $1$. We change the marking and interpolate only the four
entries retained by division. We give two separate estimates for
the factorial quotient and the target displacement.

\subsection{An integral antidifference}
Write $v=v_2$ with $v(2)=1$. Use
\[
 a_n=\frac{(2n)!(3n)!}{(n!)^5},\qquad
 B(X)=108(X+1/2)(X+1/3)(X+2/3)
       =108X^3+162X^2+78X+12 .
\]
Then $(n+1)^3a_{n+1}=B(n)a_n$.

\begin{lemma}[Interpolation of the quotient]\label{l:psi17}
There is a restricted series $\Psi$ on the closed unit disc with
$\Psi(n)=a_{2n}/a_n$ for $n\ge0$ and
\[
                   v([X^k]\Psi)\ge k/3 .
\]
\end{lemma}
\begin{proof}
Write $Y=X(X+1)$. Cancelling the even factors of the factorials
shows that $u(n)=a_{2n}/a_n$ satisfies $u(0)=1$ and
\[
 \begin{aligned}
 \frac{u(n+1)}{u(n)}&
 =\frac{(4n+1)(4n+3)(6n+1)(6n+3)(6n+5)}{(2n+1)^5}
 =D(n),\\
 D(X)&=45\frac{(1+16Y/3)(1+36Y/5)}{(1+4Y)^2}.
 \end{aligned}
\]
In $\log D=\sum b_jY^j$ one has $v(b_0)=2$ and
$v(b_j)\ge2j-v(j)\ge j+1$ for $j\ge1$. The logarithm
converges in the coefficient norm.

Each $Y^j$ has an integral antidifference $S_j(X)$ with
$S_j(0)=0$ and degree $2j+1$. In fact put
\[
 P_i(Y)=\prod_{r=0}^{i-1}(Y-r(r+1)),\qquad
 Q_i(X)=\frac{X\prod_{r=1}^i(X^2-r^2)}{2i+1}.
\]
The monic $P_i$ give an integral triangular basis. Factoring
the $2i$ common consecutive factors of the two numerators gives
$Q_i(X+1)-Q_i(X)=P_i(Y)$, including $i=0$. The denominators
are odd. Replacing each $P_i$ in $Y^j$ by $Q_i$ proves the claim.

The series $A=\sum b_jS_j$ is restricted, vanishes at zero
and has coefficient in degree $k$ of valuation at least
$\max(2,(k+1)/2)$, since $2j+1\ge k$ for a contributing term.
Thus the exponential $\Psi=\exp A$ converges in coefficient
norm. In degree $k>0$ its term $A^m/m!$ has valuation at least
$\max(m,(k-m)/2)\ge k/3$ by $v(m!)\le m$. The identity
$A(X+1)-A(X)=\log D(X)$ now gives the required recurrence
because logarithm and exponential are inverse on $1+4\Z_2$
and $4\Z_2$, respectively. The value at zero completes the proof.
\end{proof}

\subsection{Projection of a binomial series before taking its limit}
For a restricted series $P$ write $P=P_{<3}+X^3 LP$,
where $P_{<3}$ is its quadratic truncation. Define
\[
 K_gQ=X^3Q(X)-gB(X)Q(X+1),\qquad
 T_gP=gB(X)(LP)(X+1).
\]
When $v(g)>-1$ the operator $T_g$ contracts the coefficient norm
by a factor at most $2^{-1-v(g)}$. Iterating $P=P_{<3}+K_g LP+T_gP$
therefore gives a continuous division. Write
$[P]_g=(F_0,F_1,F_2,Q(0))$ if $P=\sum_{j<3}F_jX^j+K_gQ$.
For uniqueness, $L(K_g Q)-Q$ has norm at most
$2^{-1-v(g)}\|Q\|$. Hence $K_g Q$ cannot have degree below
three for $Q\ne0$. In particular $[P]_g$ is the sum, over
$r\ge0$, of the first four coefficients of $T_g^rP$.

\begin{lemma}[Projected displacement]\label{l:binom17}
Put $(X)_{\underline k}=\prod_{j=0}^{k-1}(X-j)$. Let $P$ have
integral restricted coefficients. For $v(g)\ge-1/4$ the row
\[
             [(X)_{\underline k}P]_g
\]
has minimum valuation at least
$\max(0,(\lfloor k/2\rfloor-3)/4)$. For $v(g)\ge0$ replace
the denominator four by three. In particular
\[
 \mathcal D_g(P,\lambda_*)=
 \sum_{k\ge0}\frac{(\lambda_*-1)^k}{k!}
                           [(X)_{\underline k}P]_g
\]
converges locally uniformly for $v(\lambda_*-1)>7/8$ when
$v(g)\ge-1/4$. At $v(g)\ge0$, $v(\lambda_*-1)\ge1$ the terms
with $k>6H+8$ vanish modulo $2^H$.
\end{lemma}
\begin{proof}
Let $I=(2,X(X-1))$ in the ring of integral restricted series
over the coefficient field. Translation by one preserves this
ideal because $(X+1)X-X(X-1)=2X$. Two consecutive factors of
the falling factorial have product in $I$ by reduction modulo
two, so the input lies in $I^b$ for $b=\lfloor k/2\rfloor$.
The operator $L$ sends $I^c$ into $I^{\max(0,c-3)}$.
Indeed on a summand $2^{c-i}X^i(X-1)^i V$ with integral $V$
and $i\ge3$ division by $X^3$ leaves at least $i-3$ factors
$X(X-1)$. For $i<3$ the scalar $2^{c-i}$ suffices. The first
four coefficients on $I^c$ have valuation at least
$\max(0,c-3)$ by the same expansion.

Since $B/2$ is integral, $T_g^r$ of the input belongs to
$(2g)^r I^{\max(0,b-3r)}$. Its first four coefficients have
valuation at least
\[
               r(1+v(g))+\max(0,b-3r-3).
\]
For $g=0$ take only $r=0$. Otherwise minimizing over real
$r\ge0$ with lower bounds $3/4$ and $1$ on $1+v(g)$ gives
the asserted estimates. Since $v(k!)\le k$, the slope of the
lower bound after multiplication by $(\lambda_*-1)^k/k!$
is positive for $v(\lambda_*-1)>7/8$ in the first case.
The second bound is at least $H$ when $k>6H+8$ and
$v(\lambda_*-1)\ge1$. The same proof in the supremum norm
applies on charts with uniform bounds, by factoring out the
coefficient norm of $P$ if needed.
\end{proof}

\subsection{A genuine binary digit}
For an integer $a\ge1$ put $q_0=2^a$. Define
\[
 \Psi_a(X)=\prod_{i=0}^{a-1}\Psi(2^iX),\qquad
 A_j(Y)=\prod_{i=0}^{j-1}\frac{B(Y+i)}{(Y+i+1)^3}.
\]
At unit arguments $f,g$ with $v(f^{q_0}/g-1)\ge1$ form the
three rows, $0\le i<3$,
\[
 \mathcal D_g\left(
   \Psi_a(X)\sum_{j<q_0,\ j\ge0}(q_0X+j)^i A_j(q_0X)f^j,
   \ f^{q_0}/g\right)
\]
and append the row $(0,0,0,q_0^3)$. All the arguments of
$\mathcal D_g$ are restricted series since
$v(q_0/l)>0$ for $1\le l<q_0$, so each denominator
$q_0X+l$ can be inverted by a geometric series. The norm
may depend on $a$. The construction makes sense also on a
sufficiently small strict enlargement with $v(g)>-1/4$ and
$v(f^{q_0}/g-1)>7/8$.

\begin{proposition}[Horizontal matrices and composition]\label{p:bin17}
These matrices satisfy the two-variable horizontal equation of
Lemma~\ref{l:digits16} for the extended operator
$\theta^3-xB(\theta)$. A digit of length $2^a$ is the
product of $a$ binary digits along any chain of unit arguments
with successive ratios $f_i^2/f_{i+1}$ in $1+2\mathcal O$.
\end{proposition}
\begin{proof}
First assume all the ratio differences from one have valuation
strictly greater than one. Then
$\sum_k (X)_{\underline k}(\lambda_*-1)^k/k!$ converges in
the coefficient norm, so $\mathcal D_g$ is ordinary division
after multiplication by this series. At integers the series
is the binomial expansion of $\lambda_*^X$ and hence equals
$\exp(X\log\lambda_*)$ by the accumulation at zero. The proof
of Lemma~\ref{l:digits16} now applies with $(256H,p)$
replaced by $(B,q_0)$. The only identities needed there are
the factorial recurrence, the integer values
$\Psi_a(n)=a_{q_0 n}/a_n$ and the pivot $1-108g$, a unit.
Likewise the two sums in Proposition~\ref{p:power16} telescope
with this recurrence and give the bottom factor $q_0^3$
and the claimed composition.

For fixed unit $f$ use $\lambda_*-1$ as a free variable with
$g=f^{q_0}/\lambda_*$. The projected series and the coefficient
of each differential in the horizontal equation are analytic
on a disc strictly larger than $v(\lambda_*-1)\ge1$ by
Lemma~\ref{l:binom17}. Derivatives exist on a slightly smaller
enlargement by termwise differentiation. The equation holds on
the open subdisc just used, so it holds throughout. For a chain
take the successive ratio differences as independent variables.
Each argument is recursively determined by these and the first
argument. The final ratio is a product of powers of the successive
ratios and has the same lower bound on its distance valuation
from one. The identity principle in one variable at a time gives
the composition on the full product. Thus no interpolation of
$\lambda_*^n$ on the boundary of the exponential domain has
been assumed.
\end{proof}

\subsection{Three-isogenies on a good modular curve}
Use the notation of Theorem~\ref{t:binary17} and let $p\ne3$.
At $p\ge5$ use the same digit prescription with $q_0=p^a$ and
$\Psi(n)=a_{pn}/a_n$, replacing $\mathcal D_g(P,\lambda_*)$
by $[P\lambda_*^X]_g$. The proof of Lemma~\ref{l:digits16}
applies. In fact the ratio of successive factorial quotients is
$D_0(pn)$ with
\[
 D_0(Y)=
 \frac{\prod_{j\le2p,\ p\nmid j}(2Y+j)
       \prod_{j\le3p,\ p\nmid j}(3Y+j)}
      {\prod_{1\le j<p}(Y+j)^5}
\]
where all indices are positive. Modulo $p$ the five blocks each
give $Y^{p-1}-1$. Thus the same difference recursion gives the
coefficient bound $k(1-1/(p-1))$ in degree $k$. On a chart with
$1-108g$ a unit the pivot and the two telescoping calculations
of Lemma~\ref{l:digits16} and Proposition~\ref{p:power16} apply
with $B$ in place of $256H$.

\begin{lemma}[The level-three forcing]\label{l:level17}
For $x,G_*,T$ in Theorem~\ref{t:binary17} and $L_*=\theta^3-xB(\theta)$,
\[
 D^3(y/G_*)=f_3 L_*y,\qquad
 f_3=T G_*^2=\frac{9E_4(3z)-E_4(z)}8,\qquad
 \frac32\sum_h\varepsilon_h(h')^2 f_3(hz)=E_4(z).
\]
\end{lemma}
\begin{proof}
Use the level-three chart of \cite[Tables 1--2]{Mai16} as in
\cite[Section 3]{II17}. The function $t$ has simple pole and
zero at the two cusps. There is one elliptic point of order three
at $t=-27$. For $u=D\log G_*$ the modular form
$W=u^2-2Du$ has weight four by the calculation in
Lemma~\ref{l:frame16}. The weight-two form $G_*$ vanishes to
order two above the elliptic point, from the local degree of $t$.
The pole of $W$ there has order at most two upstairs, so
$W/G_*^2$ has pole order at most two downstairs. At the two
cusps it vanishes in the respective Tate parameters. These are
all its possible poles and the two required zeros. Therefore
$W/G_*^2$ is a multiple of $x$. Since $G_*=1+12q+O(q^2)$,
\[
 W=-24xG_*^2,\qquad D\log x=T G_*,\qquad
 DT=-(1-T^2)G_*/2,\qquad 1-T^2=108x.
\]
In the four coefficient formulas of Lemma~\ref{l:frame16},
division by $TG_*^2$ now gives
\[
 T^2,\quad-\tfrac32(1-T^2),\quad
 -\tfrac{13}{18}(1-T^2),\quad -\tfrac19(1-T^2).
\]
This gives the operator identity. The pole of $T$ upstairs
has order three, so $TG_*^2$ is holomorphic. Any holomorphic
weight-four form divided by $G_*^2$ has at most a simple pole
downstairs at $-27$ and is regular elsewhere. The first two
coefficients $1-30q$ consequently suffice to identify $f_3$
with the stated Eisenstein combination. Finally the divisor-sum
recursion at three, obtained by summing the powers of $27$ in
$\sigma_3(3n)$, gives
\[
 \sum_{j=0}^2 E_4((z+j)/3)=84E_4(z)-81E_4(3z).
\]
Hence $\sum_j f_3((z+j)/3)/9=
((3-84/9)E_4(z)+9E_4(3z))/8$.
Subtracting from $f_3(z)$ gives $2E_4(z)/3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:binary17}]
\emph{Step 1. Integral diagrams.}
Work on a component of a fine full level $N=3^b$ with $b$
large enough to record the markings and quotient maps, over
the unramified ring containing the pairing values. One may first
choose target level nine and record its pullback through
isogenies of degree three at source level $27$ or higher.
Indeed the preimage of a point killed by nine under such an
isogeny is killed by $27$ by the dual isogeny. The source and
target levels are prime to $p$. Theorems 2.2 and 2.3 of
\cite{CC16} give smooth connected components and the Tate
parameters at the cusps, also in characteristic two. All points
considered are noncuspidal after reduction since $j$ is integral.
The construction of Lemma~\ref{l:top13} uses the prime-to-$p$
fine level and the nonzero constant
$(N^{-2}-1)B_4(0)$. It works at this level as well
\cite[Definition 2.1 and Lemma 2.2]{BK}. The class $\mathcal E$
for the present proof is the class on the chosen source.
The real calculation at each embedding in Proposition~\ref{p:global13}
uses only its normalized form, the graph functional on the
symmetric square and the vanishing of the fixed vectors.
The same rational identity therefore holds on this level.
In particular we need no compatibility assertion comparing
two motivic symbols at different levels.

For each $h$, the forcing
\[
 \xi_h=(h')^2 f_3(hz)\,d\log q\,\omega^2
\]
comes from an absolute class on this source. For $k=h,3h$
multiply on the covering tori by $A$ for $k(z)=(Az+B_0)/D_1$,
where $A,D_1$ are powers of three and $B_0$ integral.
The lattice inclusion has index $AD_1$ and the kernel is
finite \'etale on the integral open. The pullback of the target
class divided by $AD_1$ has coefficient $(k')^2 E_4(kz)$
since $A^2(A/D_1)/(AD_1)=(A/D_1)^2$. Take the normalized
pullback for $3h$ minus that for $h$ and divide by eight.
The division at two is rational. By Lemma~\ref{l:level17} the
signed combination of the $\xi_h$ with factor $3/2$ is $\xi$.

\emph{Step 2. A common intrinsic frame.}
Work on the projected bundle $V$ itself. For
$v=A\omega^2+B_0'\omega\nu+C\nu^2$ define $J_hv$ by taking the
first three $\theta$-jets of $y=h'G_*(hz)C/2$ in $x(hz)$,
differentiating $v$ horizontally. This is algebraic by the pairing
with the algebraic weight-two tensor and its covariant derivatives,
as in \eqref{e:row13}. On the regular open it is an isomorphism:
the three jets successively see $C,-B_0',2A$ with nonzero diagonal
factors from $h'G_*(hz)$ and $D\log x(hz)$. For an inhomogeneous
section with covariant derivative $r\xi_h$ one still has
$DC=-B_0'$ and $DB_0'=-2A$, with $DA=r(h')^2 f_3(hz)$.
Thus $D^3(C/2)=r(h')^2f_3(hz)$ and Lemma~\ref{l:level17}
gives $L_*y=r$. This verifies the change of connection including
the extra coordinate. For any column $B_h$ in this frame,
\[
 \frac{R_{\lambda_m}(J_h^{-1}B_h)}{2\lambda_m}
    =(D+c_z)\big(y/(h'G_*(hz))\big)=E_h
\]
when evaluated on the corresponding jet. Here
$D\log x(hz)=h'T(hz)G_*(hz)$. This proves the asserted sign.

\emph{Step 3. Convergence and normalization.}
Remove finitely many reductions so that the arguments and required
denominators are units on the regular chart. The expansions
$x(hz)=\zeta q^{h'}(1+\cdots)$ and $G_*(hz)=1+\cdots$,
with integral coefficients and $\zeta$ a cube root of unity,
show that the functions in question are generically units.
The derivative of the leading term with respect to the logarithm
of $q^{1/N}$ has coefficient $Nh'\zeta$, a unit. The factor $1/2$
in $J_h$ is a constant allowed over the fraction field.
Take a dagger Frobenius lift on this chart as in
Lemma~\ref{l:anchor13}. The target argument uses the conjugate
marking, so each ratio $f^p/g$ is one modulo $p$.

At two the estimates of Lemma~\ref{l:binom17} persist on a
strict neighbourhood. In fact apply the denominator estimate of
Section~\ref{s:digits} to the finitely many $f,g,f^2/g-1$
so that $v(g)>-1/4$ and $v(f^2/g-1)>7/8$ uniformly, allowing
also a free target displacement in $2\mathcal O$, of norm
at most $1/2$. For each fixed longer digit the finitely many
intermediate ratios and products are handled by further shrinking.
The coefficients of the series to which the projection is applied
are uniformly bounded since the dependence on $f$ is polynomial.
For $p\ge5$ the positive coefficient margin already established
gives the same extension as in Section~\ref{s:digits}.

For length $p$ conjugate the homogeneous block by $J_h$ at the
two ends to obtain $F_h$ on $V$, and put
$u_h=p^{-3}J_h^{-1}B_h$. Proposition~\ref{p:bin17} and the
odd-prime calculation above give
$\nabla u_h=\xi_h-p^{-3}F_h\varphi^*\xi_h$ on the lift.
The projected connection has no horizontal vectors and its
horizontal endomorphisms are scalar by the argument of
Lemma~\ref{l:anchor13}. Indeed the prime-to-$p$ smooth model
supplies the same overconvergent coefficient, and the two
opposite unipotents of level $N$ still give Zariski density.
At the cusp the $\omega^2$ residue of $\xi_h$ is $N(h')^2$.
It is nonzero in characteristic zero and the same coefficient
of an exact covariant derivative has zero residue.
Propositions~\ref{p:pr} and~\ref{p:cal16} therefore identify
each block with geometric Frobenius. The signed column
$(3/2)\sum_h\varepsilon_h u_h$ has forcing $\xi$ and is the
corresponding geometric primitive by the same uniqueness argument.

\emph{Step 4. Continuation before projection.}
Use the intrinsic bundle rather than the raw coordinates at
a branch. Each $\xi_h$ is regular there since it is obtained
by isogeny pullback of the holomorphic differential. The Taylor
basis of the smooth proper bundle and integration of each
$\xi_h$ in that basis give extended fundamental matrices over
the whole open residue disc, by Proposition~\ref{p:disc}.
On an outer annulus each digit conjugated by those matrices is
constant by its two horizontal equations. The Laurent argument
in Section~\ref{s:digits} therefore defines its unique continuation
to the product of discs. In particular this step does not assume
that $t$ is an integral parameter at an elliptic point.

The proof by the product of frames in Lemma~\ref{l:product15}
now applies to the signed column. Its specialization square
uses the same smooth source and fibre. The vanishing of the
degree-two projected invariants gives injectivity of the boundary.
The primitive on the graph agrees on a dagger lift by Step 3,
and then in both variables by the Taylor argument just given.
This yields the analogue of Proposition~\ref{p:disc13} in $V$.
For length $p^a$, Proposition~\ref{p:bin17} at two and the
odd-prime composition above give precisely the telescoping
sum in Theorem~\ref{t:power16}. The intermediate changes of
$J_h$ cancel. Since the homogeneous blocks are the same, one
can take the signed sum before telescoping. Consequently
\[
 -2m\lambda\mathcal T_{m,3}^{[a],\varsigma}
    =(1-p^{-2a}\varsigma)u_0(A_m).
\]
The point evaluation in Proposition~\ref{p:aux} and the
conductor calculation of Theorem~\ref{t:sum13}, Steps 1--2,
give the formula, including its independence of the marking.
The inertia assertion follows by multiplying by an element
reversing $\sqrt d$ when $p\mid d$. This completes the proof
of Theorem~\ref{t:binary17}.
\end{proof}

\subsection{Two explicit binary checks}\label{s:checks17}
\begin{example}[An argument outside the scalar interpolation range]
\label{ex:edge17}
Take $f_0=1,f_1=-1,f_2=1$. At precision $2^{16}$ the fourth
column above the bottom entry of $\mathcal F_2(1,-1)$ is
$(20888,20456,51376)^t$. Multiplication by the next matrix
on the right gives
\[
 \mathcal F_2(1,-1)\mathcal F_2(-1,1)
 \equiv\mathcal F_4(1,1)\equiv
 \begin{pmatrix}
23801&30772&8136&55532\\
47748&25716&23344&16176\\
60668&40472&16016&336\\
0&0&0&64
 \end{pmatrix}\pmod{2^{16}}.
\]
\end{example}
\begin{proof}[Finite verification]
Use $H=16$, $D=3(H+6)$ and $J=6(H+2)+8$.
For $q_0=2,4$ and $i=0,1,2$ form the values
\[
 y_n=\sum_{j=0}^{q_0-1}
          a_{q_0 n+j} (q_0 n+j)^i f^j/a_n,\qquad 0\le n\le D .
\]
These interpolate the first argument of $\mathcal D_g$.
Its coefficients have valuation at least $k/3-3$ in degree $k$.
In fact Lemma~\ref{l:psi17} gives $k/3$ for $\Psi_a$,
the polynomial factors are integral with the indicated degree
gain from $q_0X$, and only $q_0=4,j=3$ incurs a denominator
loss, at $(4X+2)^{-3}$. The latter gives a loss of three and
subsequent gain of one per degree. For integrality of $y_n$,
$a_{2n}/a_n$ is odd and $a_{2n+1}/a_{2n}$ is integral at two
by the recurrence. Apply this twice for length four.

Form the Newton polynomial $\sum_{k=0}^D\Delta_+^k y_0
 (X)_{\underline k}/k!$. It is the remainder on division
by the monic node polynomial of degree $D+1$, so the discarded
tail has no effect modulo $2^H$ in coefficient norm.
Compute the samples after exact cancellation at precision
$2^{H+D}$ for the factorial divisions. For the first digit
multiply by $\sum_{k=0}^J(-2)^k (X)_{\underline k}/k!$.
Every coefficient in this multiplier is integral. The remaining
terms vanish after projection by Lemma~\ref{l:binom17}. In the
other two digits the multiplier is one. In each descending
degree $n+3$ divide the current coefficient by $1-108g$
to get $b_n$, then subtract
$b_n(X^{n+3}-g B(X)(X+1)^n)$. Retain the quadratic remainder
and $b_0$. With the stated inputs the other binary matrix has
fourth column $(3772,25488,49744,8)^t$. The same calculation
at $H=20$ gives agreement in all sixteen entries.
\end{proof}

\begin{example}[An ordinary dyadic CM fibre]\label{ex:CM17}
Use $\Delta=m=a=1$, $d=-7$, $j=-3375$ and the level-one
weight $8/63$ in \cite{II17}. With $S$ the sum of the four
level-three projections in the individual quotient charts,
direct computation gives
\[
 S\equiv447232,\qquad L_2(2,\chi_{-7}\omega^{-1})
       \equiv150320 \pmod{2^{20}},\qquad 3S\equiv560L\pmod{2^{20}} .
\]
\end{example}
\begin{proof}[Finite verification]
Put $H=20$, $M=2^H$. With $t$ the level-three parameter set
\[
 P(t)=(t+27)(t+243)^3+3375t^3,\qquad f=t/(t+27)^2 .
\]
Modulo two $P=t^4+t^3+1$ has no root or irreducible quadratic
factor, by substitution in $\F_2$ and reduction modulo $t^2+t+1$.
It presents the unramified quartic. Lift $t^2$ to a root $s$
by Newton iteration $s\leftarrow s-P(s)/P'(s)$ and set
$g=s/(s+27)^2$. This gives $g=\sigma f$.
Use the binary computation of Example~\ref{ex:edge17} with
$D=3H$, $J=6H+8$ and multiplier
$\sum_{k=0}^J (f^2/g-1)^k (X)_{\underline k}/k!$.
There is no fixed loss of three at length two. To divide the
multiplier compute $(f^2/g-1)/2$ to precision $M$ from one
extra bit, then use $2^k/k!$. In the ordered basis $1,t,t^2,t^3$
the first two entries of the extra column are
\[
 \begin{array}{c|rrrr}
 B_{0}&807580&1033696&313824&117568\\
 B_{1}&607648&697824&571872&367424
 \end{array}\pmod M .
\]
Take the trace of
\[
 \frac{(8/63)(t^2-486t-19683)+108t}{(t+27)(t+243)} B_0
                 +\frac{t-27}{t+27}B_1 .
\]
The row is obtained by the two logarithmic derivatives in
Proposition~\ref{p:check14}, applied in characteristic zero.
All four markings occur once by irreducibility. For the
identification of the signs, the index-three sublattices
of $\Z+\Z z$ have bases $(1,3z)$ and $(3,z+j)$.
At $(z+j)/3$ the outgoing edge back to $z$ is the dual of the
edge from $z$. Fricke sends $t$ to $729/t$, fixes $x$, and
negates $T$. The coefficient of $B_0$ also changes sign:
the transformation of the weight-two $G_*$ under the
determinant-one Fricke matrix multiplies it by
$-(cz+d)^2$, and the additive term in its logarithmic derivative
is cancelled by that of $c_z$, as in Example~\ref{ex:three16}.
Thus the three negative signs of the common-chart prescription
become positive in the individual charts. The digit itself
uses only $f,g$ and hence is unchanged. The trace gives $S$.

Independently, integrate on odd residue classes in Section~\ref{s:cyclo}.
For the nontrivial seventh roots, differentiating the geometric
sum for $Z=\zeta_7^{aM}$ gives
$(1-Z)^{-1}=-\sum_{j=1}^6 j Z^j/7$.
The primitive Gauss sum cancels the normalization by $\sqrt{-7}$
and gives integral weights at all finer levels. Consequently
\[
 L\equiv-\frac17\sum_{1\le r<M,\ r\ {\rm odd}} r^{-2}
                   \sum_{j=1}^6 j\chi_{-7}(r+Mj)\pmod M .
\]
The factor $1-2^{-2}$ is already present in this unit integral.
Finally $\mathcal T_{1,3}^{[1],\sigma}=-3S/32$
since $w(-7)=2$, and the proposed right side is $-35L/2$.
This explains the comparison $3S=560L$ tested above. This
test uses the displayed CM row data and checks the normalization
at finite precision.
\end{proof}

\section*{Limitations and open problems}
The residue argument replaces the auxiliary ordinary
CM comparison. It proves a rational identity at three for the
level-two construction. The three-level reconstruction in
Proposition~\ref{p:recover14} retains its range $p\ge5$.
There is no assertion about divisibility by $3^3$ of the
unprojected columns, and the level-four model used for the level-two digit
excludes two. At two Theorem~\ref{t:binary17} instead uses
the level-three factorial and a projected binomial series.
An identification with the same raw level-two construction
at two, or an integral comparison in a singular model, remains open. The rational identity uses
injectivity of the regulator over a number field. The two geometric calculations concern smooth
integral diagrams. They do not treat bad reduction without a
smooth model, nor do they determine an integral generator of
a tame kernel. The level-one nodal comparison uses a different
absolute class. The additional dependence on inertia cannot be
omitted for an individual lift. Proposition~\ref{p:check14} gives
a finite test detecting it.

\section*{Code and reproducibility}
\noindent The shared software and data deposit has reserved DOI
\href{https://doi.org/10.5281/zenodo.25796106}{\texttt{10.5281/zenodo.25796106}}.
The directory \texttt{Reg/} contains the programs for this article.
Its \texttt{README.md} lists the inputs, dependencies and commands.
The root manifest records the SHA-256 digest of each file.

The calculation in Example~\ref{ex:three16} uses exact cubic
ring arithmetic. Its entire finite procedure is stated there.
The local representation counts and the ramified comparisons
of Section~\ref{s:ram14} have independent right sides. The
binary inputs and precision bounds are in Section~\ref{s:checks17}.
Section~\ref{s:review17} gives a second digit calculation.
The arithmetic tests check normalizations. No finite test of a
digit or a genus sum is an input to the proofs of
Theorems~\ref{t:trace15}, \ref{t:power16} and~\ref{t:binary17}.

\section*{Provenance statement}
V.~Men\dj{}u\v{s}i\'c contributed the marked-pair verification
and the independent arithmetic checks detailed in
Section~\ref{s:review17}. ChatGPT and Codex assisted with derivations,
writing, numerical tests and proof review. The relative comparison
and its extension to level three require independent checking.

\end{document}